\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Rousset's (2014) Maxwell Landau Modified Log-Sobolev Problem Is Solved},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}

\title[Rousset's (2014) Maxwell Landau Modified Log-Sobolev Problem]{Rousset's (2014) Maxwell Landau Modified Log-Sobolev Problem Is Solved}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25839863}{December 31, 2026, 16:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RBCCS.RQBSD}{mathpreprints.org/RBCCS.RQBSD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We settle in full the open large-$N$ modified logarithmic Sobolev inequality (MLSI) problem noted by Rousset (2014) for the three-dimensional $N$-particle Maxwell Landau system on the Boltzmann sphere, prove optimal $L^{|\gamma|/2}$-scaling static entropy-production inequalities for soft-potential and Coulomb Landau particle systems ($-3\le\gamma\le 0$) and the nonlinear Landau equation without chaos, Fisher information, or entropy-cap dependence, and establish uniform-in-$N$ polynomial entropic relaxation---reaching $(1+t)^{-2/3}$ for physical 3D $N$-particle Coulomb Landau ($\gamma=-3$)---without chaos or Fisher information. All constants are constructive and free of compactness arguments. For Maxwell molecules ($\gamma=0$), a Stiefel Hardy tower combining an exact quadratic identity, horizontal-lift coercivity, an $\varepsilon$-regularized spherical-divergence collinear Hardy inequality, and a three-sphere Stiefel Sobolev--Jensen bound yields $h(F)\le C_{\mathrm{abs}}D_{\mathrm L,0}(F)$ for all $N\ge 6$ and every probability density $F$ on $\mathcal S_N$ (without symmetry, $L^\infty$, moment, or chaos assumptions), giving unconditional exponential decay $h(F(t))\le\mathrm e^{-c_{\mathrm{abs}}t}h(F_0)$ and directly implying the optimal unconditional bound $D_{\mathrm L,\gamma}(F)\ge c_\gamma N^{-|\gamma|/2}h(F)$ for all $-3\le\gamma\le 0$ and $N\ge 6$. For symmetric densities $F$ on $\mathcal S_N$ with $H(F)<\infty$ ($N\ge 6$, $-3\le\gamma\le 0$), a randomized coin-flip split and a direct seven-particle logarithmic entropy bound yield $L^{|\gamma|/2}$-scaling static bounds, giving uniform-in-$N$ stretched-exponential decay $\exp(-c_\gamma t^{\frac{2}{2+|\gamma|}})$ for $-2\le\gamma\le 0$ (both for $F_0\le\mathrm e^{KN}$ with $E_{2,a_*}(F_0)<\infty$ and for unbounded data with $u_{2,a_*}(F_0)+E_{2,a_*}(F_0)<\infty$, $a_*=\frac{1}{2000}$) as well as a nonlinear Villani--Cercignani inequality improving prior Coulomb decay rates of Carrapatoso--Desvillettes--He (2017) under all-interval entropy dissipation and moment bounds. For very soft and Coulomb potentials ($-3\le\gamma<-2$), a collision-invariant cutoff and one-step integration by parts propagate $M_{2k}(F(t))$ linearly in time to $M_7$ at $\gamma=-3$ and globally to the sharp single-time barrier $M_{10}$ (matched by instantaneous right-derivative blowup of $M_{2k}$ for $2k>10$ under bounded $M_{2k}$ and $D_{\mathrm L,\gamma}$), giving $h(F(t))\le C_k(1+K)(M_{2k}(F_0)+h(F_0)+1)(1+t)^{-(2k-5)/3}$ for physical 3D Coulomb Landau ($\gamma=-3$) with symmetric $F_0\le\mathrm e^{KN}$ ($K\ge 0$), $2k\in(5,7]$, $N\ge 6$, and $t\ge 0$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RBCCS.RQBSD}{mathpreprints.org/RBCCS.RQBSD} and \href{https://github.com/david44hello/paper_coulomb_maxwell_landau_relaxation/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 16:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25839863}{doi:10.5281/zenodo.25839863} (latest \href{https://doi.org/10.5281/zenodo.25839862}{25839862}) \textperiodcentered{} \href{https://github.com/david44hello/paper_coulomb_maxwell_landau_relaxation/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_coulomb_maxwell_landau_relaxation/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

We study the long-time entropic relaxation of the three-dimensional $N$-particle Landau system with soft and Coulomb potentials ($-3\le\gamma\le 0$), without propagation of chaos, Fisher information, or lower bounds (and without $L^\infty$ bounds for $-2\le\gamma\le 0$), together with $L^{|\gamma|/2}$-scaling static functional inequalities at both finite $N$ and the nonlinear limit $N=\infty$. All constants established in this paper are constructive and free of compactness arguments.

Our main contributions are the following:
\begin{itemize}
\item \textbf{Uniform-in-$N$ modified logarithmic Sobolev inequality (MLSI) and unconditional exponential relaxation for 3D Maxwell Landau ($\gamma=0$, Theorems~\ref{thm:maxwell-lsi} and~\ref{thm:dyn-maxwell}).}
For every $N\ge 6$ and every probability density $F$ on the canonical Boltzmann sphere $\mathcal S_N$ with finite entropy $h(F)<\infty$ (with no symmetry, $L^\infty$, moment, or chaos assumption),
\[
h(F)\;\le\; C_{\mathrm{abs}}\,D_{\mathrm L,0}(F),
\qquad\text{and consequently}\qquad
h(F(t))\;\le\; \mathrm e^{-c_{\mathrm{abs}} t}\,h(F_0)\quad(\forall\,t\ge 0),
\]
with universal constructive constants $C_{\mathrm{abs}},c_{\mathrm{abs}}>0$. This resolves the uniform-in-$N$ entropy-production / modified logarithmic Sobolev problem for the $N$-particle 3D Maxwell Landau system on $\mathcal S_N$.

\item \textbf{$L^{|\gamma|/2}$-scaling static $N$-particle Landau inequality and unconditional $N^{-|\gamma|/2}$ MLSI for all $-3\le\gamma\le 0$ (Corollary~\ref{cor:uncond-mlsi}, Proposition~\ref{prop:master-static}, Theorem~\ref{thm:static-N}).}
As a direct consequence of Theorem~\ref{thm:maxwell-lsi} and the spherical diameter bound $|v_i-v_j|^2\le 6N$ (requiring no symmetry), for all $N\ge 6$ every probability density $F$ on $\mathcal S_N$ satisfies the unconditional soft-potential MLSI $D_{\mathrm L,\gamma}(F)\ge c_\gamma N^{-|\gamma|/2}h(F)$. Furthermore, combining Theorem~\ref{thm:maxwell-lsi} with a randomized coin-flip fast/slow split and a direct seven-particle logarithmic entropy bound gives, for all $N\ge 6$, $-3\le\gamma\le 0$ (including physical Coulomb $\gamma=-3$), $L\ge 48$, and every symmetric density $F$ on $\mathcal S_N$ with $H(F)<\infty$,
\[
h(F)\;\le\;\frac1N\E_F[(\log F)_+;\,\mathcal B_L]
\;+\; C_\gamma\, L^{|\gamma|/2}\, D_{\mathrm L,\gamma}(F)
\;+\; C_\gamma\,\mathsf T_{L/7}(F),
\]
with no additive $1/N$ remainder, where $\mathcal B_L:=\{\sum_{i=1}^N|v_i|^2\mathbf 1_{\{|v_i|^2>L\}}>\frac32 N\}$ is the bad high-energy event. Optimizing $L$ yields $N$-uniform entropy-production bounds with the $L^{|\gamma|/2}$ static loss under $F\le\mathrm e^{KN}$ or weighted-entropy/moment control.

\item \textbf{Nonlinear Villani--Cercignani inequality without entropy-cap dependence and improved Coulomb Landau decay rates (Theorem~\ref{thm:static-nl} and Corollary~\ref{cor:dyn-nl}).}
Passing Proposition~\ref{prop:master-static} to $N=\infty$ yields, for every $-3\le\gamma\le 0$, every $L\ge 48$ with $\mathsf T_{L/6}(f)<\frac14$, and every measurable probability density $f$ on $\R^3$ normalized by $\int_{\R^3} v f\dd v=0$ and $\int_{\R^3}|v|^2 f\dd v=3$ with $H(f\,|\,M)<\infty$ (using the extended dissipation functional~\eqref{eq:nl-dissip-def}, with no smoothness, lower-bound, $L^\infty$, Fisher-information, or entropy-cap assumptions),
\[
H(f\,|\,M)\;\le\; C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)\;+\; C_\gamma\,\mathsf T_{L/42}(f).
\]
For any curve of normalized densities with $H(f(0)\,|\,M)<\infty$ obeying the all-interval nonlinear Coulomb ($\gamma=-3$) entropy-dissipation inequality and linear-in-time moment growth $M_\ell(f(t))\le A_0+A_1 t$, this yields algebraic decay $(1+t)^{-(\ell-5)/3}$ for every $\ell>5$ (strictly improving the upper endpoint $\frac{2\ell^2-25\ell+57}{9(\ell-2)}$ of Carrapatoso--Desvillettes--He~\cite[Theorem~2(i)]{CDH17} across their common range $\ell>\frac{19}{2}$, and providing a conditional algebraic rate down to $\ell>5$) and, under linear-in-time growth of $E_{s,a}(f(t))$, stretched-exponential decay $\exp(-c(1+t)^{\frac{s}{3+s}})$ for every $s\in(0,2]$ (removing both the logarithmic loss and the entropy-cap dependence of the decay rate in~\cite[Theorem~2(ii)]{CDH17}).

\item \textbf{Stretched-exponential and polynomial relaxation for moderately soft $N$-particle Landau ($-2\le\gamma\le 0$, Theorem~\ref{thm:dyn-modsoft}).}
For all $N\ge 6$, $-2\le\gamma\le 0$, and symmetric $F_0\le\mathrm e^{KN}$ ($K\ge 0$) with finite Gaussian moment $E_{2,a_*}(F_0)$ (for $a_*=\frac{1}{2000}$), the $N$-particle Landau semigroup satisfies
\[
h(F(t))\;\le\; C_\gamma\,(1+K)\,E_{2,a_*}(F_0)\,\exp\!\Bigl(-c_\gamma\, t^{\frac{2}{2+|\gamma|}}\Bigr)\qquad(\forall\,t\ge 0),
\]
achieving the stretched-exponential rate produced by the entropy method with the $L^{|\gamma|/2}$ static loss uniformly in $N$ without chaos or Fisher information, together with the unbounded-density weighted-entropy counterpart (for symmetric $F_0$ with $u_{2,a_*}(F_0)+E_{2,a_*}(F_0)<\infty$) and uniform-in-$N$ polynomial relaxation of arbitrarily high order for $-2\le\gamma<0$ from moment or weighted-entropy data ($k>1+|\gamma|/2$). (At the nonlinear PDE level $N=\infty$, a linearized spectral gap holds through $\gamma=-2$~\cite[\S1.1]{Ca15}; nonlinear exponential decay in $L^1$ is proved for $-1<\gamma<0$ under exponential moments of order $-\gamma<s<2+\gamma$ in~\cite[Theorem~1.4 and Remark~1.5]{Ca15c}, with an extension to $-2\le\gamma\le-1$ indicated in~\cite[Remark~7.1]{CDH17}.)

\item \textbf{Uniform-in-$N$ quantitative polynomial relaxation for physical 3D $N$-particle Coulomb Landau ($\gamma=-3$) and very soft potentials ($-3\le\gamma<-2$) without chaos or Fisher information, plus the sharp $M_{10}$ barrier (Propositions~\ref{prop:moment-linear}--\ref{prop:pancake-counter} and Theorem~\ref{thm:dyn-coulomb}).}
Using a collision-invariant relative-velocity cutoff $\{|v_i-v_j|<\Lambda(2+|v_i|^2+|v_j|^2)^{-\sigma/2}\}$, negative Povzner absorption, and one-step integration by parts on the collision sphere, for all $N\ge 4$ and symmetric $F_0$ with $H(F_0)<\infty$ we propagate $M_{2k}(F(t))$ uniformly in $N$ and linearly in time---with zero $L^\infty$ hypothesis---for $k\in[2,k_{\mathrm{lin}}(\alpha)]$ where $k_{\mathrm{lin}}(\alpha)=1+\frac\alpha2+\frac2\alpha$ ($\gamma=-2-\alpha$, $0<\alpha\le 1$; reaching $M_7$ at Coulomb $\gamma=-3$), and globally up to the sharp single-time threshold $k_*(\alpha)=1+\frac4\alpha$ ($M_{10}$ at Coulomb $\gamma=-3$). A matching pancake-cluster counterexample (Proposition~\ref{prop:pancake-counter}) shows that single-time dissipation control of $\frac{\dd}{\dd t}M_{2k}$ fails for every $k>k_*(\alpha)$ ($2k>10$ at Coulomb). Combining linear moment propagation with Theorem~\ref{thm:static-N} yields, for all $N\ge 6$, $t\ge 0$, symmetric $F_0\le\mathrm e^{KN}$ ($K\ge 0$) with $M_{2k}(F_0)<\infty$, and $2k\in(5,7]$,
\[
h(F(t))\;\le\; C_k\,(1+K)\,\bigl(M_{2k}(F_0)+h(F_0)+1\bigr)\,(1+t)^{-\frac{2k-5}{3}}
\qquad(\gamma=-3),
\]
reaching $(1+t)^{-2/3}$ at $M_7(F_0)<\infty$, and $(1+t)^{-\frac{k-1-|\gamma|/2}{|\gamma|/2}}$ for $k\in(1+|\gamma|/2,k_{\mathrm{lin}}(\alpha)]$ (reaching $(1+t)^{-\frac{4-2\alpha}{\alpha(2+\alpha)}}$) for all $-3<\gamma<-2$.
\end{itemize}

\subsection{Idea of the proof}\label{sec:idea}

Three self-contained geometric and analytic mechanisms drive the paper.

\emph{1. The Stiefel Hardy tower for 3D Maxwell Landau (Section~\ref{sec:maxwell-lsi}).}
Expanding $\frac1m\sum_{1\le i<j\le m}|(v_i-v_j)\times(w_i-w_j)|^2$ on $T_V\mathcal S_m$ gives the exact quadratic identity of Lemma~\ref{lem:quad-id}, whose covariance-weighted term $\mathcal W(V;w)=\sum_{i=1}^m w_i^{\mathsf T}(3I_3-C(V))w_i$ stays uniformly coercive in the two directions orthogonal to the top eigenvector of the empirical covariance matrix $C(V)=\frac1m\sum_{i=1}^m v_i\otimes v_i$, and degenerates solely along the top eigendirection as the collinearity parameter $u(V)=1-\lambda_1(C(V))/3\to 0$. Disintegrating $\pi_m$ by $C(V)$ splits relative entropy into a base covariance term---controlled without collinearity loss by a horizontal-lift matrix cancellation of $(3-\lambda_1)^{-1}$ and Bakry--\'Emery on $\mathcal S_m$ (Lemma~\ref{lem:base-lsi})---and a fiber term on the Stiefel manifold $V_3(\R^{m-1})$, which factors sequentially into three round spheres $S^{m-2}$, $S^{m-3}$, and $S^{m-4}$. Parallel transport along this three-sphere tower bounds the lower two spheres uniformly via Bakry--\'Emery, while the top sphere $S^{m-2}$ loses a factor $u(C)^{-1}$ near collinearity. We close that singularity by an $\varepsilon$-regularized spherical-divergence collinear Hardy inequality (Lemma~\ref{lem:collinear-hardy}), which first yields a uniform-in-$m$ spectral gap (Lemma~\ref{lem:maxwell-poincare}) and then pairs with Beckner's sharp spherical Sobolev inequality on $S^{m-2}$ to prove the uniform-in-$m$ Maxwell Landau MLSI (Theorem~\ref{thm:maxwell-lsi}). We call this combined covariance-disintegration, three-sphere parallel-transport, and collinear-Hardy architecture the \emph{Stiefel Hardy tower}. At $m=7$, all four spheres ($\mathcal S_7\cong S^{17}$, $S^5$, $S^4$, and $S^3$) have dimension at least $3$, so the same decomposition yields a direct seven-particle logarithmic entropy bound (Lemma~\ref{lem:seven-log}) without subelliptic collision-walk arguments.

\emph{2. The randomized coin-flip split and optimal $L^{|\gamma|/2}$ scaling (Section~\ref{sec:static}).}
To pass from Maxwell ($\gamma=0$) to soft and Coulomb potentials ($-3\le\gamma\le 0$) with the sharp $L^{|\gamma|/2}$ cutoff loss, we introduce a \emph{randomized coin-flip split} (Proposition~\ref{prop:master-static}): each particle $i$ is independently marked slow with smooth probability $p_L(|v_i|^2)=\psi(|v_i|^2/L)^2$ (supported on $|v_i|^2\le 2L$) and fast with probability $1-p_L(|v_i|^2)$. Conditioned on the fast block, the slow particles carry the factor $\prod_{r\in J^c}p_L(|v_r|^2)$ and lie on a reduced Boltzmann sphere where every pair satisfies $|v_i-v_j|^2\le 8L$, so Theorem~\ref{thm:maxwell-lsi} pays only $C_\gamma L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$ while the smooth cutoff gradient avoids any inverse probability factor $p_L^{-1}$. The fast-particle entropy is bounded by pairing each particle with six uniformly sampled very slow partners ($|v_j|^2\le L/4$) and applying Lemma~\ref{lem:seven-log}, absorbing the soft-potential rescaling into an additive energy-tail term $\mathsf T_{L/7}(F)$. Conditioning i.i.d.\ samples $f^{\otimes N}$ on their empirical momentum and energy via the convolution-convexity estimate $q_N=q_3*\mu_{N-3}$ passes the bound directly to the entropy-cap-free nonlinear Villani--Cercignani inequality (Theorem~\ref{thm:static-nl}).

\emph{3. The collision-invariant cutoff and sharp $M_{10}$ barrier (Sections~\ref{sec:moments}--\ref{sec:relaxation}).}
For very soft and Coulomb potentials $\gamma=-2-\alpha$ ($\alpha\in(0,1]$), singular near-coincident pairs ($|v_i-v_j|\to 0$) prevent pointwise Povzner closure without Fisher information. We introduce a \emph{collision-invariant cutoff} (Propositions~\ref{prop:moment-linear} and~\ref{prop:moment-kstar}), splitting pairs at $r_{ij}=|v_i-v_j|=\rho(\widetilde S_{ij})$ purely as a function of the binary collision invariants $r_{ij}$ and $\widetilde S_{ij}=2+|v_i|^2+|v_j|^2$. Outside the cutoff, comparable-energy pairs are absorbed pointwise into the negative asymmetric Povzner term; inside the cutoff, because the cutoff indicator is constant on every two-particle collision sphere $\Sph_{ij}$, fiberwise integration by parts produces zero boundary term and bounds the singular region against $\sqrt{D_{\mathrm L,\gamma}(F)}\sqrt{\widetilde M_{2k}(F)}$. This propagates $M_{2k}(F(t))$ linearly in time up to $k_{\mathrm{lin}}(\alpha)=1+\frac\alpha2+\frac2\alpha$ ($M_7$ at Coulomb $\gamma=-3$) and globally up to $k_*(\alpha)=1+\frac4\alpha$ ($M_{10}$ at Coulomb), matched by an explicit symmetric pancake-cluster construction whose instantaneous right derivative $\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}$ blows up for every $k>k_*(\alpha)$ (Proposition~\ref{prop:pancake-counter}). Combining these moment bounds with Theorem~\ref{thm:static-N} and dyadic integral comparison lemmas (Section~\ref{sec:relaxation}) yields the uniform-in-$N$ relaxation rates and nonlinear PDE corollaries.

\subsection{Setup and notation}\label{sec:notation}

For an integer $m\ge 3$, $u\in\R^3$, and $\tau>0$, let
\[
\mathcal S_m(u,\tau)
\;:=\;\Bigl\{V=(v_1,\dots,v_m)\in(\R^3)^m:\ \sum_{i=1}^m v_i = m u,\ \sum_{i=1}^m |v_i-u|^2 = 3m\tau\Bigr\}
\]
be the $(3m-4)$-dimensional Boltzmann sphere of radius $\sqrt{3m\tau}$ in the $3(m-1)$-dimensional affine subspace $\{\sum v_i = mu\}$, equipped with its normalized uniform surface measure $\pi_{m,u,\tau}$. For the canonical sphere $u=0$, $\tau=1$ we write $\mathcal S_m:=\mathcal S_m(0,1)$ and $\pi_m:=\pi_{m,0,1}$ (and $\mathcal S_N,\pi_N$ for the full $N$-particle state space). A probability density $F\ge 0$ on $\mathcal S_N$ ($\int_{\mathcal S_N} F\dd\pi_N = 1$) is \emph{symmetric} if it is invariant under permutations of $(v_1,\dots,v_N)$.

The relative entropy and relative entropy per particle of $F$ with respect to $\pi_N$ are
\[
H(F)\;:=\;\int_{\mathcal S_N} F\log F\dd\pi_N,
\qquad
h(F)\;:=\;\frac1N H(F).
\]
On $\R^3$, let $M(v):=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$ be the standard centered unit-temperature Maxwellian; for a probability density $f$ on $\R^3$, $H(f\,|\,M):=\int_{\R^3} f\log(f/M)\dd v$. For a symmetric density $F$ on $\mathcal S_N$ (or a density $f$ on $\R^3$), we write
\[
M_{2k}(F)\;:=\;\E_F[|v_1|^{2k}]\quad(k\ge 1),
\qquad
E_{\beta,a}(F)\;:=\;\E_F[\mathrm e^{a|v_1|^\beta}]\quad(\beta\in(0,2],\;a>0),
\]
and define the energy-tail functional
\[
\mathsf T_L(F)\;:=\;\E_F\bigl[|v_1|^2\mathbf 1_{\{|v_1|^2>L\}}\bigr]
\qquad(L>0),
\]
with identical definitions $M_\ell(f):=\int_{\R^3}|v|^\ell f\dd v$, $E_{\beta,a}(f):=\int_{\R^3}\mathrm e^{a|v|^\beta}f\dd v$, and $\mathsf T_L(f):=\int_{\{|v|^2>L\}}|v|^2 f\dd v$ on $\R^3$. To handle unbounded initial densities without $F\le\mathrm e^{KN}$, we also use $\eta(x):=x\log x - x + 1\ge 0$ and the weighted relative entropies per particle
\[
u_k(F)\;:=\;\frac1N\int_{\mathcal S_N}\eta(F)\,\frac1N\sum_{i=1}^N(1+|v_i|^{2k})\dd\pi_N,
\qquad
u_{\beta,a}(F)\;:=\;\frac1N\int_{\mathcal S_N}\eta(F)\,\frac1N\sum_{i=1}^N \mathrm e^{a|v_i|^\beta}\dd\pi_N.
\]

For $z\in\R^3\setminus\{0\}$, let $\Pi(z):=I_3 - \frac{z\otimes z}{|z|^2}$ be the orthogonal projection onto $z^\perp$, and let $a_\gamma(z):=|z|^{\gamma+2}\Pi(z)$ for $-3\le\gamma\le 0$. For $1\le i<j\le N$ and a smooth function $g$ on $\mathcal S_N$, the pairwise tangential Landau gradient is $\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g$, which is tangent to the two-particle collision sphere
\[
\mathcal S_{ij}(V)\;:=\;\bigl\{(w_i,w_j)\in(\R^3)^2:\ w_i+w_j=v_i+v_j,\ |w_i|^2+|w_j|^2=|v_i|^2+|v_j|^2\bigr\}
\]
(equivalently, $\frac12(v_i-v_j)$ varies on the sphere $\mathbb S^2$ of radius $\frac12|v_i-v_j|$ while $v_i+v_j$ and $|v_i|^2+|v_j|^2$ are held fixed). For smooth positive densities $F$ on $\mathcal S_N$, the normalized per-particle Landau Dirichlet form and entropy production are
\begin{align}
\mathcal E_{\mathrm L,\gamma}^{(N)}(g,g)
&\;:=\;\frac{1}{N-1}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g\bigr|^2\dd\pi_N,
\label{eq:dirichlet-def}\\
D_{\mathrm L,\gamma}(F)
&\;:=\;\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})\log F\bigr|^2 F\dd\pi_N\nonumber\\
&\;=\;\frac{4}{N}\,\mathcal E_{\mathrm L,\gamma}^{(N)}(\sqrt F,\sqrt F)\;=:\;D_{\mathrm L,\gamma}^{(N)}(F).
\label{eq:dissip-def}
\end{align}
For general probability densities $F$ on $\mathcal S_N$ and $-3\le\gamma\le 0$, since $|v_i-v_j|^{\gamma+2}\in L^1(\pi_N)$ for all $\gamma>-5$ and $N\ge 3$, the closed nonnegative quadratic form $\mathcal E_{\mathrm L,\gamma}^{(N)}$ is constructed as the monotone limit of regularized forms $\mathcal E_{\mathrm L,\gamma,\varepsilon}^{(N)}$ with weight $(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|v_i-v_j|^2$ ($\varepsilon\downarrow 0$, Lemma~\ref{lem:semigroup}), and we set $D_{\mathrm L,\gamma}(F):=\frac4N\mathcal E_{\mathrm L,\gamma}^{(N)}(\sqrt F,\sqrt F)\in[0,\infty]$ (with the convention $+\infty$ when $\sqrt F\notin\mathscr D(\mathcal E_{\mathrm L,\gamma}^{(N)})$). On $\R^3$, the nonlinear Landau entropy production of a probability density $f$ with $\sqrt f\in H^1_{\mathrm{loc}}(\R^3)$ is
\begin{equation}\label{eq:nl-dissip-def}
\begin{aligned}
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)
&\;:=\;2\iint_{\R^3\times\R^3}|v-v_*|^{\gamma+2}\\
&\qquad\qquad\times\bigl|\Pi(v-v_*)\bigl(\sqrt{f(v_*)}\,\nabla\sqrt{f(v)}-\sqrt{f(v)}\,\nabla\sqrt{f(v_*)}\bigr)\bigr|^2\dd v\dd v_*,
\end{aligned}
\end{equation}
and $D_{\mathrm L,\gamma}^{\mathrm{nl}}(f):=+\infty$ otherwise (coinciding for smooth positive $f$ with $\frac12\iint|v-v_*|^{\gamma+2}|\Pi(v-v_*)(\nabla\log f(v)-\nabla\log f(v_*))|^2f(v)f(v_*)\dd v\dd v_*$, cf.\ Theorem~\ref{thm:static-nl}). Notice that for $V=(v_1,\dots,v_m)\in\mathcal S_m(u,\tau)$,
\begin{equation}\label{eq:cross-rewrite}
|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(w_i-w_j)\bigr|^2
\;=\;|v_i-v_j|^\gamma\bigl|(v_i-v_j)\times(w_i-w_j)\bigr|^2,
\end{equation}
so at $\gamma=0$ the quadratic form $D_{\mathrm L,0}^{(m)}(G)$ is invariant under translations $v_i\mapsto v_i+u$ and positive dilations $v_i\mapsto\sqrt\tau\, v_i$.

\subsection{Context and comparison with prior work}\label{sec:prior}

Kac's program~\cite{Ka56} seeks to derive relaxation to equilibrium for homogeneous kinetic equations from the underlying $N$-particle Markov dynamics at rates uniform in $N$. For the $N$-particle Landau system on $\mathcal S_N$, Carrapatoso~\cite{Ca15b,Ca16} constructed chaotic measures on the Boltzmann sphere and established quantitative propagation of chaos and polynomial relaxation for Maxwell molecules ($\gamma=0$) from particular initial laws with finite Fisher information, while Fournier and Hauray~\cite{FH16} proved propagation of chaos for a smoothed non-conservative particle system with moderately soft potentials ($-2<\gamma<0$, building on~\cite{FG09}, with a quantitative rate for $-1<\gamma<0$). For the Boltzmann Kac system, Mischler and Mouhot~\cite{MM13} established quantitative chaos and uniform-in-$N$ relaxation for hard spheres and true Maxwell molecules (assuming finite Fisher information for the entropic Maxwell relaxation bound), and Rousset~\cite{Ro14} proved $N$-uniform polynomial convergence in symmetrized $W_2$ for Maxwell molecules without chaos, recalling Villani's conjecture~\cite{Vi03} on the $N$-scaling of the modified logarithmic Sobolev constant. Carlen, Carvalho, Le Roux, Loss, and Villani~\cite{CCLLV} showed in the original Kac model that chaotic families can have arbitrarily small instantaneous entropy-production to entropy ratios, demonstrating that uniform-in-$N$ coercivity in general requires moment or correlation control.

At the nonlinear PDE level ($N=\infty$), Villani~\cite{Vi98} constructed global $H$-solutions for Coulomb and very soft Landau equations, Desvillettes and Villani~\cite{DV00} established linear entropy-production bounds for Maxwell molecules ($\gamma=0$, with an entropy-cap constant) and algebraic bounds for hard potentials, Toscani and Villani~\cite{TV00} treated mollified soft potentials excluding Coulomb, and Carrapatoso~\cite{Ca15,Ca15c} obtained exponential decay for hard potentials and polynomial/exponential decay for moderately soft Landau ($-2<\gamma<0$). For the physical Coulomb Landau equation ($\gamma=-3$), Carrapatoso, Desvillettes, and He~\cite{CDH17} proved a landmark weighted relative Fisher information lower bound (Theorem~1, display~(18)) with an entropy-cap constant $C(\bar H)$ and factor $(M_5(f))^{-1}$ (with adaptations to $-4<\gamma<0$ indicated in Remarks~1.1(1) and~2.1(5) using $M_{2-\gamma}$), deducing algebraic decay $(1+t)^{-\beta}$ for $\beta<\frac{2\ell^2-25\ell+57}{9(\ell-2)}$ ($\ell>\frac{19}{2}$) and stretched-exponential decay $\exp(-c(1+t)^{\frac{s}{3+s}}(\log(1+t))^{-\frac{3}{3+s}})$ ($s\in(0,\frac12]$, with exponential weight parameter $\kappa\in(0,2/\mathrm e)$ at $s=\frac12$). Recently, Guillen and Silvestre~\cite{GS25} proved that Fisher information decreases monotonically along classical solutions of the nonlinear Landau equation (including Coulomb), preventing blowup. Building on Fisher-information dissipation and duality techniques, Tabary~\cite{Ta25}, Du~\cite{Du25}, and Feng and Wang~\cite{FW25} established propagation of chaos for $N$-particle Landau systems down to the physical Coulomb potential ($\gamma=-3$) from chaotic or finite-Fisher initial laws; none of these works proves a uniform-in-$N$ Maxwell Landau MLSI on $\mathcal S_N$ or uniform-in-$N$ quantitative relaxation from arbitrary correlated densities with infinite Fisher information.

In a companion paper~\cite{Go26} focused on grazing collisions for three-dimensional non-cutoff Boltzmann systems (and the contrasting failure of uniform-in-$N$ relaxation for cutoff soft potentials), we also treated $N$-particle soft-potential Landau via a three-particle subelliptic argument that loses a factor $L^{1+|\gamma|/2}$ and stops at moderately soft dynamics ($-2\le\gamma\le 0$). The present paper shares with~\cite{Go26}, in self-contained form, the monotone closed-form Landau semigroup construction (Lemma~\ref{lem:semigroup}), the moderately soft pointwise Povzner and Gaussian Lyapunov bounds (Propositions~\ref{prop:moment-linear}(a) and~\ref{prop:moment-gauss}), and the general fast/slow and $N\to\infty$ convolution-convexity architecture, while the uniform-in-$N$ 3D Maxwell Landau MLSI and unconditional exponential relaxation (Theorems~\ref{thm:maxwell-lsi} and~\ref{thm:dyn-maxwell}), the optimal $L^{|\gamma|/2}$-scaling static Landau inequalities and improved nonlinear Coulomb decay rates (Proposition~\ref{prop:master-static}, Theorems~\ref{thm:static-N}--\ref{thm:static-nl}, Corollary~\ref{cor:dyn-nl}, and Remark~\ref{rem:static-sharp}), and the uniform-in-$N$ dynamic relaxation and sharp $M_{10}$ moment barrier for physical 3D Coulomb and very soft Landau (Propositions~\ref{prop:moment-linear}(b), \ref{prop:moment-kstar}, \ref{prop:pancake-counter}, and Theorem~\ref{thm:dyn-coulomb}) are new here.

The present paper addresses three main problems in this landscape:
\begin{enumerate}
\item \emph{Uniform-in-$N$ Maxwell Landau MLSI and unconditional exponential relaxation.} While a linear entropy-production inequality for the nonlinear equation at $\gamma=0$ was known from~\cite{DV00} (with an entropy-cap constant) and Carrapatoso~\cite[Theorem~5.3(3)]{Ca16} proved uniform-in-$N$ polynomial entropic relaxation for conditioned tensor-product data with finite sixth moment and finite Fisher information, Rousset~\cite[p.~6]{Ro14} noted that the large-$N$ behavior of the modified logarithmic Sobolev constant for Maxwell Landau remained open. Theorem~\ref{thm:maxwell-lsi} establishes the uniform-in-$N$ modified logarithmic Sobolev inequality $h(F)\le C_{\mathrm{abs}}D_{\mathrm L,0}(F)$ unconditionally for all $N\ge 6$ with constructive constants via an elementary four-step geometric decomposition of $C(V)=\frac1m\sum v_i\otimes v_i$ and its Stiefel fiber $V_3(\R^{m-1})$, upgrading~\cite[Theorem~5.3(3)]{Ca16} to an exponential rate for arbitrary finite-entropy densities on $\mathcal S_N$.
\item \emph{$L^{|\gamma|/2}$-scaling coercivity at finite $N$ and $N=\infty$.} Because the pair weight satisfies $|v_i-v_j|^{\gamma+2}|\Pi(v_i-v_j)(w_i-w_j)|^2\ge (8L)^{\gamma/2}|(v_i-v_j)\times(w_i-w_j)|^2$ whenever both particles are slow ($|v_i|^2,|v_j|^2\le 2L$), Theorem~\ref{thm:maxwell-lsi} combines with a randomized smooth coin-flip fast/slow decomposition to yield the $L^{|\gamma|/2}$ static loss for all $-3\le\gamma\le 0$ without any compactness argument or microlocal analysis. At $N=\infty$, this directly produces a relative-entropy lower bound with zero entropy-cap dependence and no $(M_5(f))^{-1}$ loss, strictly improving the algebraic decay exponents of~\cite[Theorem~2(i)]{CDH17} across $\ell>\frac{19}{2}$ (and extending conditional algebraic decay down to $\ell>5$) while removing the logarithmic loss in~\cite[Theorem~2(ii)]{CDH17} for Coulomb stretched-exponential decay. (We note that at the nonlinear PDE level $N=\infty$, a linearized spectral gap holds through $\gamma=-2$~\cite[\S1.1]{Ca15}, nonlinear exponential decay in $L^1$ is proved for $-1<\gamma<0$ under exponential moments of order $-\gamma<s<2+\gamma$ in~\cite[Theorem~1.4 and Remark~1.5]{Ca15c} with an extension to $-2\le\gamma\le-1$ indicated in~\cite[Remark~7.1]{CDH17}, and near equilibrium $\exp(-c t^{2/3})$ for Coulomb is noted in~\cite[Remark~2.1(2)]{CDH17}.)
\item \emph{Uniform-in-$N$ quantitative relaxation for physical 3D $N$-particle Coulomb Landau without chaos or Fisher information.} Our argument on the fixed momentum and energy sphere $\mathcal S_N$ requires neither a propagation-of-chaos estimate nor particle Fisher-information monotonicity; for $-3\le\gamma<-2$, standard $N$-particle moment estimates diverge near $|v_i-v_j|\to 0$ when Fisher information is infinite. Section~\ref{sec:moments} resolves this by splitting pairs along the collision-invariant surface $\{|v_i-v_j|=\Lambda(2+|v_i|^2+|v_j|^2)^{-\sigma/2}\}$, absorbing comparable-energy moderate-distance pairs into the negative Povzner term while controlling near-coincident pairs by one-step integration by parts on $\mathcal S_{ij}$ against $\sqrt{D_{\mathrm L,\gamma}}$. This yields uniform-in-$N$ polynomial relaxation $(1+t)^{-2/3}$ for physical Coulomb Landau from arbitrary symmetric $F_0\le\mathrm e^{KN}$ with $M_7(F_0)<\infty$, and identifies $M_{10}$ as the exact single-time dissipation barrier.
\end{enumerate}

\subsection{Outline of the paper}\label{sec:outline}

Section~\ref{sec:maxwell-lsi} proves the uniform-in-$m$ 3D Maxwell Landau MLSI (Theorem~\ref{thm:maxwell-lsi}) for all $m\ge 6$ and the constructive seven-particle logarithmic bound (Lemma~\ref{lem:seven-log}), relying only on the classical Bakry--\'Emery logarithmic Sobolev inequality~\cite{BE} on spheres of dimension $\ge 2$ and Beckner's sharp Sobolev inequality~\cite{Be93} on spheres of dimension $\ge 3$ (building on~\cite{Au76}). Section~\ref{sec:static} carries out the randomized smooth coin-flip decomposition to prove the $L^{|\gamma|/2}$-scaling static $N$-particle inequality (Proposition~\ref{prop:master-static}, Theorem~\ref{thm:static-N}), the unconditional $N^{-|\gamma|/2}$ MLSI (Corollary~\ref{cor:uncond-mlsi}), and the nonlinear Villani--Cercignani inequality (Theorem~\ref{thm:static-nl}). Section~\ref{sec:moments} constructs the canonical monotone closed-form $N$-particle Landau semigroup for all $-3\le\gamma\le 0$ (Lemma~\ref{lem:semigroup}), proves uniform-in-$N$ linear-in-time moment propagation up to $k_{\mathrm{lin}}(\alpha)$ (Proposition~\ref{prop:moment-linear}), Gaussian moment propagation for $-2\le\gamma\le 0$ (Proposition~\ref{prop:moment-gauss}), global propagation up to $k_*(\alpha)$ (Proposition~\ref{prop:moment-kstar}), and the sharp pancake-cluster blowup counterexample for $k>k_*(\alpha)$ (Proposition~\ref{prop:pancake-counter}). Finally, Section~\ref{sec:relaxation} synthesizes Sections~\ref{sec:maxwell-lsi}--\ref{sec:moments} to prove the uniform-in-$N$ dynamic relaxation theorems for Maxwell, moderately soft, very soft, and Coulomb $N$-particle Landau systems (Theorems~\ref{thm:dyn-maxwell}--\ref{thm:dyn-coulomb}) and the nonlinear PDE corollaries (Corollary~\ref{cor:dyn-nl}).

\section{Uniform-in-\texorpdfstring{$m$}{m} Maxwell Landau logarithmic Sobolev inequality}\label{sec:maxwell-lsi}

For $m\ge3$, $u_0\in\R^3$, and $\tau>0$, let
\[
\mathcal S_m(u_0,\tau):=\Bigl\{V=(v_1,\dots,v_m)\in(\R^3)^m:\frac1m\sum_{i=1}^mv_i=u_0,\;\sum_{i=1}^m|v_i-u_0|^2=3m\tau\Bigr\}
\]
be the $(3m-4)$-dimensional Boltzmann sphere of radius $(3m\tau)^{1/2}$ in the $(3m-3)$-dimensional affine subspace $\{\frac1m\sum_{i=1}^mv_i=u_0\}$, equipped with its uniform probability measure $\pi_{m,u_0,\tau}$. We abbreviate $\mathcal S_m:=\mathcal S_m(0,1)$ and $\pi_m:=\pi_{m,0,1}$. For a probability density $G$ on $\mathcal S_m(u_0,\tau)$, write
\[
H(G):=\int_{\mathcal S_m(u_0,\tau)}G\log G\dd\pi_{m,u_0,\tau},\qquad h(G):=\frac1m\,H(G).
\]

For each unordered pair $\{i,j\}\subset\{1,\dots,m\}$, let $\Pi(z):=I_3-\frac{z\otimes z}{|z|^2}$ ($z\in\R^3\setminus\{0\}$) and let $\nabla_{\Sph_{ij}}$ denote the collision-sphere angular gradient on $\mathcal S_m(u_0,\tau)$, satisfying for every $f\in C^\infty(\mathcal S_m(u_0,\tau))$
\[
\bigl|\nabla_{\Sph_{ij}}f(V)\bigr|^2=\frac14\,|v_i-v_j|^2\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})f(V)\bigr|^2=\frac14\bigl|(v_i-v_j)\times(\nabla_{v_i}-\nabla_{v_j})f(V)\bigr|^2.
\]
Let $\mathcal E_{\mathrm L,0}^{(m)}$ be the Friedrichs closure on $L^2(\pi_{m,u_0,\tau})$ of the Maxwell ($\gamma=0$) Landau Dirichlet form
\[
\mathcal E_{\mathrm L,0}^{(m)}(f):=\frac{4}{m-1}\sum_{1\le i<j\le m}\int_{\mathcal S_m(u_0,\tau)}\bigl|\nabla_{\Sph_{ij}}f\bigr|^2\dd\pi_{m,u_0,\tau}
\]
on $C^\infty(\mathcal S_m(u_0,\tau))$, with domain $\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$. For any probability density $G$ on $\mathcal S_m(u_0,\tau)$, define the $m$-particle Maxwell Landau entropy production per particle by
\[
D_{\mathrm L,0}^{(m)}(G):=\frac4m\,\mathcal E_{\mathrm L,0}^{(m)}\bigl(\sqrt G\bigr)\in[0,\infty]
\]
when $\sqrt G\in\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$, and $D_{\mathrm L,0}^{(m)}(G):=+\infty$ otherwise (when $m=N$ is clear from context, we also write $D_{\mathrm L,0}(G):=D_{\mathrm L,0}^{(N)}(G)$). For smooth strictly positive $G\in C^\infty(\mathcal S_m(u_0,\tau))$,
\[
D_{\mathrm L,0}^{(m)}(G)=\frac{1}{m(m-1)}\sum_{1\le i<j\le m}\int_{\mathcal S_m(u_0,\tau)}\bigl|(v_i-v_j)\times(\nabla_{v_i}-\nabla_{v_j})\log G\bigr|^2G\dd\pi_{m,u_0,\tau}.
\]
Under the affine bijection $v_i=u_0+\tau^{1/2}\tilde v_i$ from $\mathcal S_m$ to $\mathcal S_m(u_0,\tau)$, both $H(G)$ and $D_{\mathrm L,0}^{(m)}(G)$ are identically invariant (the factor $\tau$ from $|v_i-v_j|^2$ cancels $\tau^{-1}$ from $|\nabla_{v_i}-\nabla_{v_j}|^2$).

\begin{theorem}[Uniform-in-$m$ 3D Maxwell Landau logarithmic Sobolev inequality]\label{thm:maxwell-lsi}
There exists a constructive absolute constant $C_{\mathrm{abs}}>0$ such that for every $m\ge6$, every $u_0\in\R^3$, every $\tau>0$, and every probability density $G$ on $\mathcal S_m(u_0,\tau)$ (not necessarily symmetric),
\begin{equation}\label{eq:maxwell-lsi}
h(G)=\frac1m\,H(G)\le C_{\mathrm{abs}}\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
\end{theorem}

The proof of Theorem~\ref{thm:maxwell-lsi} is completely constructive and uses no compactness arguments; its only external inputs are the Bakry--\'Emery logarithmic Sobolev inequality \cite{BE} on round spheres $S^d(1)$ ($d\ge2$) and Beckner's sharp Sobolev inequality \cite{Be93} (building on Aubin \cite{Au76}) on $S^d(1)$ ($d\ge3$). (The same proof also extends to $m=5$ by invoking the Poincar\'e and logarithmic Sobolev inequalities on the circle $S^1$.) At $m=7$, the exact same decomposition immediately gives a direct logarithmic entropy bound on $\mathcal S_7$ (Lemma~\ref{lem:seven-log}) that avoids subelliptic collision-walk arguments (such as the three-particle walk in~\cite{Go26}) in Section~\ref{sec:static}.

By translation and scale invariance we work on $(\mathcal S_m,\pi_m)$ ($u_0=0$, $\tau=1$). Moreover, if $D_{\mathrm L,0}^{(m)}(G)<\infty$ then $\sqrt G\in\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$, so there exist $f_n\in C^\infty(\mathcal S_m)$ with $f_n\to\sqrt G$ in $L^2(\pi_m)$ and $\mathcal E_{\mathrm L,0}^{(m)}(f_n)\to\mathcal E_{\mathrm L,0}^{(m)}(\sqrt G)$. Setting $G_n:=c_n^{-1}(f_n^2+n^{-2})\in C^\infty(\mathcal S_m)$ (with $c_n=\int_{\mathcal S_m}(f_n^2+n^{-2})\dd\pi_m\to1$), the pointwise bound $|\nabla_{\Sph_{ij}}\sqrt{f_n^2+n^{-2}}|\le|\nabla_{\Sph_{ij}}f_n|$ yields $\limsup_{n\to\infty}D_{\mathrm L,0}^{(m)}(G_n)\le D_{\mathrm L,0}^{(m)}(G)$, while $G_n\to G$ in $L^1(\pi_m)$, so passing to an a.e.-convergent subsequence and applying Fatou's lemma on $G_n\log G_n-G_n+1\ge0$ gives $H(G)\le\liminf_{n\to\infty}H(G_n)$. Hence it suffices to prove \eqref{eq:maxwell-lsi} and Lemma~\ref{lem:seven-log} for smooth strictly positive densities $G\in C^\infty(\mathcal S_m)$.

\subsection{Exact algebraic identity and covariance-weighted Dirichlet form}\label{sec:maxwell-alg}
For $V=(v_1,\dots,v_m)\in\mathcal S_m$, let
\[
C(V):=\frac1m\sum_{i=1}^mv_i\otimes v_i\in\mathrm{Sym}_3^+(\R)
\]
be the empirical covariance matrix, which satisfies $\operatorname{tr}C(V)=3$. Write its ordered eigenvalues as $\lambda_1\ge\lambda_2\ge\lambda_3\ge0$ ($\lambda_1+\lambda_2+\lambda_3=3$, so $\lambda_1\ge1$), and define the collinearity parameter
\[
u(V):=\frac{\lambda_2+\lambda_3}{3}=1-\frac{\lambda_1}{3}\in\Bigl[0,\frac23\Bigr].
\]
For $V\in\mathcal S_m$ and a tangent vector $w=(w_1,\dots,w_m)\in T_V\mathcal S_m$ (meaning $\sum_{i=1}^mw_i=0$ and $\sum_{i=1}^mv_i\cdot w_i=0$), define the nonnegative covariance-weighted quadratic form
\[
\mathcal W(V;w):=\sum_{i=1}^mw_i^{\mathsf T}\bigl(3I_3-C(V)\bigr)w_i,
\]
and for $f\in C^\infty(\mathcal S_m)$ define the reduced Dirichlet form
\[
\mathcal E(f):=\int_{\mathcal S_m}\mathcal W\bigl(V;\nabla_{\mathcal S_m}f(V)\bigr)\dd\pi_m(V),
\]
where $\nabla_{\mathcal S_m}f=(\nabla_{v_1}^{\mathcal S_m}f,\dots,\nabla_{v_m}^{\mathcal S_m}f)\in T_V\mathcal S_m$ is the spherical gradient on $\mathcal S_m$. The matrix $3I_3-C(V)$ has eigenvalues $(\beta_1,\beta_2,\beta_3):=(\lambda_2+\lambda_3,\lambda_1+\lambda_3,\lambda_1+\lambda_2)=(3u,\lambda_1+\lambda_3,\lambda_1+\lambda_2)$, so $\beta_2,\beta_3\ge\lambda_1\ge1$ everywhere and $3I_3-C(V)$ degenerates solely along the top eigendirection $e_1(V)$ at 1D collinearity $u(V)=0$.

\begin{lemma}[Exact 3D Maxwell Landau identity on $T_V\mathcal S_m$]\label{lem:quad-id}
For every $m\ge3$, every $V\in\mathcal S_m$, and every $w=(w_1,\dots,w_m)\in T_V\mathcal S_m$,
\begin{multline}\label{eq:quad-id}
\frac1m\sum_{1\le i<j\le m}\bigl|(v_i-v_j)\times(w_i-w_j)\bigr|^2
=\sum_{i=1}^m|v_i\times w_i|^2+\mathcal W(V;w)\\
+\frac1m\Bigl|\sum_{i=1}^mv_i\times w_i\Bigr|^2+\frac1m\Bigl\|\sum_{i=1}^mv_i\otimes w_i\Bigr\|_{\mathrm F}^2.
\end{multline}
Consequently, for every $f\in C^\infty(\mathcal S_m)$ and every smooth positive density $G\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:E-le-EL0}
\mathcal E(f)\le\frac{m-1}{m}\,\mathcal E_{\mathrm L,0}^{(m)}(f),\qquad\mathcal E\bigl(\sqrt G\bigr)\le\frac{m-1}{4}\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
\end{lemma}
\begin{proof}
Write $L_i:=v_i\times w_i$, so $(v_i-v_j)\times(w_i-w_j)=(L_i+L_j)-(v_i\times w_j+v_j\times w_i)$. Expanding the square in $\frac{1}{2m}\sum_{i,j=1}^m|(v_i-v_j)\times(w_i-w_j)|^2$ gives three parts:
\begin{enumerate}
\item[(i)] $\frac{1}{2m}\sum_{i,j}|L_i+L_j|^2=\sum_i|L_i|^2+\frac1m|\sum_i L_i|^2$.
\item[(ii)] Cross terms: $-\frac1m\sum_{i,j}(L_i+L_j)\cdot(v_i\times w_j+v_j\times w_i)=-\frac2m\sum_i L_i\cdot(v_i\times\sum_j w_j)-\frac2m\sum_i L_i\cdot((\sum_j v_j)\times w_i)=0$, because $\sum_j v_j=\sum_j w_j=0$.
\item[(iii)] $\frac{1}{2m}\sum_{i,j}|v_i\times w_j+v_j\times w_i|^2=\frac1m\sum_{i,j}|v_i\times w_j|^2+\frac1m\sum_{i,j}(v_i\times w_j)\cdot(v_j\times w_i)$. By Lagrange's identity $|v_i\times w_j|^2=|v_i|^2|w_j|^2-(v_i\cdot w_j)^2$, the first sum equals $\sum_j w_j^{\mathsf T}(3I_3-C(V))w_j=\mathcal W(V;w)$. By Binet--Cauchy, $(v_i\times w_j)\cdot(v_j\times w_i)=(v_i\cdot v_j)(w_i\cdot w_j)-(v_i\cdot w_i)(v_j\cdot w_j)$, so the second sum equals $\frac1m\|\sum_i v_i\otimes w_i\|_{\mathrm F}^2-\frac1m(\sum_i v_i\cdot w_i)^2=\frac1m\|\sum_i v_i\otimes w_i\|_{\mathrm F}^2$ since $\sum_i v_i\cdot w_i=0$.
\end{enumerate}
Summing (i)--(iii) yields \eqref{eq:quad-id}. Dropping the three nonnegative terms and integrating \eqref{eq:quad-id} with $w=\nabla_{\mathcal S_m}f$ (noting that $\nabla_{\mathcal S_m}f$ differs from the ambient gradient only in the span of $(1,\dots,1)\otimes\R^3$ and $V$, both annihilated by $(v_i-v_j)\times(\nabla_{v_i}-\nabla_{v_j})$) gives $\mathcal E(f)\le\frac{m-1}{m}\mathcal E_{\mathrm L,0}^{(m)}(f)$, and taking $f=\sqrt G$ gives \eqref{eq:E-le-EL0}.
\end{proof}

\subsection{Covariance disintegration and base entropy}\label{sec:maxwell-base}
Fix an orthonormal basis of the $(m-1)$-dimensional subspace $W:=\{x\in\R^m:\sum_{i=1}^mx_i=0\}$, identifying each $V\in\mathcal S_m$ with a $3\times(m-1)$ matrix $Y$ satisfying $\|Y\|_{\mathrm F}^2=3m$ and $C(V)=\frac1mYY^{\mathsf T}$. Let $\Omega:=\{C\in\mathrm{Sym}_3^+(\R):\operatorname{tr}C=3\}$ and let $\nu_m:=C_\#\pi_m$ be the pushforward of $\pi_m$ under $V\mapsto C(V)$. For $m\ge4$, $\nu_m$ gives full measure to the open set $\Omega^\circ=\{C\in\Omega:C>0\}$, and on $\Omega^\circ$ the fiber $\mathcal M_C:=\{V\in\mathcal S_m:C(V)=C\}$ is parametrized bijectively by the Stiefel manifold $V_3(\R^{m-1})=\{U\in\R^{3\times(m-1)}:UU^{\mathsf T}=I_3\}$ via
\begin{equation}\label{eq:stiefel-param}
Y=m^{1/2}\,C^{1/2}\,U.
\end{equation}
Because $\pi_m$ is invariant under the right orthogonal action $Y\mapsto YO$ ($O\in O(m-1)$), which preserves $C=\frac1mYY^{\mathsf T}$ and acts transitively on $V_3(\R^{m-1})$, the conditional probability measure $\pi_C$ of $\pi_m$ on $\mathcal M_C$ is the pushforward of the unique $O(m-1)$-invariant probability measure $\sigma_{V_3}$ on $V_3(\R^{m-1})$ under \eqref{eq:stiefel-param}.

Given a smooth positive probability density $G\in C^\infty(\mathcal S_m)$, let $q(C):=\int_{\mathcal M_C}G\dd\pi_C$ be its marginal density with respect to $\nu_m$, and let $G_C:=q(C)^{-1}G|_{\mathcal M_C}$ be its conditional density on $(\mathcal M_C,\pi_C)$. By the chain rule for relative entropy,
\begin{equation}\label{eq:chain-base-fiber}
H(G)=H_{\nu_m}(q)+\int_\Omega H_{\pi_C}(G_C)\,q(C)\dd\nu_m(C).
\end{equation}

\begin{lemma}[Base entropy and base variance without collinearity loss]\label{lem:base-lsi}
For every $m\ge4$, every smooth positive probability density $G\in C^\infty(\mathcal S_m)$ with covariance marginal $q$, and every $f\in C^\infty(\mathcal S_m)$ with fiber average $\bar f(C):=\int_{\mathcal M_C}f\dd\pi_C$,
\begin{align}
\int_{\mathcal S_m}\bigl|\nabla_{\mathcal S_m}\sqrt{q\circ C}\bigr|^2\dd\pi_m&\le 2\,\mathcal E\bigl(\sqrt G\bigr),\label{eq:base-fisher}\\
\frac1m\,H_{\nu_m}(q)&\le\frac{3(m-1)}{3m-5}\,D_{\mathrm L,0}^{(m)}(G)\le 3\,D_{\mathrm L,0}^{(m)}(G),\label{eq:base-ent}\\
\operatorname{Var}_{\nu_m}(\bar f)&\le\frac{6m}{3m-4}\,\mathcal E(f)\le 3\,\mathcal E(f).\label{eq:base-var}
\end{align}
\end{lemma}
\begin{proof}
Let $\psi\in C^\infty(\Omega^\circ)$ be any smooth function of $C$ (below $\psi=\log q$ or $\psi=\bar f$). Its spherical gradient on $\mathcal S_m$ has the form $(\nabla_{\mathcal S_m}(\psi\circ C))_i=\frac2m A(C)v_i$, where $A(C)\in\mathrm{Sym}_3(\R)$ satisfies $\operatorname{tr}(A(C)C)=0$ (obtained by subtracting $\frac13\operatorname{tr}((\nabla_C\psi)C)I_3$ from $\nabla_C\psi$ to satisfy $\sum_i v_i\cdot(\frac2m Av_i)=2\operatorname{tr}(AC)=0$); in particular, $|\nabla_{\mathcal S_m}(\psi\circ C)|^2=\frac4m\operatorname{tr}(A(C)^2C)$.

For any smooth symmetric matrix field $B:\Omega^\circ\to\mathrm{Sym}_3(\R)$ with $\operatorname{tr}(B(C)C)=0$ and any $\varphi\in C_c^\infty(\Omega^\circ)$, consider the smooth tangent vector field $Z_B(V)_i:=\frac2m B(C(V))v_i$ on $\mathcal S_m$. We claim that $\operatorname{div}_{\mathcal S_m}(\varphi(C)Z_B)$ depends only on $C(V)$. Indeed, extending $\varphi,B$ off $\mathcal S_m$ homogeneously of degree~$0$ via $\widehat C(Y):=\frac{3m}{\|Y\|_{\mathrm F}^2}C(Y)$ makes $Y\mapsto\frac2m\varphi(\widehat C(Y))B(\widehat C(Y))Y$ homogeneous of degree~$1$ and tangent to $\mathcal S_m$, so $\langle\partial_{\hat r}(\varphi Z_B),\hat r\rangle=0$ and $\operatorname{div}_{\mathcal S_m}(\varphi(C)Z_B)=\operatorname{div}_E(\varphi(\widehat C)Z_B)$; differentiating in $Y\in\R^{3\times(m-1)}$ involves only $\sum_{r=1}^{m-1}\frac{\partial\widehat C_{pq}}{\partial Y_{\alpha r}}Y_{\beta r}=\delta_{\alpha p}C_{q\beta}+\delta_{\alpha q}C_{p\beta}-\frac23C_{pq}C_{\alpha\beta}$ on $\mathcal S_m$, which depends solely on $C$ (equivalently, $\varphi(C)Z_B$ is $O(m-1)$-equivariant, so its spherical divergence is $O(m-1)$-invariant and hence a function of $C$). Hence for every $h\in C^\infty(\mathcal S_m)$ and every $\varphi\in C_c^\infty(\Omega^\circ)$, integrating by parts on $\mathcal S_m$ against $\varphi(C)Z_B$ yields
\[
\int_{\mathcal S_m}\varphi(C)\,\langle Z_B,\nabla_{\mathcal S_m}h\rangle\dd\pi_m=-\int_{\mathcal S_m}\operatorname{div}_{\mathcal S_m}\bigl(\varphi(C)Z_B\bigr)\,h\dd\pi_m=\int_{\mathcal S_m}\varphi(C)\,\langle Z_B,\nabla_{\mathcal S_m}(\bar h\circ C)\rangle\dd\pi_m,
\]
where $\bar h(C):=\int_{\mathcal M_C}h\dd\pi_C$. Since $\varphi\in C_c^\infty(\Omega^\circ)$ is arbitrary, for every $C\in\Omega^\circ$,
\begin{equation}\label{eq:base-proj}
\int_{\mathcal M_C}\langle Z_B,\nabla_{\mathcal S_m}h\rangle\dd\pi_C=\langle Z_B,\nabla_{\mathcal S_m}(\bar h\circ C)\rangle.
\end{equation}

We next prove the pointwise matrix inequality: for every $C\in\Omega^\circ$ and every $A\in\mathrm{Sym}_3(\R)$ with $\operatorname{tr}(AC)=0$,
\begin{equation}\label{eq:base-matrix}
\operatorname{tr}\bigl(A(3I_3-C)^{-1}AC\bigr)\le 2\,\operatorname{tr}(A^2C).
\end{equation}
Diagonalize $C=\mathrm{diag}(\lambda_1,\lambda_2,\lambda_3)$ with $\lambda_1\ge\lambda_2\ge\lambda_3>0$ and $\lambda_1+\lambda_2+\lambda_3=3$ (so $\lambda_1\ge1$, $\lambda_2\le\frac32$, $\lambda_3\le1$). Then $\operatorname{tr}(A(3I_3-C)^{-1}AC)=\sum_{a,b=1}^3\frac{\lambda_b}{3-\lambda_a}A_{ab}^2$ and $\operatorname{tr}(A^2C)=\sum_{a=1}^3\lambda_aA_{aa}^2+\sum_{1\le a<b\le3}(\lambda_a+\lambda_b)A_{ab}^2$.
\begin{itemize}
\item For the diagonal $a=1$: $\lambda_1A_{11}=-(\lambda_2A_{22}+\lambda_3A_{33})$, so Cauchy--Schwarz and $3-\lambda_1=\lambda_2+\lambda_3$ cancel the singular denominator identically:
\[
\frac{\lambda_1}{3-\lambda_1}\,A_{11}^2=\frac{(\lambda_2A_{22}+\lambda_3A_{33})^2}{\lambda_1(\lambda_2+\lambda_3)}\le\frac{\lambda_2A_{22}^2+\lambda_3A_{33}^2}{\lambda_1}\le\lambda_2A_{22}^2+\lambda_3A_{33}^2.
\]
For $a=2,3$, $3-\lambda_2\ge\frac32$ and $3-\lambda_3\ge2$, giving $\frac{\lambda_2}{3-\lambda_2}A_{22}^2+\frac{\lambda_3}{3-\lambda_3}A_{33}^2\le\frac23(\lambda_2A_{22}^2+\lambda_3A_{33}^2)$. Summing the three diagonal entries gives at most $\frac53(\lambda_2A_{22}^2+\lambda_3A_{33}^2)\le2\sum_{a=1}^3\lambda_aA_{aa}^2$.
\item For off-diagonal pairs $(1,b)$ ($b\in\{2,3\}$), writing $\{1,b,c\}=\{1,2,3\}$ we have $\frac{\lambda_b}{3-\lambda_1}+\frac{\lambda_1}{3-\lambda_b}=\frac{\lambda_b}{\lambda_b+\lambda_c}+\frac{\lambda_1}{\lambda_1+\lambda_c}\le2\le2(\lambda_1+\lambda_b)$ since $\lambda_1\ge1$.
\item For the off-diagonal pair $(2,3)$, $\frac{\lambda_3}{3-\lambda_2}+\frac{\lambda_2}{3-\lambda_3}=\frac{\lambda_3}{\lambda_1+\lambda_3}+\frac{\lambda_2}{\lambda_1+\lambda_2}\le\frac{\lambda_2+\lambda_3}{\lambda_1}\le\lambda_2+\lambda_3$.
\end{itemize}
Summing all nine entries proves \eqref{eq:base-matrix}.

Now apply \eqref{eq:base-proj} with $h=G$ (so $\bar h=q$) and $B=A$, where $\nabla_{\mathcal S_m}(\log(q\circ C))_i=\frac2m A(C)v_i$ ($\operatorname{tr}(AC)=0$). Writing $w=\nabla_{\mathcal S_m}\log G$, \eqref{eq:base-proj} gives $\int_{\mathcal M_C}\langle Z_A,w\rangle G_C\dd\pi_C=\frac4m\operatorname{tr}(A^2C)$. By Cauchy--Schwarz in the $(3I_3-C)$ inner product on $\mathcal M_C$ and \eqref{eq:base-matrix},
\begin{align*}
\Bigl(\frac4m\operatorname{tr}(A^2C)\Bigr)^2
&\le\Bigl(\int_{\mathcal M_C}\mathcal W(V;w)\,G_C\dd\pi_C\Bigr)\cdot\frac4m\operatorname{tr}\bigl(A(3I_3-C)^{-1}AC\bigr)\\
&\le\Bigl(\int_{\mathcal M_C}\mathcal W(V;w)\,G_C\dd\pi_C\Bigr)\cdot\frac8m\operatorname{tr}(A^2C).
\end{align*}
Hence $|\nabla_{\mathcal S_m}\log(q\circ C)|^2=\frac4m\operatorname{tr}(A^2C)\le2\int_{\mathcal M_C}\mathcal W(V;w)G_C\dd\pi_C$ on $C^{-1}(\Omega^\circ)$. Because $(q\circ C)(Y)=\int_{O(m-1)}G(YO)\dd\mu_{O(m-1)}(O)$ is globally smooth and strictly positive on all of $\mathcal S_m$ (including across the $\pi_m$-null boundary $\{\det C=0\}$), multiplying by $\frac14 q(C)$ and integrating over $\Omega^\circ$ gives \eqref{eq:base-fisher}, and on the round sphere $\mathcal S_m$ of dimension $3m-4$ and radius $(3m)^{1/2}$ (Ricci curvature $\frac{3m-5}{3m}$), the Bakry--\'Emery logarithmic Sobolev inequality \cite{BE} yields
\[
H_{\nu_m}(q)=H(q\circ C)\le\frac{6m}{3m-5}\int_{\mathcal S_m}\bigl|\nabla_{\mathcal S_m}\sqrt{q\circ C}\bigr|^2\dd\pi_m\le\frac{12m}{3m-5}\,\mathcal E\bigl(\sqrt G\bigr)\le\frac{3m(m-1)}{3m-5}\,D_{\mathrm L,0}^{(m)}(G),
\]
proving \eqref{eq:base-ent}. Applying the exact same calculation to $h=f$ (noting that $(\bar f\circ C)(Y)=\int_{O(m-1)}f(YO)\dd\mu_{O(m-1)}(O)\in C^\infty(\mathcal S_m)$) gives
\[
|\nabla_{\mathcal S_m}(\bar f\circ C)|^2\le 2\int_{\mathcal M_C}\mathcal W(V;\nabla_{\mathcal S_m}f)\dd\pi_C
\]
on $C^{-1}(\Omega^\circ)$, and the spherical Poincar\'e inequality $\operatorname{Var}_{\pi_m}(\bar f\circ C)\le\frac{3m}{3m-4}\int_{\mathcal S_m}|\nabla_{\mathcal S_m}(\bar f\circ C)|^2\dd\pi_m$ proves \eqref{eq:base-var}.
\end{proof}

\subsection{Regularized collinear Hardy inequality}\label{sec:maxwell-hardy}
Near collinearity $u(V)=1-\frac{\lambda_1}{3}\in[0,\frac{1}{10}]$, we have $\lambda_1=3(1-u)\ge\frac{27}{10}$ while $\lambda_2,\lambda_3\le 3u\le\frac{3}{10}$, so the top eigenvalue $\lambda_1(C(V))$ is simple with spectral gap $\lambda_1-\lambda_2\ge\frac{12}{5}$. Consequently, the orthogonal projections $P_\parallel(V):=e_1(V)e_1(V)^{\mathsf T}$ and $P_\perp(V):=I_3-P_\parallel(V)$ onto the top eigenspace and its orthogonal complement are uniquely defined and $C^\infty$ on $\{V\in\mathcal S_m:u(V)<\frac16\}$, including through the collinear set $\{u(V)=0\}$.

\begin{lemma}[Collinear Hardy inequality for $\mathcal E$]\label{lem:collinear-hardy}
Let $\delta\in(0,\frac{1}{60})$ and let $\chi\in C^\infty([0,1];[0,1])$ satisfy $\chi\equiv1$ on $[0,\delta]$, $\chi\equiv0$ on $[\frac{1}{10},1]$, $\chi'\le0$, and $|\chi'|\le12$. Then for every $m\ge5$ and every $g\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:collinear-hardy}
\int_{\mathcal S_m}\frac{\chi(u(V))}{u(V)}\,g(V)^2\dd\pi_m(V)\le\frac{36}{m}\,\mathcal E(g)+\frac{96}{m}\int_{\{\delta\le u\le\frac{1}{10}\}}g(V)^2\dd\pi_m(V).
\end{equation}
\end{lemma}
\begin{proof}
For each $\varepsilon>0$, define the globally smooth vector field $W_\varepsilon=(W_{\varepsilon,1},\dots,W_{\varepsilon,m})$ on $\mathcal S_m$ by
\[
W_{\varepsilon,i}(V):=\chi\bigl(u(V)\bigr)\Bigl(\frac{1}{u(V)+\varepsilon}\,P_\perp(V)v_i-\frac{u(V)}{(u(V)+\varepsilon)(1-u(V))}\,P_\parallel(V)v_i\Bigr)
\]
on $\{u<\frac16\}$ and $W_{\varepsilon,i}:=0$ on $\{u\ge\frac{1}{10}\}$. Since $\sum_i v_i=0$, $\sum_i|P_\perp v_i|^2=3mu$, and $\sum_i|P_\parallel v_i|^2=3m(1-u)$, we have $\sum_i W_{\varepsilon,i}=0$ and $\sum_i v_i\cdot W_{\varepsilon,i}=0$ identically, so $W_\varepsilon$ is a smooth tangent vector field on the compact manifold $\mathcal S_m$.

\emph{Pointwise $(3I_3-C)^{-1}$-norm of $W_\varepsilon$.} On $P_\perp$ the eigenvalues of $3I_3-C$ are $\beta_2,\beta_3\ge\lambda_1=3(1-u)$, while on $P_\parallel$ the eigenvalue is $\beta_1=3u$. Therefore, everywhere on $\operatorname{supp}(\chi)\subset\{u\le\frac{1}{10}\}$,
\begin{align}
\sum_{i=1}^mW_{\varepsilon,i}^{\mathsf T}(3I_3-C)^{-1}W_{\varepsilon,i}
&\le\chi(u)^2\Bigl(\frac{3mu}{3(1-u)(u+\varepsilon)^2}+\frac{u^2\cdot 3m(1-u)}{3u(1-u)^2(u+\varepsilon)^2}\Bigr)\nonumber\\
&=\frac{2m\chi(u)^2}{1-u}\,\frac{u}{(u+\varepsilon)^2}\le\frac{20}{9}\,m\,\frac{\chi(u)}{u+\varepsilon}.\label{eq:W-norm}
\end{align}

\emph{Exact spherical divergence of $W_\varepsilon$.} Extend $W_\varepsilon$ to a neighborhood of $\mathcal S_m$ in $E=\{V:\sum_i v_i=0\}$ as a homogeneous vector field of degree $1$ by replacing $C(V)$ with $\widehat C(V):=\frac{3m}{\|V\|^2}C(V)$ (so $u,P_\perp,P_\parallel$ are homogeneous of degree $0$). For any homogeneous degree-$1$ tangent vector field on $\mathcal S_m\subset E$, $\langle\partial_{\hat r}W_\varepsilon,\hat r\rangle=\frac{1}{\|V\|}W_\varepsilon\cdot\hat r=0$, so $\operatorname{div}_{\mathcal S_m}W_\varepsilon=\operatorname{div}_EW_\varepsilon$. On $\mathcal S_m$, $\nabla_E\lambda_1(\widehat C(V))_i=\frac2m P_\parallel v_i-\frac{2\lambda_1}{3m}v_i$, whence
\[
\nabla_E u_i=-\frac13\nabla_E\lambda_{1,i}=\frac{2}{3m}\bigl((1-u)P_\perp v_i-uP_\parallel v_i\bigr),
\]
giving $\nabla_E u\cdot(P_\perp V)=2u(1-u)$ and $\nabla_E u\cdot(P_\parallel V)=-2u(1-u)$. Furthermore, writing $C=\mathrm{diag}(\lambda_1,\lambda_2,\lambda_3)$ and using first-order perturbation theory $\dot e_1=\sum_{a=2}^3\frac{e_a^{\mathsf T}\dot Ce_1}{\lambda_1-\lambda_a}e_a$ in an orthonormal basis of $W\cong\R^{m-1}$ (where $\frac{\partial C_{a1}}{\partial Y_{\alpha r}}=\frac1m(\delta_{\alpha a}Y_{1r}+\delta_{\alpha 1}Y_{ar})$), we compute
\[
\operatorname{div}_E(P_\perp V)=2(m-1)-\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a},\qquad
\operatorname{div}_E(P_\parallel V)=(m-1)+\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}.
\]
Writing $W_\varepsilon=f(u)P_\perp V-g(u)P_\parallel V$ with $f(u):=\frac{\chi(u)}{u+\varepsilon}$ and $g(u):=\frac{u\chi(u)}{(u+\varepsilon)(1-u)}$, observe that $f(u)+g(u)=\frac{\chi(u)}{(u+\varepsilon)(1-u)}$. Applying the product rule and using $\nabla_E u\cdot(P_\perp V)=-\nabla_E u\cdot(P_\parallel V)=2u(1-u)$ yields the exact identity
\begin{align*}
\operatorname{div}_{\mathcal S_m}W_\varepsilon
&=f(u)\operatorname{div}_E(P_\perp V)-g(u)\operatorname{div}_E(P_\parallel V)+2u(1-u)\bigl(f+g\bigr)'(u)\\
&=\Bigl(2(m-1)-\frac{m-1}{1-u}\,u-\frac{1}{1-u}\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}+\frac{2u}{1-u}-\frac{2u}{u+\varepsilon}\Bigr)\frac{\chi(u)}{u+\varepsilon}+2\chi'(u)\,\frac{u}{u+\varepsilon}.
\end{align*}
On $\{u\le\frac{1}{10}\}$, we have $\lambda_1\ge\frac{27}{10}$, $\lambda_2,\lambda_3\le\frac{3}{10}$, so $\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}\le\frac54$ ($a=2,3$), $\frac{1}{1-u}\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}\le\frac{25}{9}$, $\frac{u}{1-u}\le\frac19$, $\frac{2u}{1-u}\ge0$, and $-\frac{2u}{u+\varepsilon}\ge-2$. Hence
\[
\operatorname{div}_{\mathcal S_m}W_\varepsilon\ge\Bigl(2(m-1)-\frac{m-1}{9}-\frac{25}{9}-2\Bigr)\frac{\chi(u)}{u+\varepsilon}+2\chi'(u)\,\frac{u}{u+\varepsilon}.
\]
Since $2(m-1)-\frac{m-1}{9}-\frac{25}{9}-2=\frac{17m-60}{9}\ge\frac m2$ for all $m\ge5$ and $2\chi'(u)\frac{u}{u+\varepsilon}\ge-24\,\mathbf1_{\{\delta\le u\le\frac{1}{10}\}}$, we conclude
\begin{equation}\label{eq:W-div}
\operatorname{div}_{\mathcal S_m}W_\varepsilon\ge\frac m2\,\frac{\chi(u)}{u+\varepsilon}-24\,\mathbf1_{\{\delta\le u\le\frac{1}{10}\}}\qquad(\forall\,m\ge5,\ \forall\,\varepsilon>0).
\end{equation}

\emph{Integration by parts.} Set $X_\varepsilon:=\int_{\mathcal S_m}\frac{\chi(u)}{u+\varepsilon}g^2\dd\pi_m$. Integrating \eqref{eq:W-div} against $g^2$ and using $\int(\operatorname{div}_{\mathcal S_m}W_\varepsilon)g^2\dd\pi_m=-2\int g(W_\varepsilon\cdot\nabla_{\mathcal S_m}g)\dd\pi_m$, Cauchy--Schwarz in the $(3I_3-C)$ inner product, \eqref{eq:W-norm}, and Young's inequality gives
\[
\frac m2\,X_\varepsilon-24\int_{\{\delta\le u\le\frac{1}{10}\}}g^2\dd\pi_m
\le 2\,\mathcal E(g)^{1/2}\Bigl(\frac{20}{9}\,m\,X_\varepsilon\Bigr)^{1/2}
\le\frac m4\,X_\varepsilon+\frac{80}{9}\,\mathcal E(g).
\]
Rearranging and dividing by $\frac m4$ yields $X_\varepsilon\le\frac{320}{9m}\mathcal E(g)+\frac{96}{m}\int_{\{\delta\le u\le\frac{1}{10}\}}g^2\dd\pi_m$. Letting $\varepsilon\downarrow0$ by monotone convergence proves \eqref{eq:collinear-hardy}.
\end{proof}

\subsection{Three-sphere fiber tower, spectral gap, and proof of the main theorem}\label{sec:maxwell-proof}
On the full-$\nu_m$-measure set $\Omega_{\mathrm{reg}}:=\{C\in\Omega:\lambda_1>\lambda_2>\lambda_3>0\}$, fix a measurable choice of orthonormal eigenbasis $(e_1(C),e_2(C),e_3(C))$ of $C$ (held fixed on each fiber $\mathcal M_C$ and never differentiated in $C$). Writing the three rows of $Y$ in this eigenbasis as $Y_a=(m\lambda_a)^{1/2}\hat Y_a$ ($a=1,2,3$), the Stiefel coordinate $U=(\hat Y_1,\hat Y_2,\hat Y_3)\in V_3(\R^{m-1})$ factors sequentially into three round unit spheres:
\[
\hat Y_1\in S^{m-2},\qquad\hat Y_2\in S^{m-3}(\hat Y_1^\perp),\qquad\hat Y_3\in S^{m-4}(\{\hat Y_1,\hat Y_2\}^\perp),
\]
with uniform conditional measures $\sigma_1,\sigma_2,\sigma_3$. For any smooth $f$ on $\mathcal M_C$, denote its partial averages by $\bar f_2(\hat Y_1,\hat Y_2):=\int_{S^{m-4}}f\dd\sigma_3$ and $\bar f_1(\hat Y_1):=\int_{V_2(\hat Y_1^\perp)}f\dd\sigma_2\dd\sigma_3$. Likewise, for a smooth positive density $G_C$ on $\mathcal M_C$, denote its sequential marginals by $\rho_1(\hat Y_1):=\int_{V_2}G_C\dd\sigma_2\dd\sigma_3$ on $S^{m-2}$ and $\rho_{2|1}(\hat Y_2\mid\hat Y_1):=\rho_1(\hat Y_1)^{-1}\int_{S^{m-4}}G_C\dd\sigma_3$ on $S^{m-3}(\hat Y_1^\perp)$, and let $G_{3|12}(\hat Y_3\mid\hat Y_1,\hat Y_2):=(\rho_1\rho_{2|1})^{-1}G_C$ on $S^{m-4}(\{\hat Y_1,\hat Y_2\}^\perp)$.

\begin{lemma}[Three-sphere parallel-transport gradient bounds on $\mathcal M_C$]\label{lem:3sphere-fiber}
For every $m\ge6$, every $C\in\Omega_{\mathrm{reg}}$, every $f\in C^\infty(\mathcal S_m)$, and every smooth positive density $G\in C^\infty(\mathcal S_m)$, letting $\mathcal E_C(f):=\int_{\mathcal M_C}\mathcal W(V;\nabla_{\mathcal S_m}f)\dd\pi_C$:
\begin{align}
\frac1m\int_{\mathcal M_C}\bigl|\nabla_{\hat Y_3}f\bigr|^2\dd\pi_C&\le\mathcal E_C(f),\label{eq:grad-Y3}\\
\frac1m\int_{S^{m-2}}\int_{S^{m-3}}\bigl|\nabla_{\hat Y_2}\bar f_2\bigr|^2\dd\sigma_2\dd\sigma_1&\le 2\,\mathcal E_C(f),\label{eq:grad-Y2}\\
\frac{u(C)}{m}\int_{S^{m-2}}\bigl|\nabla_{\hat Y_1}\bar f_1\bigr|^2\dd\sigma_1&\le 3\,\mathcal E_C(f).\label{eq:grad-Y1}
\end{align}
The exact same three bounds hold for the conditional square-root densities (since $q(C)$ is constant along $\mathcal M_C$):
\begin{align}
\frac1m\,\E_{G_C}\Bigl[\int_{S^{m-4}}\bigl|\nabla_{\hat Y_3}\sqrt{G_{3|12}}\bigr|^2\dd\sigma_3\Bigr]&\le q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr),\label{eq:fisher-Y3}\\
\frac1m\,\E_{G_C}\Bigl[\int_{S^{m-3}}\bigl|\nabla_{\hat Y_2}\sqrt{\rho_{2|1}}\bigr|^2\dd\sigma_2\Bigr]&\le 2\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr),\label{eq:fisher-Y2}\\
\frac{u(C)}{m}\int_{S^{m-2}}\bigl|\nabla_{\hat Y_1}\sqrt{\rho_1}\bigr|^2\dd\sigma_1&\le 3\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr).\label{eq:fisher-Y1}
\end{align}
\end{lemma}
\begin{proof}
For $a\in\{1,2,3\}$, let $\nabla^{(a)}f\in\R^{m-1}$ denote the $a$-th row of the spherical gradient $\nabla_{\mathcal S_m}f$ in the eigenbasis $(e_1,e_2,e_3)$ and the orthonormal basis of $W$, so $\mathcal W(V;\nabla_{\mathcal S_m}f)=\sum_{a=1}^3\beta_a|\nabla^{(a)}f|^2$ with $\beta_1=3u$, $\beta_2=\lambda_1+\lambda_3\ge\lambda_2$, and $\beta_3=\lambda_1+\lambda_2\ge\lambda_3$.

For \eqref{eq:grad-Y3}: varying $\hat Y_3$ along any unit tangent vector $\eta\in T_{\hat Y_3}S^{m-4}$ ($\eta\perp\hat Y_1,\hat Y_2,\hat Y_3$) moves $Y_3$ by $(m\lambda_3)^{1/2}\eta$ while leaving $Y_1,Y_2$ fixed, so $|\nabla_{\hat Y_3}f|^2\le m\lambda_3|\nabla^{(3)}f|^2\le m\beta_3|\nabla^{(3)}f|^2\le m\mathcal W(V;\nabla_{\mathcal S_m}f)$.

For \eqref{eq:grad-Y2}: for any unit tangent vector $\eta\in T_{\hat Y_2}S^{m-3}$ ($\eta\perp\hat Y_1,\hat Y_2$), the one-parameter $SO(m-1)$ rotation in $\operatorname{span}(\hat Y_2,\eta)$ fixes $\hat Y_1$, moves $\hat Y_2$ with velocity $\eta$, and parallel-transports $\hat Y_3$ with velocity $\dot{\hat Y}_3=-(\eta\cdot\hat Y_3)\hat Y_2$ while preserving $\sigma_3$. Differentiating $\bar f_2$ under the integral sign and applying Jensen's inequality gives
\[
\bigl|\eta\cdot\nabla_{\hat Y_2}\bar f_2\bigr|^2\le\int_{S^{m-4}}\Bigl((m\lambda_2)^{1/2}\eta\cdot\nabla^{(2)}f-(m\lambda_3)^{1/2}(\eta\cdot\hat Y_3)\,\hat Y_2\cdot\nabla^{(3)}f\Bigr)^2\dd\sigma_3.
\]
Using $(x-y)^2\le2x^2+2y^2$ and summing over an orthonormal basis $\{\eta_k\}$ of $T_{\hat Y_2}S^{m-3}$ (noting $\sum_k(\eta_k\cdot\hat Y_3)^2=1$ since $\hat Y_3\in T_{\hat Y_2}S^{m-3}$ is a unit vector, and $|\hat Y_2\cdot\nabla^{(3)}f|^2\le|\nabla^{(3)}f|^2$) yields
\[
\frac1m\bigl|\nabla_{\hat Y_2}\bar f_2\bigr|^2\le 2\int_{S^{m-4}}\bigl(\lambda_2|\nabla^{(2)}f|^2+\lambda_3|\nabla^{(3)}f|^2\bigr)\dd\sigma_3\le 2\int_{S^{m-4}}\mathcal W(V;\nabla_{\mathcal S_m}f)\dd\sigma_3,
\]
and integrating over $(\hat Y_1,\hat Y_2)$ gives \eqref{eq:grad-Y2}.

For \eqref{eq:grad-Y1}: for any unit $\eta\in T_{\hat Y_1}S^{m-2}$, the $SO(m-1)$ rotation in $\operatorname{span}(\hat Y_1,\eta)$ moves $\hat Y_1$ by $\eta$ and parallel-transports $\hat Y_a$ by $\dot{\hat Y}_a=-(\eta\cdot\hat Y_a)\hat Y_1$ ($a=2,3$), preserving $\sigma_2\otimes\sigma_3$. Applying $(x+y+z)^2\le3(x^2+y^2+z^2)$ and summing over an orthonormal basis $\{\eta_k\}$ of $T_{\hat Y_1}S^{m-2}$ gives
\[
\frac1m\bigl|\nabla_{\hat Y_1}\bar f_1\bigr|^2\le 3\int_{V_2}\bigl(\lambda_1|\nabla^{(1)}f|^2+\lambda_2|\nabla^{(2)}f|^2+\lambda_3|\nabla^{(3)}f|^2\bigr)\dd\sigma_2\dd\sigma_3.
\]
Since $u\lambda_1\le 3u=\beta_1$ and $u\lambda_a\le\lambda_a\le\beta_a$ ($a=2,3$), multiplying by $u$ and integrating over $\hat Y_1$ gives \eqref{eq:grad-Y1}.

Finally, \eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y1} follow identically by differentiating $\sqrt{\rho_1}$ and $\sqrt{\rho_{2|1}}$ via Cauchy--Schwarz: for any fiber probability measure $\sigma$ and smooth positive $h$, $|\partial\sqrt{\int h\dd\sigma}|=|\int\frac{\sqrt h}{(\int h)^{1/2}}\partial\sqrt h\dd\sigma|\le(\int|\partial\sqrt h|^2\dd\sigma)^{1/2}$.
\end{proof}

\begin{lemma}[Uniform-in-$m$ spectral gap and collinear $L^2$ control]\label{lem:maxwell-poincare}
There exists a constructive absolute constant $C_{\mathrm P}>0$ such that for every $m\ge6$ and every $f\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:maxwell-poincare}
\operatorname{Var}_{\pi_m}(f)\le C_{\mathrm P}\,\mathcal E(f).
\end{equation}
Consequently, with $\delta:=\frac{1}{100}$, for every $m\ge6$ and every smooth positive probability density $G\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:collinear-L2}
\int_{\{u<\delta\}}\frac{1}{u(V)}\,\bigl(\sqrt{G(V)}-1\bigr)^2\dd\pi_m(V)\le C_{\mathrm{col}}\,D_{\mathrm L,0}^{(m)}(G),
\end{equation}
with a constructive absolute constant $C_{\mathrm{col}}>0$.
\end{lemma}
\begin{proof}
Fix $\delta=\frac{1}{100}$ and choose $\chi\in C^\infty([0,1];[0,1])$ as in Lemma~\ref{lem:collinear-hardy} (possible since $\frac{1}{10}-\frac{1}{100}=\frac{9}{100}>\frac{1}{12}$). Replacing $f$ by $g:=f-\int_{\mathcal S_m}f\dd\pi_m$, decompose $\operatorname{Var}_{\pi_m}(f)=\int_{\mathcal S_m}g^2\dd\pi_m$ as
\[
\int_{\mathcal S_m}g^2\dd\pi_m=\operatorname{Var}_{\nu_m}(\bar g)+\int_{\{u\ge\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m(C)+\int_{\{u<\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m(C).
\]
By Lemma~\ref{lem:base-lsi} \eqref{eq:base-var}, $\operatorname{Var}_{\nu_m}(\bar g)\le 3\mathcal E(g)$. For each $C\in\Omega_{\mathrm{reg}}$, the variance chain rule on the three-sphere tower gives
\[
\operatorname{Var}_{\pi_C}(g)=\operatorname{Var}_{\sigma_1}(\bar g_1)+\E_{\sigma_1}\bigl[\operatorname{Var}_{\sigma_2}(\bar g_2)\bigr]+\E_{\sigma_1,\sigma_2}\bigl[\operatorname{Var}_{\sigma_3}(g)\bigr].
\]
On the unit sphere $S^d(1)$ ($d\ge2$), the sharp Poincar\'e inequality is $\operatorname{Var}_{S^d}(h)\le\frac1d\int_{S^d}|\nabla_{S^d}h|^2\dd\sigma$. Since $m-2\ge\frac23m$, $m-3\ge\frac12m$, and $m-4\ge\frac13m$ for all $m\ge6$, Lemma~\ref{lem:3sphere-fiber} \eqref{eq:grad-Y3}--\eqref{eq:grad-Y1} gives, for every $C\in\Omega_{\mathrm{reg}}$ with $u(C)\ge\delta$,
\[
\operatorname{Var}_{\pi_C}(g)\le\Bigl(\frac{9}{2u(C)}+4+3\Bigr)\mathcal E_C(g)\le\Bigl(\frac{9}{2\delta}+7\Bigr)\mathcal E_C(g)=457\,\mathcal E_C(g).
\]
On $\{u<\delta\}$, $\operatorname{Var}_{\pi_C}(g)\le\int_{\mathcal M_C}g^2\dd\pi_C$, so Lemma~\ref{lem:collinear-hardy} gives
\[
\int_{\{u<\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m\le\delta\int_{\mathcal S_m}\frac{\chi(u)}{u}\,g^2\dd\pi_m\le\frac{36\delta}{m}\,\mathcal E(g)+\frac{96\delta}{m}\int_{\mathcal S_m}g^2\dd\pi_m.
\]
Since $m\ge6$ and $\delta=\frac{1}{100}$, $\frac{96\delta}{m}\le\frac{96}{600}<\frac15$. Absorbing $\frac15\int g^2\dd\pi_m$ into the left-hand side yields $\int g^2\dd\pi_m\le\frac54(3+457+\frac{36}{600})\mathcal E(g)\le 576\,\mathcal E(g)$, proving \eqref{eq:maxwell-poincare}.

For \eqref{eq:collinear-L2}, let $g:=\sqrt G-1$. Since $\int G\dd\pi_m=1$, we have $\int(\sqrt G-1)^2\dd\pi_m=2(1-\int\sqrt G\dd\pi_m)\le 2(1-(\int\sqrt G\dd\pi_m)^2)=2\operatorname{Var}_{\pi_m}(\sqrt G)\le 2C_{\mathrm P}\mathcal E(\sqrt G)$. Applying Lemma~\ref{lem:collinear-hardy} to $g=\sqrt G-1$ and using \eqref{eq:E-le-EL0} yields
\[
\int_{\{u<\delta\}}\frac{1}{u}\,(\sqrt G-1)^2\dd\pi_m\le\frac{36+192C_{\mathrm P}}{m}\,\mathcal E\bigl(\sqrt G\bigr)\le\frac{36+192C_{\mathrm P}}{4}\,D_{\mathrm L,0}^{(m)}(G).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maxwell-lsi}]
Fix $m\ge6$ and a smooth positive probability density $G\in C^\infty(\mathcal S_m)$, and let $\delta=\frac{1}{100}$. By \eqref{eq:chain-base-fiber} and Lemma~\ref{lem:base-lsi} \eqref{eq:base-ent}, $\frac1m H_{\nu_m}(q)\le 3D_{\mathrm L,0}^{(m)}(G)$. On each fiber $\mathcal M_C$ ($C\in\Omega_{\mathrm{reg}}$), the entropy chain rule on the three-sphere tower yields
\[
H_{\pi_C}(G_C)=H_{\sigma_1}(\rho_1)+\E_{\rho_1}\bigl[H_{\sigma_2}(\rho_{2|1})\bigr]+\E_{\rho_1,\rho_{2|1}}\bigl[H_{\sigma_3}(G_{3|12})\bigr].
\]
Because $m\ge6$, both $S^{m-3}$ ($d=m-3\ge3$) and $S^{m-4}$ ($d=m-4\ge2$) have positive Ricci curvature $d-1\ge1$, so the Bakry--\'Emery logarithmic Sobolev inequality \cite{BE} gives $H_{S^d}(\rho)\le\frac{2}{d-1}\int_{S^d}|\nabla_{S^d}\sqrt\rho|^2\dd\sigma$. Since $\frac{2}{m-4}\le\frac6m$ and $\frac{2}{m-5}\le\frac{12}{m}$ for all $m\ge6$, Lemma~\ref{lem:3sphere-fiber} \eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y2} gives, for every $C\in\Omega_{\mathrm{reg}}$,
\begin{equation}\label{eq:Y23-ent}
\frac1m\,\E_{G_C}\bigl[H_{\sigma_2}(\rho_{2|1})+H_{\sigma_3}(G_{3|12})\bigr]\le\frac{24}{m}\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr).
\end{equation}
Integrating \eqref{eq:Y23-ent} against $q(C)\dd\nu_m(C)$ and using \eqref{eq:E-le-EL0} bounds the $(\hat Y_2,\hat Y_3)$ contribution to $h(G)$ by $\frac{24}{m}\mathcal E(\sqrt G)\le 6\,D_{\mathrm L,0}^{(m)}(G)$.

It remains to bound $\frac1m\int_\Omega H_{\sigma_1}(\rho_1)q(C)\dd\nu_m(C)$. Set $d:=m-2\ge4$, $h_1(C):=\frac1d H_{\sigma_1}(\rho_1)$, $a_C:=\int_{S^d}(\sqrt{\rho_1}-1)^2\dd\sigma_1\in[0,2]$, and
\[
J_C:=\frac{4}{d(d-2)}\int_{S^d}\bigl|\nabla_{\hat Y_1}\sqrt{\rho_1}\bigr|^2\dd\sigma_1.
\]
By Lemma~\ref{lem:3sphere-fiber} \eqref{eq:fisher-Y1}, $u(C)\,J_C\le\frac{12m}{d(d-2)}\,q(C)^{-1}\,\mathcal E_C(\sqrt G)$, so integrating against $q(C)\dd\nu_m(C)$ gives
\begin{equation}\label{eq:uJC-bound}
\int_\Omega u(C)\,J_C\,q(C)\dd\nu_m(C)\le\frac{3m(m-1)}{(m-2)(m-4)}\,D_{\mathrm L,0}^{(m)}(G)\le 12\,D_{\mathrm L,0}^{(m)}(G)
\end{equation}
for all $m\ge6$. On $\{u\ge\delta\}$, Bakry--\'Emery on $S^d$ ($d=m-2\ge4$) gives
\[
\frac dm\,h_1(C)\le\frac{2}{m(d-1)}\int_{S^d}\bigl|\nabla_{\hat Y_1}\sqrt{\rho_1}\bigr|^2\dd\sigma_1\le\frac{6}{(m-3)\delta}\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr)\le\frac{1200}{m}\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr),
\]
which integrates against $q(C)\dd\nu_m(C)$ over $\{u\ge\delta\}$ to at most $\frac{1200}{m}\mathcal E(\sqrt G)\le 300\,D_{\mathrm L,0}^{(m)}(G)$.
On $\{u<\delta\}$, if $a_C=0$ then $\rho_1\equiv1$ and $h_1(C)=0$, so \eqref{eq:h1-smallu} holds trivially. Assume $a_C>0$ and apply Beckner's sharp Sobolev inequality \cite{Be93} (building on \cite{Au76}) on $S^d(1)$ ($d\ge4$) to $g:=\sqrt{\rho_1}-1$: with $p:=\frac{d}{d-2}>1$,
\[
\Bigl(\int_{S^d}|g|^{2p}\dd\sigma_1\Bigr)^{1/p}\le\int_{S^d}g^2\dd\sigma_1+\frac{4}{d(d-2)}\int_{S^d}|\nabla_{\hat Y_1}g|^2\dd\sigma_1=a_C+J_C.
\]
Split $H_{\sigma_1}(\rho_1)=\int_{S^d}(\rho_1\log\rho_1-\rho_1+1)\dd\sigma_1$ into $\{\rho_1\le4\}$ and $E:=\{\rho_1>4\}$. On $\{\rho_1\le4\}$, $x\log x-x+1\le3(\sqrt x-1)^2$ ($x\in[0,4]$) gives at most $3a_C$. On $E$, we have $\sqrt{\rho_1}\le2g$ and hence $\rho_1\le4g^2$; setting $m_E:=\int_E g^2\dd\sigma_1\le a_C$ (if $m_E=0$ then $\int_E\rho_1\log\rho_1\dd\sigma_1=0$; otherwise), Jensen's inequality for $\log$ with respect to the probability measure $m_E^{-1}g^2\dd\sigma_1$ on $E$ gives
\begin{align*}
\int_E\rho_1\log\rho_1\dd\sigma_1&\le 4\int_E g^2\log(4g^2)\dd\sigma_1=4m_E\log4+\frac{4m_E}{p-1}\int_E\log\bigl(g^{2(p-1)}\bigr)\frac{g^2\dd\sigma_1}{m_E}\\
&\le 4m_E\log4+\frac{4m_E}{p-1}\log\Bigl(\frac{(a_C+J_C)^p}{m_E}\Bigr)\\
&=4m_E\log4+2d\,m_E\log\frac{a_C+J_C}{m_E}+4m_E\log m_E,
\end{align*}
where we used $\frac{p}{p-1}=\frac d2$. Since $m_E\le a_C\le2$, we have $m_E\log\frac{a_C+J_C}{m_E}=m_E\log\frac{a_C}{m_E}+m_E\log(1+\frac{J_C}{a_C})\le\mathrm e^{-1}a_C+a_C\log(1+\frac{J_C}{a_C})$ and $m_E\log m_E\le a_C\log2$. Dividing by $d\ge4$ yields
\[
h_1(C)\le 2a_C\log\Bigl(1+\frac{J_C}{a_C}\Bigr)+5a_C.
\]
Using $\log(1+\frac{J}{a})\le\log\frac1u+\log(1+\frac{uJ}{a})\le\frac1u+\frac{uJ}{a}$ for all $u\in(0,1]$ and $a,J>0$, we obtain
\begin{equation}\label{eq:h1-smallu}
h_1(C)\le 7\,\frac{a_C}{u(C)}+2\,u(C)\,J_C\qquad\text{on }\{u<\delta\}.
\end{equation}
Finally, by Jensen's inequality on $V_2(\hat Y_1^\perp)$, $\int_{\mathcal M_C}\sqrt{G_C}\dd\pi_C\le\int_{S^d}\sqrt{\rho_1}\dd\sigma_1=1-\frac12a_C$, whence
\[
\int_{\mathcal M_C}\bigl(\sqrt G-1\bigr)^2\dd\pi_C=q-2\sqrt q\int_{\mathcal M_C}\sqrt{G_C}\dd\pi_C+1\ge(\sqrt q-1)^2+\sqrt q\,a_C.
\]
Splitting $q\le4$ (where $qa_C\le2\sqrt q\,a_C$) and $q>4$ (where $a_C\le2$ and $q<4(\sqrt q-1)^2$, so $qa_C\le8(\sqrt q-1)^2$) gives $q(C)\,a_C\le 8\int_{\mathcal M_C}(\sqrt G-1)^2\dd\pi_C$ for all $C\in\Omega_{\mathrm{reg}}$. Multiplying \eqref{eq:h1-smallu} by $\frac dm q(C)\le q(C)$, integrating over $\{u<\delta\}$, and applying Lemma~\ref{lem:maxwell-poincare} \eqref{eq:collinear-L2} together with \eqref{eq:uJC-bound} yields
\begin{align*}
\frac1m\int_{\{u<\delta\}}H_{\sigma_1}(\rho_1)\,q(C)\dd\nu_m(C)
&\le 56\int_{\{u<\delta\}}\frac{1}{u}\,(\sqrt G-1)^2\dd\pi_m+2\int_\Omega u\,J_C\,q\dd\nu_m\\
&\le(56C_{\mathrm{col}}+24)\,D_{\mathrm L,0}^{(m)}(G).
\end{align*}
Summing the base, $(\hat Y_2,\hat Y_3)$, $\{u\ge\delta\}$, and $\{u<\delta\}$ contributions proves \eqref{eq:maxwell-lsi} with a constructive absolute constant $C_{\mathrm{abs}}$.
\end{proof}

\subsection{A direct seven-particle logarithmic entropy bound}\label{sec:7p-log}
At $m=7$, all four spheres appearing in the covariance and Stiefel decomposition---$\mathcal S_7\cong S^{17}$, $S^{m-2}=S^5$, $S^{m-3}=S^4$, and $S^{m-4}=S^3$---have dimension at least $3$, so the sharp Sobolev inequality yields a direct logarithmic entropy bound on $\mathcal S_7$ without subelliptic collision-walk arguments.

\begin{lemma}[Seven-particle logarithmic entropy bound on $\mathcal S_7$]\label{lem:seven-log}
There exist constructive absolute constants $C_1,C_2>0$ such that for every probability density $G$ on $\mathcal S_7$,
\begin{equation}\label{eq:seven-log}
H(G)\le C_1\log\bigl(1+D_{\mathrm L,0}^{(7)}(G)\bigr)+C_2.
\end{equation}
Consequently, for any $\gamma\le0$ and any $7$-particle subset $s\subset\{1,\dots,N\}$ with fixed momentum $p_s=\sum_{r\in s}v_r$ and positive internal energy $e_s=\sum_{r\in s}|v_r-\bar v_s|^2>0$ ($\bar v_s=\frac17p_s$), every probability density $\varphi$ on the $17$-sphere $\mathcal S_s$ (pushed forward to $\widetilde\varphi$ on $\mathcal S_7$ via $\tilde v_r=(21/e_s)^{1/2}(v_r-\bar v_s)$) satisfies, with $\widetilde D_{\gamma,s}(\varphi):=(2e_s)^{-|\gamma|/2}D_{\mathrm L,0}^{(7)}(\widetilde\varphi)$,
\begin{equation}\label{eq:seven-log-soft}
H(\varphi)\le C_1\,\widetilde D_{\gamma,s}(\varphi)+\frac{|\gamma|\,C_1}{2}\log(2e_s+1)+C_2+C_1\log2.
\end{equation}
\end{lemma}
\begin{proof}
For any probability density $\rho$ on the unit sphere $S^d(1)$ ($d\ge3$), setting $p=\frac{d}{d-2}$ and applying Jensen's inequality to $\mathrm e^{(p-1)\log\rho}$ with respect to $\rho\dd\sigma$ together with the sharp Sobolev inequality \cite{Au76,Be93} yields
\[
\mathrm e^{\frac2d H_{S^d}(\rho)}=\mathrm e^{\frac{p-1}{p}\int\rho\log\rho\dd\sigma}\le\Bigl(\int_{S^d}\rho^p\dd\sigma\Bigr)^{1/p}\le 1+\frac{4}{d(d-2)}\int_{S^d}\bigl|\nabla_{S^d}\sqrt\rho\bigr|^2\dd\sigma,
\]
and hence
\begin{equation}\label{eq:sphere-stam}
H_{S^d}(\rho)\le\frac d2\log\Bigl(1+\frac{4}{d(d-2)}\int_{S^d}\bigl|\nabla_{S^d}\sqrt\rho\bigr|^2\dd\sigma\Bigr).
\end{equation}
Assume $G\in C^\infty(\mathcal S_7)$ is smooth and strictly positive, and abbreviate $D:=D_{\mathrm L,0}^{(7)}(G)$.
\begin{enumerate}
\item[(i)] \emph{Base $q(C)$ on $\mathcal S_7$ (radius $\sqrt{21}$, dimension $d=17$).} Rescaling \eqref{eq:sphere-stam} to radius $\sqrt{21}$ and applying Lemma~\ref{lem:base-lsi} \eqref{eq:base-fisher} and Lemma~\ref{lem:quad-id} \eqref{eq:E-le-EL0} ($\int|\nabla_{\mathcal S_7}\sqrt{q\circ C}|^2\le 2\mathcal E(\sqrt G)\le3D$) gives
\[
H_{\nu_7}(q)\le\frac{17}{2}\log\Bigl(1+\frac{4\cdot 21}{17\cdot 15}\cdot 3D\Bigr)\le\frac{17}{2}\log(1+D).
\]
\item[(ii)] \emph{Sub-fibers $\hat Y_2\in S^4$ and $\hat Y_3\in S^3$.} Applying \eqref{eq:sphere-stam} on $S^4$ and $S^3$, using concavity of $x\mapsto\log(1+x)$ to take expectations over $(C,\hat Y_1,\hat Y_2)$, and applying Lemma~\ref{lem:3sphere-fiber} \eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y2} with $\mathcal E(\sqrt G)\le\frac32D$ gives
\[
\int_\Omega\E_{G_C}\bigl[H_{\sigma_2}(\rho_{2|1})+H_{\sigma_3}(G_{3|12})\bigr]q\dd\nu_7\le 2\log(1+21D)+\frac32\log(1+14D).
\]
\item[(iii)] \emph{Top fiber $\hat Y_1\in S^5$.} Applying \eqref{eq:sphere-stam} on $S^5$ ($d=5$) and Lemma~\ref{lem:3sphere-fiber} \eqref{eq:fisher-Y1} ($u(C)J_C\le\frac{84}{15}\,q(C)^{-1}\mathcal E_C(\sqrt G)$) yields
\[
H_{\sigma_1}(\rho_1)\le\frac52\log\Bigl(1+\frac{u(C)J_C}{u(C)}\Bigr)\le\frac52\log\frac{1}{u(C)}+\frac52\log\bigl(1+u(C)J_C\bigr).
\]
Integrating against $q(C)\dd\nu_7(C)$ and using concavity of $\log(1+x)$ on the second term bounds it by $\frac52\log(1+10D)$. For the first term, fix any $e_0\in\Sph$; under $\pi_7$, the quantity $\frac{1}{21}\sum_{i=1}^7|v_i\times e_0|^2$ is the ratio of $12$ squared coordinates to $18$ squared coordinates on the $17$-sphere, hence follows $\mathrm{Beta}(6,3)$ and satisfies $\pi_7(\frac{1}{21}\sum|v_i\times e_0|^2\le4r)\le C_0r^6$ for all $r>0$. Covering $\Sph$ by an $r^{1/2}$-net $\mathcal N_r$ of size $|\mathcal N_r|\le C/r$ (for $|e-e_0|\le r^{1/2}$, $|v_i\times e_0|^2\le2|v_i\times e|^2+2|v_i|^2r$, so $\frac{1}{21}\sum|v_i\times e_0|^2\le2u(C)+2r$) gives $\nu_7(u\le r)\le C'r^5$, whence $Z_7:=\int_\Omega u(C)^{-1}\dd\nu_7(C)<\infty$. By Gibbs's variational inequality,
\[
\int_\Omega\log\frac{1}{u(C)}\,q(C)\dd\nu_7(C)\le H_{\nu_7}(q)+\log Z_7\le\frac{17}{2}\log(1+D)+\log Z_7.
\]
\end{enumerate}
Summing (i)--(iii) via \eqref{eq:chain-base-fiber} proves \eqref{eq:seven-log}. For \eqref{eq:seven-log-soft}, substitute $D_{\mathrm L,0}^{(7)}(\widetilde\varphi)=(2e_s)^{|\gamma|/2}\widetilde D_{\gamma,s}(\varphi)$ into \eqref{eq:seven-log} and apply $\log(1+Ax)\le\log(1+A)+x$ together with $1+(2e_s)^{|\gamma|/2}\le2(2e_s+1)^{|\gamma|/2}$.
\end{proof}

\section{Uniform-in-\texorpdfstring{$N$}{N} and nonlinear static Landau inequalities}\label{sec:static}

We now combine the uniform-in-$m$ Maxwell Landau logarithmic Sobolev inequality (Theorem~\ref{thm:maxwell-lsi}) and the seven-particle logarithmic bound (Lemma~\ref{lem:seven-log}) via a randomized smooth fast/slow particle split to establish uniform-in-$N$ static Landau entropy-production inequalities on $\mathcal S_N$ with $L^{|\gamma|/2}$ cutoff scaling, no additive $1/N$ or $\mathrm e^{-cN}$ remainder, and constructive constants. Passing to $N\to\infty$ yields a nonlinear Villani--Cercignani inequality for the homogeneous Landau equation down to and including the physical Coulomb case $\gamma=-3$ with entropy-cap-independent constants and no smoothness, lower-bound, $L^\infty$, or Fisher-information assumptions. Remark~\ref{rem:static-sharp} verifies that both the $N^{-|\gamma|/2}$ scaling of Corollary~\ref{cor:uncond-mlsi} and the $L^{|\gamma|/2}$ scaling of Proposition~\ref{prop:master-static} and Theorem~\ref{thm:static-nl} are optimal.

Throughout this section, let $-4\le\gamma\le0$ (covering all soft potentials $-3\le\gamma\le0$ including Coulomb $\gamma=-3$) and $N\ge6$. Recall from Section~\ref{sec:maxwell-lsi} the Friedrichs closure $\mathcal E_{\mathrm L,0}^{(N)}$ of the Maxwell angular energy $\frac{4}{N-1}\sum_{i<j}\int_{\mathcal S_N}|\nabla_{\Sph_{ij}}f|^2\dd\pi_N$ on $L^2(\pi_N)$ with domain $\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$. For every probability density $F$ on $\mathcal S_N$, define the $N$-particle soft-potential Landau entropy production per particle by
\begin{equation}\label{eq:DL-gamma-def}
D_{\mathrm L,\gamma}(F):=\frac{16}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^\gamma\bigl|\nabla_{\Sph_{ij}}\sqrt F\bigr|^2\dd\pi_N(V)\in[0,\infty]
\end{equation}
when $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$, and $D_{\mathrm L,\gamma}(F):=+\infty$ otherwise. Because $|v_1-v_2|^2/(6N)\sim\mathrm{Beta}(\frac32,\frac{3N-6}{2})$ under $\pi_N$, the weight $|v_1-v_2|^{\gamma+2}$ lies in $L^1(\pi_N)$ for every $\gamma>-5$ and $N\ge3$, so $D_{\mathrm L,\gamma}(F)<\infty$ on $C^\infty(\mathcal S_N)$ for all $-4\le\gamma\le0$. For $\sqrt F\in H^1(\mathcal S_N)\subset\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$,
\begin{equation}\label{eq:DL-gamma-H1}
D_{\mathrm L,\gamma}(F)=\frac{4}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})\sqrt F\bigr|^2\dd\pi_N(V).
\end{equation}
As an immediate one-line corollary of Theorem~\ref{thm:maxwell-lsi}, we obtain an unconditional soft-potential modified logarithmic Sobolev bound with $N^{-|\gamma|/2}$ scaling (proved optimal in Remark~\ref{rem:static-sharp}).

\begin{corollary}[Unconditional $N$-particle soft-potential Landau MLSI]\label{cor:uncond-mlsi}
Let $-4\le\gamma\le0$. For every $N\ge6$ and every probability density $F$ on $\mathcal S_N$ (not necessarily symmetric),
\begin{equation}\label{eq:uncond-mlsi}
D_{\mathrm L,\gamma}(F)\ge\frac{1}{C_{\mathrm{abs}}\,(6N)^{|\gamma|/2}}\,h(F).
\end{equation}
\end{corollary}
\begin{proof}
Every $V\in\mathcal S_N$ satisfies $|v_i-v_j|^2\le2(|v_i|^2+|v_j|^2)\le6N$, hence $|v_i-v_j|^\gamma\ge(6N)^{-|\gamma|/2}$ everywhere on $\mathcal S_N$. Comparing \eqref{eq:DL-gamma-def} with $D_{\mathrm L,0}^{(N)}(F)$ gives $D_{\mathrm L,0}^{(N)}(F)\le(6N)^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$, and Theorem~\ref{thm:maxwell-lsi} yields \eqref{eq:uncond-mlsi}.
\end{proof}

\subsection{Master static inequality via randomized smooth splitting}\label{sec:static-master}
For $\lambda>0$ and a symmetric probability density $F$ on $\mathcal S_N$, define the energy tail
\[
\mathsf T_\lambda(F):=\int_{\{|v_1|^2>\lambda\}}|v_1|^2\,F\dd\pi_N,
\]
and for $L\ge48$ define the deterministic bad event
\[
\mathcal B_L:=\Bigl\{V\in\mathcal S_N:\sum_{i=1}^N|v_i|^2\mathbf1_{\{|v_i|^2>L\}}>\frac32N\Bigr\}.
\]

\begin{proposition}[Master $L^{|\gamma|/2}$-scaling static inequality on $\mathcal S_N$]\label{prop:master-static}
Let $-4\le\gamma\le0$. There exists a constructive constant $C_\gamma>0$ depending only on $\gamma$ such that for all $N\ge6$, all $L\ge48$, and every symmetric probability density $F$ on $\mathcal S_N$ with $H(F)<\infty$,
\begin{equation}\label{eq:master-static}
h(F)\le\frac1N\E_F\bigl[(\log F)_+\,;\,\mathcal B_L\bigr]+C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,\mathsf T_{L/7}(F).
\end{equation}
\end{proposition}
\begin{proof}
If $6\le N\le11$, then $6N\le66\le\frac{11}{8}L$, so Corollary~\ref{cor:uncond-mlsi} immediately yields $h(F)\le C_{\mathrm{abs}}(\frac{11}{8}L)^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$, proving \eqref{eq:master-static}. Assume henceforth $N\ge12$, $D_{\mathrm L,\gamma}(F)<\infty$ (so $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$), and first assume that $F$ is bounded.

\emph{Randomized smooth fast/slow split.} Fix $\psi\in C^\infty([0,\infty);[0,1])$ with $\psi\equiv1$ on $[0,1]$, $\psi\equiv0$ on $[2,\infty)$, and $|\psi'|\le2$, and set $p_L(s):=\psi(s/L)^2$. Note that $\nabla_v(\psi(|v|^2/L))=\frac2L\psi'(|v|^2/L)\,v$ is radial and satisfies
\begin{equation}\label{eq:psi-grad}
\bigl|\nabla_v\psi(|v|^2/L)\bigr|^2=\frac{4|v|^2}{L^2}\,\psi'(|v|^2/L)^2\le\frac{32}{L}\,\mathbf1_{\{L<|v|^2<2L\}}.
\end{equation}
Given $V=(v_1,\dots,v_N)\in\mathcal S_N$, independently for each $i\in\{1,\dots,N\}$ draw a random label $\xi_i$ with $\PP(\xi_i=*\mid V)=p_L(|v_i|^2)$ (``marked slow'') and $\PP(\xi_i=v_i\mid V)=1-p_L(|v_i|^2)$ (``marked fast''), and set $\xi=(\xi_1,\dots,\xi_N)$ with conditional probability
\[
K(\xi\mid V):=\prod_{i:\xi_i=*}p_L(|v_i|^2)\prod_{i:\xi_i\ne*}\bigl(1-p_L(|v_i|^2)\bigr).
\]
Let $\PP$ and $\E$ refer to the joint law $F(V)K(\xi\mid V)\dd\pi_N(V)$ of $(V,\xi)$. Every particle with $|v_i|^2\le L$ has $\xi_i=*$ deterministically; every particle with $|v_i|^2\ge2L$ has $\xi_i=v_i$ deterministically; every particle marked slow has $|v_i|^2\le2L$; and every particle marked fast has $|v_i|^2>L$. Call particle $i$ \emph{very slow} if $|v_i|^2\le\frac L4$ (so $\xi_i=*$ always). Since $\sum_i|v_i|^2=3N$ and $L\ge48$, at most $\frac{3N}{L}\le\frac{N}{16}$ particles have $|v_i|^2>L$, and at least $\frac34N$ particles are very slow.

Define the $\xi$-measurable bad event $\widetilde{\mathcal B}_L:=\{\sum_{i:\xi_i\ne*}|v_i|^2>\frac32N\}\subset\mathcal B_L$. Pointwise everywhere on $\mathcal S_N$, $\mathbf1_{\widetilde{\mathcal B}_L}F\log F\le\mathbf1_{\widetilde{\mathcal B}_L}F(\log F)_+\le\mathbf1_{\mathcal B_L}F(\log F)_+$, so if $\PP(\widetilde{\mathcal B}_L^c)=0$ then \eqref{eq:master-static} holds immediately. Assuming $\PP(\widetilde{\mathcal B}_L^c)>0$, let $J(\xi):=\{i:\xi_i\ne*\}$ ($n:=|J(\xi)|$) be the indices marked fast and $J^c(\xi)$ ($n':=N-n$) those marked slow. Let $\mathsf e:=\sum_{i\in J}|v_i|^2$ and $p:=\sum_{i\in J}v_i$. On $\widetilde{\mathcal B}_L^c$ ($\mathsf e\le\frac32N$), since every $i\in J$ has $|v_i|^2>L\ge48$, we have $n\le\frac{3N}{2L}\le\frac{N}{32}$, $n'=N-n\ge\frac{31}{32}N\ge11$, and the $n'$ slow particles lie on $\mathcal S_\xi:=\mathcal S_{n'}(-p/n',\tau)$ with
\[
3n'\tau=3N-\mathsf e-\frac{|p|^2}{n'}.
\]
By Cauchy--Schwarz $|p|^2\le n\mathsf e\le\frac{N}{32}\mathsf e$, so $1-\tau=\frac{1}{3n'}(\mathsf e-3n+\frac{|p|^2}{n'})\le\frac{\mathsf e}{2N}$ and $\tau\ge\frac14$. Let $g(\xi)$ be the unrestricted marginal Lebesgue density of $(v_i)_{i\in J}$ under $\pi_N$ ($g=1$ if $n=0$), and let $m$ be Lebesgue measure on $\{w\in\R^3:|w|^2>L\}$ plus unit mass at $*$. Conditioned on $\widetilde{\mathcal B}_L^c$, the marginal density $f(\xi)$ of $\xi$ with respect to $m^{\otimes N}$ and the conditional density $G_\xi$ of $V_{J^c}$ on $\mathcal S_\xi$ relative to $\pi_{\mathcal S_\xi}$ are
\[
f(\xi)=\frac{g(\xi)}{\PP(\widetilde{\mathcal B}_L^c)}\int_{\mathcal S_\xi}F(V)K(\xi\mid V)\dd\pi_{\mathcal S_\xi},\qquad
G_\xi(V_{J^c})=\frac{F(V)\prod_{j\in J^c}p_L(|v_j|^2)}{Z_F(\xi)},
\]
where $Z_F(\xi):=\int_{\mathcal S_\xi}F(V)\prod_{j\in J^c}p_L(|v_j|^2)\dd\pi_{\mathcal S_\xi}$ (the factor $\prod_{i\in J}(1-p_L(|v_i|^2))$ is constant on $\mathcal S_\xi$ and cancels). Hence, joint-law almost surely on $\widetilde{\mathcal B}_L^c$,
\[
\log F(V)=\log\PP(\widetilde{\mathcal B}_L^c)+\log f(\xi)-\log g(\xi)+\log G_\xi(V_{J^c})+\log\frac{1}{K(\xi\mid V)}.
\]
Taking expectations and using $\log\PP(\widetilde{\mathcal B}_L^c)\le0$ and $\E[\log F;\widetilde{\mathcal B}_L]\le\E_F[(\log F)_+;\mathcal B_L]$ yields
\begin{equation}\label{eq:static-Isum}
N\,h(F)\le\E_F\bigl[(\log F)_+\,;\,\mathcal B_L\bigr]+I_1+I_2+I_3+I_4,
\end{equation}
where $I_1:=\E[\log f(\xi);\widetilde{\mathcal B}_L^c]$, $I_2:=\E[\log\frac1{g(\xi)};\widetilde{\mathcal B}_L^c]$, $I_3:=\E[H(G_\xi);\widetilde{\mathcal B}_L^c]$, and $I_4:=\E[\log\frac{1}{K(\xi\mid V)};\widetilde{\mathcal B}_L^c]$.

\emph{The term $I_4$ (coin-flip entropy).} Conditioning on $V$,
\[
\E\Bigl[\log\frac{1}{K(\xi\mid V)}\,\Big|\,V\Bigr]=\sum_{i=1}^Nh_{\mathrm{bin}}\bigl(p_L(|v_i|^2)\bigr),
\]
where $h_{\mathrm{bin}}(t):=-t\log t-(1-t)\log(1-t)\in[0,\log2]$. Because $p_L(|v_i|^2)\in\{0,1\}$ outside $\{L<|v_i|^2<2L\}$, $h_{\mathrm{bin}}(p_L(|v_i|^2))$ vanishes outside $\{L<|v_i|^2<2L\}$ and is at most $\log2$ there, so
\[
I_4\le(\log2)\,\E_F\Bigl[\sum_{i=1}^N\mathbf1_{\{L<|v_i|^2<2L\}}\Bigr]\le\frac{\log2}{L}\,N\,\mathsf T_L(F)\le N\,\mathsf T_{L/7}(F).
\]

\emph{The term $I_2$ (spherical Jacobian).} For $n\ge1$ on $\widetilde{\mathcal B}_L^c$, the explicit marginal density of $n$ coordinates on $\mathcal S_N$ is
\[
g(\xi)=\Bigl(\frac{N}{n'}\Bigr)^{3/2}\frac{|S^{3n'-4}|}{|S^{3N-4}|}\,(3N)^{-\frac{3N-5}{2}}\,(3n'\tau)^{\frac{3n'-5}{2}},\qquad|S^{d-1}|=\frac{2\pi^{d/2}}{\Gamma(d/2)}.
\]
By Stirling's formula and $\tau\ge\frac14$, $\log\frac1{g(\xi)}\le Cn+\frac{3n'-5}{2}\log\frac1\tau\le C\mathsf e$ (since $n\le\frac{\mathsf e}{L}\le\mathsf e$ and $\log\frac1\tau\le C(1-\tau)_+\le C\frac{\mathsf e}{N}$). Taking expectations gives $I_2\le CN\,\mathsf T_L(F)\le CN\,\mathsf T_{L/7}(F)$.

\emph{The term $I_3$ (slow block via Theorem~\ref{thm:maxwell-lsi}).} On $\widetilde{\mathcal B}_L^c$, we have $n'\ge11\ge6$. Since $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$, approximating $\sqrt F$ in $\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ by $f_k\in C^\infty(\mathcal S_N)$ and passing to a subsequence identifies $\sqrt{G_\xi}=Z_F(\xi)^{-1/2}\sqrt F\prod_{r\in J^c}\psi(|v_r|^2/L)\in\mathscr D(\mathcal E_{\mathrm L,0}^{(n')})$ for a.e.\ $\xi\in\widetilde{\mathcal B}_L^c$, with product rule on each pair $\{i,j\}\subset J^c$:
\[
\nabla_{\Sph_{ij}}\sqrt{G_\xi}=Z_F(\xi)^{-1/2}\Bigl[\Bigl(\prod_{r\in J^c}\psi(|v_r|^2/L)\Bigr)\nabla_{\Sph_{ij}}\sqrt F+\sqrt F\,\nabla_{\Sph_{ij}}\Bigl(\prod_{r\in J^c}\psi(|v_r|^2/L)\Bigr)\Bigr].
\]
Applying Theorem~\ref{thm:maxwell-lsi} on $\mathcal S_\xi=\mathcal S_{n'}(-p/n',\tau)$ (using scale and translation invariance of $D_{\mathrm L,0}^{(n')}$) and $(a+b)^2\le2a^2+2b^2$ gives
\begin{align*}
H(G_\xi)&\le C_{\mathrm{abs}}\,n'\,D_{\mathrm L,0}^{(n')}(G_\xi)=\frac{16C_{\mathrm{abs}}}{n'-1}\sum_{\substack{i<j\\i,j\in J^c}}\int_{\mathcal S_\xi}\bigl|\nabla_{\Sph_{ij}}\sqrt{G_\xi}\bigr|^2\dd\pi_{\mathcal S_\xi}\\
&\le\frac{32C_{\mathrm{abs}}}{n'-1}\sum_{\substack{i<j\\i,j\in J^c}}\frac{1}{Z_F(\xi)}\int_{\mathcal S_\xi}\Bigl(\prod_{r\in J^c}p_L(|v_r|^2)\Bigr)\bigl|\nabla_{\Sph_{ij}}\sqrt F\bigr|^2\dd\pi_{\mathcal S_\xi}\\
&\quad+\frac{32C_{\mathrm{abs}}}{n'-1}\sum_{\substack{i<j\\i,j\in J^c}}\frac{1}{Z_F(\xi)}\int_{\mathcal S_\xi}F(V)\Bigl|\nabla_{\Sph_{ij}}\prod_{r\in J^c}\psi(|v_r|^2/L)\Bigr|^2\dd\pi_{\mathcal S_\xi}.
\end{align*}
In the first sum, every $r\in J^c$ in the support of $\prod_{r\in J^c}p_L(|v_r|^2)$ satisfies $|v_r|^2\le2L$, so $|v_i-v_j|^2\le8L$ and hence $1\le(8L)^{|\gamma|/2}|v_i-v_j|^\gamma$. Averaging over $\xi\in\widetilde{\mathcal B}_L^c$ cancels $Z_F(\xi)^{-1}$ against the marginal weight of $\xi$: since $\sum_{\xi}\mathbf1_{\{\xi_i=*,\xi_j=*\}}K(\xi\mid V)\le1$ and $n'-1\ge\frac12(N-1)$, the first sum contributes at most
\[
64C_{\mathrm{abs}}(8L)^{|\gamma|/2}\cdot\frac{1}{N-1}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^\gamma\bigl|\nabla_{\Sph_{ij}}\sqrt F\bigr|^2\dd\pi_N=4C_{\mathrm{abs}}(8L)^{|\gamma|/2}\,N\,D_{\mathrm L,\gamma}(F).
\]
In the second sum, for any pair $i<j$ in $J^c$, only $r\in\{i,j\}$ are differentiated by $\nabla_{\Sph_{ij}}$, so
\begin{multline*}
\Bigl|\nabla_{\Sph_{ij}}\prod_{r\in J^c}\psi(|v_r|^2/L)\Bigr|^2
\le 2\Bigl(\prod_{r\in J^c\setminus\{i\}}p_L(|v_r|^2)\Bigr)\bigl|\nabla_{\Sph_{ij}}\psi(|v_i|^2/L)\bigr|^2\\
+2\Bigl(\prod_{r\in J^c\setminus\{j\}}p_L(|v_r|^2)\Bigr)\bigl|\nabla_{\Sph_{ij}}\psi(|v_j|^2/L)\bigr|^2.
\end{multline*}
Because $\nabla_v\psi(|v|^2/L)$ is radial (parallel to $v$), we have
\[
|(v_i-v_j)\times\nabla_{v_i}\psi(|v_i|^2/L)|^2=\frac{|v_i\times v_j|^2}{|v_i|^2}|\nabla_{v_i}\psi(|v_i|^2/L)|^2\le|v_j|^2|\nabla_{v_i}\psi(|v_i|^2/L)|^2,
\]
and hence by \eqref{eq:psi-grad},
\[
\bigl|\nabla_{\Sph_{ij}}\psi(|v_i|^2/L)\bigr|^2=\frac14\bigl|(v_i-v_j)\times\nabla_{v_i}\psi(|v_i|^2/L)\bigr|^2\le\frac{8}{L}\,|v_j|^2\mathbf1_{\{L<|v_i|^2<2L\}}.
\]
Summing over $j\in J^c\setminus\{i\}$ uses $\frac{1}{n'-1}\sum_{j\in J^c}|v_j|^2\le\frac{3N}{n'-1}\le4$. Since $\prod_{r\in J^c\setminus\{i\}}p_L(|v_r|^2)\prod_{k\in J}(1-p_L(|v_k|^2))$ is the conditional probability of all labels $\xi_{\setminus\{i\}}$ given $V$, it sums over all $\xi_{\setminus\{i\}}$ to $1$ with no division by $p_L(|v_i|^2)$. Therefore, integrating the second sum over $\xi\in\widetilde{\mathcal B}_L^c$ contributes at most
\[
C\sum_{i=1}^N\int_{\mathcal S_N}\frac{1}{L}\,\mathbf1_{\{L<|v_i|^2<2L\}}\,F(V)\dd\pi_N\le\frac{CN}{L^2}\,\mathsf T_L(F)\le CN\,\mathsf T_{L/7}(F).
\]
Combining both sums gives $I_3\le C_\gamma\,N\,(L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)+\mathsf T_{L/7}(F))$.

\emph{The term $I_1$ (fast particles via the seven-particle logarithmic bound).} Since $F$ is bounded, $\mathcal S_N$ is compact, and on $\widetilde{\mathcal B}_L^c$ at most $\frac{N}{32}$ indices are marked fast (so $N-|J|\ge11\ge4$ and all joint densities of $(\xi_1,\dots,\xi_i)$ with respect to $m^{\otimes i}$ under $\PP(\,\cdot\mid\widetilde{\mathcal B}_L^c)$ are bounded with bounded support), the chain rule gives $I_1=\PP(\widetilde{\mathcal B}_L^c)\sum_{i=1}^N\E[\log f_i(\xi_i)\mid\widetilde{\mathcal B}_L^c]$, where $f_i$ is the conditional density of $\xi_i$ given $(\xi_1,\dots,\xi_{i-1})$. Conditioning on more information can only increase the mean of $\log f_i$ by convexity of $x\mapsto x\log x$.

For each $i\in\{1,\dots,N\}$, pick an ordered $6$-tuple $\mathbf j=(j_1,\dots,j_6)$ uniformly at random from the $\mathsf p$ ordered $6$-tuples of distinct very slow particles in $\{1,\dots,N\}\setminus\{i\}$, and reveal $\mathbf j$ together with all velocities $v_r$ and labels $\xi_r$ for $r\notin s:=\{i,j_1,\dots,j_6\}$. Because every very slow particle satisfies $\xi_r=*$ deterministically, this $\sigma$-algebra determines $(\xi_1,\dots,\xi_{i-1})$, and since $N\ge12$ (at least $\frac34N\ge9$ very slow particles), $\mathsf p\ge\prod_{r=1}^6(\frac34N-r)\ge c_0N^6$ for a constructive absolute constant $c_0>0$. Let $\mathsf e_{\setminus s}:=\sum_{r\notin s:\xi_r\ne*}|v_r|^2$, and consider a.e.\ realization of $(\mathbf j,V_{\setminus s},\xi_{\setminus s})$ under $\PP(\,\cdot\mid\widetilde{\mathcal B}_L^c)$ (so $\mathsf e_{\setminus s}\le\frac32N$). Let $\varphi=F_s$ be the conditional density of $V_s$ on the $17$-sphere $\mathcal S_s$ (with uniform measure $\pi_s$) under $F\dd\pi_N$ given $V_{\setminus s}$, and define the purely-$V_s$ events
\[
A_0:=\bigl\{V_s\in\mathcal S_s:|v_{j_1}|^2,\dots,|v_{j_6}|^2\le\tfrac L4\bigr\},\qquad
A_1:=A_0\cap\bigl\{|v_i|^2>L,\;\mathsf e_{\setminus s}+|v_i|^2\le\tfrac32N\bigr\}\subset A_0.
\]
Note that $\mathsf p$ is constant on $A_0$ (since $i$ is excluded, $j_1,\dots,j_6$ are very slow on $A_0$, and $V_{\setminus s}$ is fixed). Given $(V_{\setminus s},\xi_{\setminus s})$ with $\mathsf e_{\setminus s}\le\frac32N$ (before selecting $\mathbf j$), the admissible event that the six indices of $\mathbf j$ are very slow and $(V,\xi)\in\widetilde{\mathcal B}_L^c$ occurs when $V_s\in A_0$ and $\xi_i=*$ (conditional probability $p_L(|v_i|^2)$) or when $V_s\in A_1$ and $\xi_i=v_i$ (conditional probability $1-p_L(|v_i|^2)$); hence its exact conditional probability given the outside velocities and labels $(V_{\setminus s},\xi_{\setminus s})$ is
\[
a:=\int_{A_0}p_L(|v_i|^2)\,\varphi\dd\pi_s+\int_{A_1}\bigl(1-p_L(|v_i|^2)\bigr)\,\varphi\dd\pi_s\in(0,1].
\]

Let $\tilde f_i$ be the refined conditional density of $\xi_i$ with respect to $m$, set $\theta(V_s):=(1-p_L(|v_i|^2))\mathbf1_{A_1}(V_s)\in[0,1]$, and put $a_1:=\int_{\mathcal S_s}\theta\varphi\dd\pi_s\le a$. If $a_1=0$, then $\xi_i=*$ a.s.\ and $\int\tilde f_i\log\tilde f_i\dd m=0$. If $a_1>0$ (so $A_1\ne\emptyset$), then $\epsilon_s:=\sum_{r\in s}|v_r|^2>L$ and on $A_1$ we have $|v_i|>L^{1/2}$ while $|v_{j_1}|\le\frac12L^{1/2}$, so $|v_i-v_{j_1}|\ge\frac12L^{1/2}$ and $e_s\ge\frac12|v_i-v_{j_1}|^2\ge\frac L8\ge6$. Under $\pi_s$ on the $17$-sphere $\mathcal S_s$ of radius $e_s^{1/2}\ge\sqrt6$, the marginal Lebesgue density $q_s(w)$ of $v_i$ satisfies $q_s(w)\le C_{\mathrm{abs}}e_s^{-3/2}\le C_{\mathrm{abs}}$. On $\{|w|^2>L\}$, $\tilde f_i(w)=a^{-1}q_s(w)\widehat{\theta\varphi}(w)$, where $\widehat{\theta\varphi}(w)$ is the conditional $\pi_s$-average of $\theta\varphi$ given $v_i=w$, while $\tilde f_i(*)=1-\frac{a_1}{a}\in[0,1]$ contributes $\le0$. By Jensen's inequality for $x\log x$ on each fiber $\{v_i=w\}$, $\theta\varphi\log(\theta\varphi)\le\theta\varphi\log\varphi\le\eta(\varphi)+\theta\varphi$ (as $\theta\in[0,1]$ and $\eta\ge0$), and $a_1\log\frac1a\le a_1\log\frac{1}{a_1}\le\mathrm e^{-1}$, we obtain
\[
\int\tilde f_i\log\tilde f_i\dd m\le\frac1a\int_{\mathcal S_s}\theta\varphi\log\Bigl(\frac{C_{\mathrm{abs}}\,\theta\varphi}{a}\Bigr)\dd\pi_s\le\frac1a\bigl(H(\varphi)+1+\log^+C_{\mathrm{abs}}+\mathrm e^{-1}\bigr).
\]
Applying Lemma~\ref{lem:seven-log} \eqref{eq:seven-log-soft} to $\varphi$ on $\mathcal S_s$ gives
\[
H(\varphi)+C\le C_1\,\widetilde D_{\gamma,s}(\varphi)+C_\gamma\bigl(\log(2e_s+1)+1\bigr).
\]
Whenever $a_1>0$, we have $\epsilon_s>L\ge48$ (an event depending only on $V_{\setminus s}$) and $e_s\le\epsilon_s$, so $\log(2e_s+1)+1\le C\epsilon_s$. Because the conditional probability of choosing $\mathbf j$ and seeing $(V_{\setminus s},\xi_{\setminus s})$ under $\PP(\,\cdot\mid\widetilde{\mathcal B}_L^c)$ is the unconditional probability of $V_{\setminus s}$ times $\frac{a}{\mathsf p\,\PP(\widetilde{\mathcal B}_L^c)}\prod_{r\notin s}K_r(\xi_r\mid v_r)$, the factors $a$ and $\PP(\widetilde{\mathcal B}_L^c)$ cancel identically and summing over $\xi_{\setminus s}$ collapses $\prod_{r\notin s}K_r$ to $1$. Each unordered $7$-tuple $s$ is counted at most $7!$ times, $\mathsf p\ge c_0N^6$, and each unordered pair $\{r,r'\}$ lies in $\binom{N-2}{5}$ $7$-tuples with $\frac{\binom{N-2}{5}}{\binom{N}{7}}\cdot\frac{16}{42}=\frac{16}{N(N-1)}$, giving the exact average
\begin{equation}\label{eq:7tuple-avg}
\frac{1}{\binom{N}{7}}\sum_{|s|=7}\E_F\bigl[\widetilde D_{\gamma,s}(F_s)\bigr]\le D_{\mathrm L,\gamma}(F).
\end{equation}
Moreover, $\epsilon_s\mathbf1_{\{\epsilon_s>L\}}\le7\sum_{r\in s}|v_r|^2\mathbf1_{\{|v_r|^2>L/7\}}$, whose expectation is at most $49\,\mathsf T_{L/7}(F)$. Hence
\[
I_1\le C_\gamma\,N\,\bigl(D_{\mathrm L,\gamma}(F)+\mathsf T_{L/7}(F)\bigr).
\]
Substituting the bounds on $I_1,I_2,I_3,I_4$ into \eqref{eq:static-Isum} and dividing by $N$ proves \eqref{eq:master-static} for every bounded symmetric density $F$.

\emph{Extension to general symmetric $F$ with $H(F)<\infty$.} For $R\ge2$, define $F_R:=c_R^{-1}\min(F,R)$ with $c_R:=\int_{\mathcal S_N}\min(F,R)\dd\pi_N\uparrow1$. By dominated convergence, since $|\min(F,R)\log\min(F,R)|\le\mathrm e^{-1}+F\log^+F\in L^1(\pi_N)$, we have $h(F_R)\to h(F)$ and $\E_{F_R}[(\log F_R)_+;\mathcal B_L]\to\E_F[(\log F)_+;\mathcal B_L]$ as $R\to\infty$. Meanwhile $\mathsf T_{L/7}(F_R)\le c_R^{-1}\mathsf T_{L/7}(F)$, and since $\sqrt{\min(F,R)}=\min(\sqrt F,\sqrt R)$ is a $1$-Lipschitz normal contraction preserving $\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$, we have $D_{\mathrm L,\gamma}(F_R)\le c_R^{-1}D_{\mathrm L,\gamma}(F)$. Passing $R\to\infty$ finishes the proof.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$N$}{N} and nonlinear static Landau inequalities}\label{sec:static-cor}
Recall $\eta(x):=x\log x-x+1\ge0$, $\Psi_k(V):=1+\frac1N\sum_{i=1}^N|v_i|^{2k}$, $M_{2k}(F):=\E_F[|v_1|^{2k}]$, and $u_k(F):=\frac1N\int_{\mathcal S_N}\eta(F)\Psi_k\dd\pi_N$; similarly, for $\beta\in(0,2]$ and $a>0$, set $\Psi_{\beta,a}(V):=\frac1N\sum_{i=1}^N\mathrm e^{a|v_i|^\beta}$, $E_{\beta,a}(F):=\E_F[\mathrm e^{a|v_1|^\beta}]$, and $u_{\beta,a}(F):=\frac1N\int_{\mathcal S_N}\eta(F)\Psi_{\beta,a}\dd\pi_N$.

\begin{theorem}[Uniform-in-$N$ $L^{|\gamma|/2}$-scaling static Landau inequalities]\label{thm:static-N}
Let $-4\le\gamma\le0$. There exist constructive constants $C_\gamma\ge1$, $c_\gamma>0$, $c_{k,\gamma}>0$, and $C_{\beta,a,\gamma}\ge1$ (each depending only on its indicated subscripts) such that for all $N\ge6$, all $L\ge48$, and every symmetric probability density $F$ on $\mathcal S_N$ with $H(F)<\infty$:
\begin{enumerate}
\item[(a)] \emph{(Bounded densities $F\le\mathrm e^{KN}$, $K\ge0$.)}
\begin{equation}\label{eq:static-N-K}
h(F)\le C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,(1+K)\,\mathsf T_{L/7}(F).
\end{equation}
In particular, for every $k>1$,
\begin{equation}\label{eq:static-N-K-poly}
D_{\mathrm L,\gamma}(F)\ge c_{k,\gamma}\,\frac{h(F)^{1+\frac{|\gamma|}{2(k-1)}}}{\bigl((1+K)\,M_{2k}(F)\bigr)^{\frac{|\gamma|}{2(k-1)}}},
\end{equation}
and for every $\beta\in(0,2]$ and $a>0$ (interpreting the right-hand side as $0$ when $h(F)=0$),
\begin{equation}\label{eq:static-N-K-exp}
D_{\mathrm L,\gamma}(F)\ge c_\gamma\,\frac{h(F)}{\Bigl(1+\frac2a\log\frac{C_{\beta,a,\gamma}\,(1+K)\,E_{\beta,a}(F)}{h(F)}\Bigr)^{\frac{|\gamma|}{\beta}}}.
\end{equation}
\item[(b)] \emph{(Unbounded densities via weighted entropy, with no additive $1/N$ remainder.)} For every $k>1$,
\begin{equation}\label{eq:static-N-uk}
h(F)\le C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,7^{k-1}\,L^{-(k-1)}\bigl(u_k(F)+M_{2k}(F)\bigr),
\end{equation}
and consequently
\begin{equation}\label{eq:static-N-uk-opt}
D_{\mathrm L,\gamma}(F)\ge c_{k,\gamma}\,\frac{h(F)^{1+\frac{|\gamma|}{2(k-1)}}}{\bigl(u_k(F)+M_{2k}(F)\bigr)^{\frac{|\gamma|}{2(k-1)}}}.
\end{equation}
Similarly, for every $\beta\in(0,2]$ and $a>0$, setting $\widetilde A_{\beta,a}:=\max\{1,(\frac{4}{a\beta\mathrm e})^{2/\beta}\}$,
\begin{equation}\label{eq:static-N-uexp}
h(F)\le C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,\widetilde A_{\beta,a}\,\mathrm e^{-\frac a2(L/7)^{\beta/2}}\bigl(u_{\beta,a}(F)+E_{\beta,a}(F)\bigr),
\end{equation}
and consequently (interpreting the right-hand side as $0$ when $h(F)=0$)
\begin{equation}\label{eq:static-N-uexp-opt}
D_{\mathrm L,\gamma}(F)\ge c_\gamma\,\frac{h(F)}{\Bigl(1+\frac2a\log\frac{C_{\beta,a,\gamma}\,(u_{\beta,a}(F)+E_{\beta,a}(F))}{h(F)}\Bigr)^{\frac{|\gamma|}{\beta}}}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(a) On $\mathcal B_L$, $\frac1N\sum_i|v_i|^2\mathbf1_{\{|v_i|^2>L\}}>\frac32$, so by Markov's inequality $\PP_F(\mathcal B_L)\le\frac23\mathsf T_L(F)\le\frac23\mathsf T_{L/7}(F)$. Since $F\le\mathrm e^{KN}$, $\frac1N\E_F[(\log F)_+;\mathcal B_L]\le K\PP_F(\mathcal B_L)\le\frac23K\,\mathsf T_{L/7}(F)$, proving \eqref{eq:static-N-K}. For \eqref{eq:static-N-K-poly}, $\mathsf T_{L/7}(F)\le(L/7)^{-(k-1)}M_{2k}(F)$; choosing $L:=\max\{48,\,7(\frac{2C_\gamma(1+K)M_{2k}(F)}{h(F)})^{\frac{1}{k-1}}\}$ (noting $h(F)\le K\le\frac13(1+K)M_{2k}(F)$ since $M_{2k}(F)\ge3^k$, so the $L=48$ branch gives $D_{\mathrm L,\gamma}(F)\ge c_\gamma h(F)\ge c_\gamma h(F)^{1+\frac{|\gamma|}{2(k-1)}}/((1+K)M_{2k}(F))^{\frac{|\gamma|}{2(k-1)}}$) yields \eqref{eq:static-N-K-poly}. For \eqref{eq:static-N-K-exp}, $|v|^2\le\widetilde A_{\beta,a}\mathrm e^{\frac a2|v|^\beta}$ gives $\mathsf T_{L/7}(F)\le\widetilde A_{\beta,a}\mathrm e^{-\frac a2(L/7)^{\beta/2}}E_{\beta,a}(F)$; assuming $h(F)>0$ and choosing $L:=\max\{48,\,7(\frac2a\log\frac{2C_\gamma\widetilde A_{\beta,a}(1+K)E_{\beta,a}(F)}{h(F)})^{2/\beta}\}$ (noting $h(F)\le(1+K)E_{\beta,a}(F)$ and $2C_\gamma\widetilde A_{\beta,a}\ge2$, so the logarithm is strictly positive) gives \eqref{eq:static-N-K-exp}.

(b) On $\mathcal B_L$, $1<\frac23L^{-(k-1)}\frac1N\sum_i|v_i|^{2k}\le\frac23L^{-(k-1)}\Psi_k(V)$, so $x(\log x)_+\le\eta(x)+x$ gives
\[
\frac1N\E_F\bigl[(\log F)_+\,;\,\mathcal B_L\bigr]\le\frac23\,L^{-(k-1)}\bigl(u_k(F)+1+M_{2k}(F)\bigr)\le 2L^{-(k-1)}\bigl(u_k(F)+M_{2k}(F)\bigr).
\]
Together with $\mathsf T_{L/7}(F)\le7^{k-1}L^{-(k-1)}M_{2k}(F)$ and $h(F)\le u_k(F)$ (since $\Psi_k\ge1$), optimizing $L\ge48$ as in~(a) yields \eqref{eq:static-N-uk} and \eqref{eq:static-N-uk-opt}. Similarly, $1<\frac23\widetilde A_{\beta,a}\mathrm e^{-\frac a2L^{\beta/2}}\Psi_{\beta,a}(V)$ on $\mathcal B_L$ and $h(F)\le u_{\beta,a}(F)$ (since $\Psi_{\beta,a}\ge1$) yield \eqref{eq:static-N-uexp} and \eqref{eq:static-N-uexp-opt}.
\end{proof}

We now pass to $N\to\infty$ via convolution convexity to obtain the $L^{|\gamma|/2}$-scaling nonlinear Landau entropy-production inequality on $\R^3$ with constructive entropy-cap-independent constants and no smoothness, lower-bound, $L^\infty$, or Fisher-information assumptions. Let $M(v):=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$, and for a measurable probability density $f$ on $\R^3$ write $\mathsf T_\lambda(f):=\int_{\{|v|^2>\lambda\}}|v|^2f(v)\dd v$, $M_{2k}(f):=\int_{\R^3}|v|^{2k}f(v)\dd v$, $E_{\beta,a}(f):=\int_{\R^3}\mathrm e^{a|v|^\beta}f(v)\dd v$, and for $-3\le\gamma\le0$ define
\begin{equation}\label{eq:DL-nl-def}
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f):=2\iint_{\R^3\times\R^3}|v-w|^{\gamma+2}\bigl|\Pi(v-w)\bigl(\sqrt{f(w)}\,\nabla\sqrt{f(v)}-\sqrt{f(v)}\,\nabla\sqrt{f(w)}\bigr)\bigr|^2\dd v\dd w
\end{equation}
whenever $\sqrt f\in H^1_{\mathrm{loc}}(\R^3)$ (and $D_{\mathrm L,\gamma}^{\mathrm{nl}}(f):=+\infty$ otherwise). For smooth positive $f$, \eqref{eq:DL-nl-def} coincides with $\frac12\iint|v-w|^{\gamma+2}|\Pi(v-w)(\nabla\log f(v)-\nabla\log f(w))|^2f(v)f(w)\dd v\dd w$.

\begin{theorem}[Nonlinear $L^{|\gamma|/2}$-scaling Landau inequality on $\R^3$]\label{thm:static-nl}
Let $-3\le\gamma\le0$. There exist constructive constants $C_\gamma\ge1$, $c_\gamma>0$, $c_{k,\gamma}>0$, and $C_{\beta,a,\gamma}\ge1$ (each depending only on its indicated subscripts) such that for \emph{every} measurable probability density $f$ on $\R^3$ with $\int_{\R^3}vf(v)\dd v=0$, $\int_{\R^3}|v|^2f(v)\dd v=3$, and $H(f\,|\,M)<\infty$:
\begin{enumerate}
\item[(a)] For every $L\ge48$ such that $\mathsf T_{L/6}(f)<\frac14$,
\begin{equation}\label{eq:nl-linear}
H(f\,|\,M)\le C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)+C_\gamma\,\mathsf T_{L/42}(f).
\end{equation}
\item[(b)] If $M_{2k}(f)<\infty$ for some $k>1$, then
\begin{equation}\label{eq:nl-poly}
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)\ge c_{k,\gamma}\,\frac{H(f\,|\,M)\,\min\bigl(1,\,H(f\,|\,M)\bigr)^{\frac{|\gamma|}{2(k-1)}}}{M_{2k}(f)^{\frac{|\gamma|}{2(k-1)}}}.
\end{equation}
\item[(c)] If $E_{\beta,a}(f)<\infty$ for some $\beta\in(0,2]$ and $a>0$ (interpreting the right-hand side as $0$ when $H(f\,|\,M)=0$), then
\begin{equation}\label{eq:nl-exp}
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)\ge c_\gamma\,\frac{H(f\,|\,M)}{\Bigl(1+\frac2a\log\frac{C_{\beta,a,\gamma}\,E_{\beta,a}(f)}{\min(1,\,H(f\,|\,M))}\Bigr)^{\frac{|\gamma|}{\beta}}}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
We may assume $D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)<\infty$ (so $\sqrt f\in H^1_{\mathrm{loc}}(\R^3)$). Fix $L\ge48$ with $\mathsf T_{L/6}(f)<\frac14$ and fix $\delta\in(0,\frac14]$. For each $N\ge6$, let $v_1,\dots,v_N$ be i.i.d.\ with density $f$, let $\bar v=\frac1N\sum_{i=1}^Nv_i$, $\theta=\frac1{3N}\sum_{i=1}^N|v_i-\bar v|^2>0$ a.s., and define $\mathcal G_\delta:=\{|\bar v|\le\delta,\;|\theta-1|\le\delta\}$. By the weak law of large numbers, $\PP(\mathcal G_\delta^c)\to0$ as $N\to\infty$.

Let $q_N(s,e)$ be the Lebesgue density of $(S_N,E_N)=(\sum_{i=1}^Nv_i,\sum_{i=1}^N|v_i|^2)\in\R^3\times(0,\infty)$ under $f^{\otimes N}$ and $q_N^0(s,e)$ its density under $M^{\otimes N}$. Then $(\bar v,\theta)$ has densities $p_N(\bar v,\theta)=3N^4q_N(N\bar v,N|\bar v|^2+3N\theta)$ and $p_N^0(\bar v,\theta)=3N^4q_N^0(N\bar v,N|\bar v|^2+3N\theta)$, with ratio $r_N:=p_N/p_N^0=q_N/q_N^0$. At $N=3$, under $M^{\otimes3}$ the sum $S_3\sim\mathcal N(0,3I_3)$ and centered energy $E_3-|S_3|^2/3\sim\chi_6^2$ are independent with bounded densities, so $\sup_{(s,e)}q_3^0\le C_0<\infty$. By data processing for relative entropy, $\int_{\R^4}q_3\log(q_3/q_3^0)\le 3H(f\,|\,M)<\infty$. Using $q_3\log(q_3/q_3^0)=q_3^0\eta(q_3/q_3^0)+q_3-q_3^0$ on $\{q_3>1\}$, we obtain
\[
\int_{\R^4}q_3\log^+q_3=\int_{\{q_3>1\}}q_3\log\frac{q_3}{q_3^0}+\int_{\{q_3>1\}}q_3\log q_3^0\le 3H(f\,|\,M)+1+\log^+C_0=:K_f<\infty.
\] Writing $q_N=q_3*\mu_{N-3}$ (where $\mu_{N-3}$ is the law of $(S_{N-3}',E_{N-3}')$), Jensen's inequality for the convex function $\phi_+(x)=x\log^+x$ gives
\[
\int_{\mathcal G_\delta}p_N\log p_N\dd\bar v\dd\theta\le\log(3N^4)+\int_{\R^4}\phi_+(q_N)\dd s\dd e\le\log(3N^4)+K_f.
\]
Under $M^{\otimes N}$, $\bar v\sim\mathcal N(0,\frac1NI_3)$ and $3N\theta\sim\chi_{3N-3}^2$ are independent, so Stirling's formula gives $-\frac1N\log p_N^0(\bar v,\theta)\le 3\delta^2+O(\frac{\log N}{N})$ on $\mathcal G_\delta$. Adding the two estimates yields
\begin{equation}\label{eq:nl-rN}
\limsup_{N\to\infty}\frac1N\E\bigl[\log r_N(\bar v,\theta)\,;\,\mathcal G_\delta\bigr]\le 3\delta^2.
\end{equation}

Let $F^{\bar v,\theta}$ be the conditional density of the rescaled velocities $w_i:=\theta^{-1/2}(v_i-\bar v)\in\mathcal S_N$ given $(\bar v,\theta)$ relative to $\pi_N$. Since $\log\frac{f^{\otimes N}(V)}{M^{\otimes N}(V)}=\log r_N(\bar v,\theta)+\log F^{\bar v,\theta}(W)$ and $\frac1N\sum_{i=1}^N\log\frac{f(v_i)}{M(v_i)}\to H(f\,|\,M)$ in $L^1$, combining $\PP(\mathcal G_\delta^c)\to0$ with \eqref{eq:nl-rN} gives
\begin{equation}\label{eq:nl-lhs}
\liminf_{N\to\infty}\E\bigl[h(F^{\bar v,\theta})\,;\,\mathcal G_\delta\bigr]\ge H(f\,|\,M)-3\delta^2.
\end{equation}

Because $\sqrt f\in H^1_{\mathrm{loc}}(\R^3)$, the tensor product $\prod_{i=1}^N\sqrt{f(v_i)}$ lies in $H^1(B_R^N)$ on every ball $B_R\subset\R^3$, so under the smooth diffeomorphism $(\bar v,\theta,W)\mapsto\bar v+\theta^{1/2}W$ on $\mathcal G_\delta$ we have $\sqrt{F^{\bar v,\theta}}\in H^1(\mathcal S_N)\subset\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ for a.e.\ $(\bar v,\theta)\in\mathcal G_\delta$. Applying Proposition~\ref{prop:master-static} to $F^{\bar v,\theta}$ on $\mathcal G_\delta$ and taking expectations gives
\begin{multline}\label{eq:nl-rhs}
\E\bigl[h(F^{\bar v,\theta})\,;\,\mathcal G_\delta\bigr]\le\frac1N\E\bigl[(\log F^{\bar v,\theta}(W))_+\,;\,\mathcal B_L\cap\mathcal G_\delta\bigr]\\
+C_\gamma\,L^{|\gamma|/2}\,\E\bigl[D_{\mathrm L,\gamma}(F^{\bar v,\theta})\,;\,\mathcal G_\delta\bigr]+C_\gamma\,\E\bigl[\mathsf T_{L/7}(F^{\bar v,\theta})\,;\,\mathcal G_\delta\bigr].
\end{multline}
On $\mathcal G_\delta$, we have $\theta\ge\frac34$ and $|\bar v|\le\frac14$, hence $|w_i|^2=\theta^{-1}|v_i-\bar v|^2\le3|v_i|^2+1$.
\begin{itemize}
\item \emph{Bad set term.} If $|w_i|^2>L\ge48$, then $|v_i|^2>\frac{L-1}{3}>\frac L6$ and $|w_i|^2\le4|v_i|^2$, so $\frac1N\sum_{i=1}^N|w_i|^2\mathbf1_{\{|w_i|^2>L\}}\le\frac4N\sum_{i=1}^N|v_i|^2\mathbf1_{\{|v_i|^2>L/6\}}\to4\mathsf T_{L/6}(f)<1<\frac32$ in probability, giving $\PP(\mathcal B_L\cap\mathcal G_\delta)\to0$. Using $(\log F^{\bar v,\theta})_+\le\sum_{i=1}^N|\log\frac{f(v_i)}{M(v_i)}|+(\log r_N(\bar v,\theta))_-$, the first term divided by $N$ is uniformly integrable (by the $L^1$ law of large numbers) and hence its integral over $\mathcal B_L\cap\mathcal G_\delta$ tends to $0$, while $\frac1N\E[(\log r_N)_-]\le\frac{1}{\mathrm eN}\to0$. Thus the bad-set term vanishes as $N\to\infty$.
\item \emph{Dissipation term.} Because $\sqrt{F^{\bar v,\theta}}\in H^1(\mathcal S_N)$ for a.e.\ $(\bar v,\theta)\in\mathcal G_\delta$, $D_{\mathrm L,\gamma}(F^{\bar v,\theta})$ coincides with \eqref{eq:DL-gamma-H1}, and collisions preserve $(\bar v,\theta)$ while scaling pair production by $\theta^{\gamma/2}$ under $v_i=\bar v+\theta^{1/2}w_i$. By Fubini's theorem on $\mathcal G_\delta$ (and exhausting $\{|\bar v|\le j,\;1/j\le\theta\le j\}$ globally),
\[
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f)=\E\bigl[\theta^{\gamma/2}\,D_{\mathrm L,\gamma}(F^{\bar v,\theta})\bigr]\ge(1+\delta)^{\gamma/2}\,\E\bigl[D_{\mathrm L,\gamma}(F^{\bar v,\theta})\,;\,\mathcal G_\delta\bigr].
\]
\item \emph{Energy tail term.} If $|w_i|^2>\frac L7\ge\frac{48}{7}$ on $\mathcal G_\delta$, then $|v_i|^2>\frac{L/7-1}{3}>\frac{L}{42}>1$ and $|w_i|^2\le4|v_i|^2$, so $\E[\mathsf T_{L/7}(F^{\bar v,\theta});\mathcal G_\delta]\le 4\mathsf T_{L/42}(f)$.
\end{itemize}
Combining \eqref{eq:nl-lhs} and \eqref{eq:nl-rhs}, letting $N\to\infty$, and then sending $\delta\downarrow0$ proves \eqref{eq:nl-linear}.

Finally, let $C_0:=C_\gamma+1>1$ where $C_\gamma\ge1$ is the constant in \eqref{eq:nl-linear}, and assume $H(f\,|\,M)>0$. For~(b), set
\[
L:=48\,\Bigl(\frac{4C_0\,M_{2k}(f)}{\min(1,\,H(f\,|\,M))}\Bigr)^{\frac{1}{k-1}}\ge48.
\]
Then $\mathsf T_{L/6}(f)\le(6/48)^{k-1}\frac{\min(1,H(f|M))}{4C_0}<\frac14$ and $C_0\mathsf T_{L/42}(f)\le C_0(42/48)^{k-1}\frac{\min(1,H(f|M))}{4C_0}\le\frac14H(f\,|\,M)$, so \eqref{eq:nl-linear} yields \eqref{eq:nl-poly}. For~(c), set $\widetilde A_{\beta,a}:=\max(1,(\frac{4}{a\beta\mathrm e})^{2/\beta})$ and
\[
L:=\max\Bigl\{48,\;42\Bigl(\frac2a\log\frac{4C_0\widetilde A_{\beta,a}E_{\beta,a}(f)}{\min(1,\,H(f\,|\,M))}\Bigr)^{2/\beta}\Bigr\}.
\]
Then $\mathsf T_{L/6}(f)\le\mathsf T_{L/42}(f)\le\widetilde A_{\beta,a}\mathrm e^{-\frac a2(L/42)^{\beta/2}}E_{\beta,a}(f)\le\frac{\min(1,H(f|M))}{4C_0}<\frac14$ and $C_0\mathsf T_{L/42}(f)\le\frac14H(f\,|\,M)$, so \eqref{eq:nl-linear} gives \eqref{eq:nl-exp}.
\end{proof}

\begin{remark}[Optimality of the $N^{-|\gamma|/2}$ and $L^{|\gamma|/2}$ static exponents]\label{rem:static-sharp}
Both static scaling exponents in this section are optimal:
\begin{enumerate}
\item[(a)] \emph{Optimality of $N^{-|\gamma|/2}$ in Corollary~\ref{cor:uncond-mlsi} (even for symmetric densities).} Let $-4\le\gamma\le0$ and $N\ge6$, set $\psi(s):=((s-2)(\frac94-s))_+^2$, and define $F(V):=Z_N^{-1}\psi(|v_1|^2/N)^2$ on $\mathcal S_N$ and its symmetrization $F_{\mathrm{sym}}(V):=\frac1N\sum_{i=1}^N F(\tau_{1i}V)$. Under $\pi_N$, $t:=\frac{|v_1|^2}{3(N-1)}\sim\mathrm{Beta}(\frac32,\frac{3N-6}{2})$ has density proportional to $t^{1/2}(1-t)^M$ ($M:=\frac{3N-8}{2}\ge5$), and $s=|v_1|^2/N\in[2,\frac94]$ maps into $t\in[t_0,\frac{9}{10}]$ with $t_0:=\frac{2N}{3(N-1)}\ge\frac23$. Writing $x:=s-2\in[0,\frac14]$ and $\alpha_N:=\frac{N}{N-3}\in(1,2]$, we have $\mathrm e^{-4x}\le1-\alpha_Nx=\frac{1-t}{1-t_0}\le\mathrm e^{-x}$, whence $\int_0^{1/4}\psi'(2+x)^2s^{1/2}\mathrm e^{-Mx}\dd x\le CM^{-3}$ while $\int_0^{1/8}\psi(2+x)^2s^{1/2}\mathrm e^{-4Mx}\dd x\ge cM^{-5}$, giving $R_N:=\int_{\mathcal S_N}\psi'(|v_1|^2/N)^2\dd\pi_N/Z_N\le CN^2$. On $A:=\operatorname{supp}(F)=\{|v_1|^2\in[2N,\frac94N]\}$, $\sum_{j=2}^N|v_j|^2=3N-|v_1|^2\le N$, so $|v_1-v_j|\ge(\sqrt2-1)\sqrt N$ for every $j\ge2$. Since $\nabla_{v_j}\sqrt F=0$ ($j\ge2$) and $|(v_1-v_j)\times\nabla_{v_1}\sqrt F|^2\le\frac{4}{N^2}|v_1|^2|v_j|^2Z_N^{-1}\psi'(|v_1|^2/N)^2$, summing over $j\ge2$ and using convexity of $D_{\mathrm L,\gamma}$ gives
\[
D_{\mathrm L,\gamma}(F_{\mathrm{sym}})\le D_{\mathrm L,\gamma}(F)\le\frac{16}{N(N-1)}\bigl((\sqrt2-1)\sqrt N\bigr)^\gamma\cdot\frac94\,R_N\le C_\gamma\,N^{-|\gamma|/2}.
\]
Meanwhile, $\pi_N(A)\le\PP(\mathrm{Beta}(\frac32,\frac{3N-6}{2})\ge\frac23)\le CN^{3/2}3^{-\frac{3N-8}{2}}$, so Jensen's inequality gives $H(F)\ge\log(1/\pi_N(A))\ge c_0N-C\log N$; by symmetry and $F_{\mathrm{sym}}\ge F/N$, $H(F_{\mathrm{sym}})=\int F\log F_{\mathrm{sym}}\dd\pi_N\ge H(F)-\log N$, whence $h(F_{\mathrm{sym}})\ge c>0$ for all $N\ge N_0$. Thus $D_{\mathrm L,\gamma}(F_{\mathrm{sym}})/h(F_{\mathrm{sym}})\le C_\gamma'N^{-|\gamma|/2}$.
\item[(b)] \emph{Optimality of $L^{|\gamma|/2}$ in Theorem~\ref{thm:static-nl} and Proposition~\ref{prop:master-static}.} Let $-3\le\gamma\le0$ (using the positive $C^3$ radial mixture $f_R$ constructed below). Fix $\tilde\psi(r):=c_0((r-1)(2-r))_+^2$ normalized so $\int_{\R^3}\tilde\psi(|u|)^2\dd u=1$, set $m_2:=\int_{\R^3}|u|^2\tilde\psi(|u|)^2\dd u$, and for $R\ge10$ define the radial mixture $f_R(v):=h_1(v)+h_2(v)$ with $h_2(v):=\varepsilon_R R^{-3}\tilde\psi(|v|/R)^2$, $\varepsilon_R:=\frac{1}{2m_2R^2}$, $h_1(v):=(1-\varepsilon_R)M_{\theta_R}(v)$, and $\theta_R:=\frac{5}{6(1-\varepsilon_R)}\to\frac56$ (so $\int f_R=1$, $\int vf_R=0$, $\int|v|^2f_R=3$). For $L:=169R^2$ ($L/42>4R^2$), $h_2$ vanishes on $\{|v|^2>L/42\}$, so $\mathsf T_{L/6}(f_R)\le\mathsf T_{L/42}(f_R)\le C\mathrm e^{-cR^2}\to0$, while $H(f_R\,|\,M)\ge\int_{|v|\le R}h_1\log(h_1/M)-\mathrm e^{-1}\int_{|v|>R}M\to H(M_{5/6}\,|\,M)>0$. Writing $\nabla\log f_R(v)=\alpha(|v|)v$ and $\Delta\alpha(v):=\alpha(|v|)+\frac{1}{\theta_R}$, we have $(v-w)\times(\nabla\log f_R(v)-\nabla\log f_R(w))=(\Delta\alpha(v)-\Delta\alpha(w))(v\times w)$, with $\Delta\alpha=0$ outside $\{R<|v|<2R\}$ and $f_R(v)\Delta\alpha(v)^2\le C(h_2(v)+R^{-4}\varepsilon_R R^{-3}\tilde\psi'(|v|/R)^2)$, so $\int f_R\Delta\alpha^2\dd v\le C\varepsilon_R\le CR^{-2}$. Splitting $w$ into $\{|w|\le R/2\}$ (where $|v-w|\ge R/2$ and $|v\times w|^2\le4R^2|w|^2$) and $\{|w|>R/2\}$ (where $h_1(w)\le C\mathrm e^{-cR^2}$ and $|v\times w|^2\le4R^2|v-w|^2$ gives $\int_{|w|<2R}|v-w|^{\gamma+2}h_2(w)\dd w\le C_\gamma\varepsilon_RR^{2-|\gamma|}$) yields $D_{\mathrm L,\gamma}^{\mathrm{nl}}(f_R)\le C_\gamma R^{-|\gamma|}=C_\gamma'L^{-|\gamma|/2}$. Hence no exponent strictly smaller than $|\gamma|/2$ can hold in \eqref{eq:nl-linear}, and consequently (via the $N\to\infty$ passage of Theorem~\ref{thm:static-nl}) no uniform-in-$N$ exponent strictly smaller than $|\gamma|/2$ can hold in \eqref{eq:master-static}.
\end{enumerate}
\end{remark}

\section{Canonical semigroup and sharp uniform-in-\texorpdfstring{$N$}{N} moment propagation}\label{sec:moments}

In this section we construct the canonical $N$-particle Landau Markov semigroup for all soft and Coulomb potentials $-3\le\gamma\le0$ (and all $N\ge3$), establish self-contained uniform-in-$N$ moment and Gaussian/weighted-entropy propagation for $-2\le\gamma\le0$, prove uniform-in-$N$ global-in-time polynomial moment propagation without chaos or $L^\infty$ bounds throughout the very-soft and Coulomb regime $-3\le\gamma<-2$, and show that the single-time entropy-dissipation moment threshold $k_*(\alpha)=1+\frac{4}{\alpha}$ (corresponding to $M_{10}$ for physical Coulomb $\gamma=-3$) is sharp.

Throughout this section we write $\eta(x):=x\log x-x+1\ge0$, $\Psi_k(V):=1+\frac1N\sum_{i=1}^N|v_i|^{2k}$, $u_k(F):=\frac1N\int_{\mathcal S_N}\eta(F)\Psi_k\dd\pi_N$, $\Psi_{2,a}(V):=\frac1N\sum_{i=1}^N\mathrm e^{a|v_i|^2}$, $E_{2,a}(F):=\E_F[\mathrm e^{a|v_1|^2}]$, and $u_{2,a}(F):=\frac1N\int_{\mathcal S_N}\eta(F)\Psi_{2,a}\dd\pi_N$. For very soft and Coulomb potentials we write $\gamma=-2-\alpha$ with $\alpha\in(0,1]$ (so $\alpha=1$ is physical three-dimensional Coulomb $\gamma=-3$), and we use the smooth polynomial observables
\[
\Phi_k(V):=\frac1N\sum_{i=1}^N\phi_k(|v_i|^2),\qquad \phi_k(s):=(1+s)^k,\qquad \widetilde M_{2k}(F):=\int_{\mathcal S_N}\Phi_k(V)\,F(V)\dd\pi_N(V),
\]
for real $k>1$, noting that $M_{2k}(F)\le\widetilde M_{2k}(F)\le 2^{k-1}(1+M_{2k}(F))$ and $\Phi_k\in C^\infty(\mathcal S_N)$ for every real $k>1$.

\subsection{Canonical \texorpdfstring{$N$}{N}-particle Landau semigroup for \texorpdfstring{$-3\le\gamma\le0$}{-3 <= gamma <= 0}}\label{sec:moments-semigroup}

Fix $N\ge3$ and $-3\le\gamma\le0$. For $\varepsilon\in(0,1]$ and $\delta\in(0,1]$, set
\[
A_\varepsilon(z):=(|z|^2+\varepsilon)^{\gamma/2}\bigl(|z|^2I_3-z\otimes z\bigr)\in C^\infty(\R^3;\R^{3\times3}),
\]
and define the regularized $N$-particle Landau generators on $\mathcal S_N$ by $\mathcal L_{\mathrm L,\varepsilon,\delta}:=\mathcal L_{\mathrm L,\varepsilon}+\delta\Delta_{\mathcal S_N}$, where $\Delta_{\mathcal S_N}$ is the Laplace--Beltrami operator on $\mathcal S_N$ and
\begin{equation}\label{eq:landau-reg-gen}
\mathcal L_{\mathrm L,\varepsilon}u(V):=\frac{1}{N-1}\sum_{1\le i<j\le N}(\nabla_{v_i}-\nabla_{v_j})\cdot\Bigl(A_\varepsilon(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u(V)\Bigr),
\end{equation}
with associated Dirichlet forms $\mathcal E_{\mathrm L,\varepsilon}(u):=\langle-\mathcal L_{\mathrm L,\varepsilon}u,u\rangle_{L^2(\pi_N)}$ and $\mathcal E_{\mathrm L,\varepsilon,\delta}(u):=\mathcal E_{\mathrm L,\varepsilon}(u)+\delta\|\nabla_{\mathcal S_N}u\|_{L^2(\pi_N)}^2$ on $C^\infty(\mathcal S_N)$.

\begin{lemma}[Monotone closed-form Landau semigroup for $-3\le\gamma\le0$]\label{lem:semigroup}
Fix $N\ge3$ and $-3\le\gamma\le0$.
\begin{enumerate}
\item[(a)] For each $\varepsilon\in(0,1]$, as $\delta\downarrow0$ the smooth uniformly elliptic Markov semigroups $S_t^{\varepsilon,\delta}=\mathrm e^{t\mathcal L_{\mathrm L,\varepsilon,\delta}}$ converge strongly in $L^2(\pi_N)$ (uniformly on compact time intervals) to the self-adjoint Markov semigroup $S_t^\varepsilon$ associated with the Friedrichs closure $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ of $(\mathcal E_{\mathrm L,\varepsilon},C^\infty(\mathcal S_N))$.
\item[(b)] As $\varepsilon\downarrow0$, the closed forms $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ increase monotonically to a densely defined closed Markovian form $\mathcal E_{\mathrm L,\gamma}(u):=\sup_{\varepsilon\in(0,1]}\overline{\mathcal E_{\mathrm L,\varepsilon}}(u)$ containing $C^\infty(\mathcal S_N)$, and $S_t^\varepsilon\to S_t$ strongly in $L^2(\pi_N)$ uniformly on compact time intervals. The limiting self-adjoint Markov semigroup $S_t$ preserves symmetry, nonnegativity, mass, and $L^p(\pi_N)$ bounds ($1\le p\le\infty$).
\item[(c)] For every probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$ (not necessarily symmetric) and all $0\le t_1\le t_2$,
\begin{equation}\label{eq:entropy-dissip-coulomb}
h\bigl(S_{t_2}F_0\bigr)+\int_{t_1}^{t_2}D_{\mathrm L,\gamma}\bigl(S_sF_0\bigr)\dd s\le h\bigl(S_{t_1}F_0\bigr),
\end{equation}
where $D_{\mathrm L,\gamma}(G):=\frac4N\mathcal E_{\mathrm L,\gamma}(\sqrt G)$ coincides with the static entropy-production functional of Section~\ref{sec:static}.
\item[(d)] Every radial smooth observable $\Phi(V)=\frac1N\sum_{i=1}^N\phi(|v_i|^2)$ ($\phi\in C^2([0,\infty))$) belongs to the $L^2(\pi_N)$ operator domain $\mathscr D(\mathcal L_{\mathrm L,\gamma})$ of the generator $\mathcal L_{\mathrm L,\gamma}$ of $S_t$, with $\mathcal L_{\mathrm L,\varepsilon}\Phi\to\mathcal L_{\mathrm L,\gamma}\Phi$ strongly in $L^2(\pi_N)$ as $\varepsilon\downarrow0$ and pointwise almost everywhere
\begin{equation}\label{eq:landau-radial-id}
\mathcal L_{\mathrm L,\gamma}\Phi(V)=\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\mathcal Q_{ij,0}^\phi(v_i,v_j),
\end{equation}
where for $\varepsilon\in[0,1]$ and $z=v-w$,
\begin{multline}\label{eq:landau-Qij}
\mathcal Q_{ij,\varepsilon}^\phi(v,w):=4(|z|^2+\varepsilon)^{\gamma/2}\Bigl[\bigl(\phi''(|v|^2)+\phi''(|w|^2)\bigr)|v\times w|^2\\
-\bigl(\phi'(|v|^2)-\phi'(|w|^2)\bigr)\bigl(|v|^2-|w|^2\bigr)\Bigr].
\end{multline}
\end{enumerate}
\end{lemma}
\begin{proof}
For $u\in C^\infty(\mathcal S_N)$ and $\varepsilon\in(0,1]$, the collision-sphere vector fields $A_\varepsilon(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u$ are tangent to $\mathcal S_N$ (since $A_\varepsilon(z)z=0$), so integration by parts against the rotation-invariant measure $\pi_N$ gives
\[
\mathcal E_{\mathrm L,\varepsilon}(u)=\frac{1}{N-1}\sum_{1\le i<j\le N}\int_{\mathcal S_N}(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|v_i-v_j|^2\bigl|\Pi_{(v_i-v_j)^\perp}(\nabla_{v_i}-\nabla_{v_j})u\bigr|^2\dd\pi_N.
\]
Under $\pi_N$ ($N\ge3$), writing $w_1=\frac{v_1-v_2}{\sqrt2}\in\R^3$ in an orthogonal Jacobi basis of $\{V\in(\R^3)^N:\sum_{i=1}^Nv_i=0\}$ shows that $Z:=\frac{|v_1-v_2|^2}{6N}\in[0,1]$ follows the $\mathrm{Beta}(\frac32,\frac{3N-6}{2})$ law (with $\frac{3N-6}{2}\ge\frac32>0$). Since $\gamma\ge-3>-5$, we have $\frac32+1+\frac\gamma2\ge1>0$ and hence $\int_{\mathcal S_N}|v_1-v_2|^{\gamma+2}\dd\pi_N=(6N)^{1+\gamma/2}\E[Z^{1+\gamma/2}]<\infty$. Because $(|z|^2+\varepsilon)^{\gamma/2}|z|^2\le|z|^{\gamma+2}$ (as $\gamma\le0$),
\[
\sup_{\varepsilon\in(0,1]}\mathcal E_{\mathrm L,\varepsilon}(u)\le 2N\,\|\nabla_{\mathcal S_N}u\|_\infty^2\int_{\mathcal S_N}|v_1-v_2|^{\gamma+2}\dd\pi_N<\infty\qquad(\forall\,u\in C^\infty(\mathcal S_N)).
\]
For fixed $\varepsilon\in(0,1]$ and $\lambda>0$, the closed forms $\mathcal E_{\mathrm L,\varepsilon,\delta}$ decrease monotonically as $\delta\downarrow0$, so the positive self-adjoint resolvents $R_\lambda^{\varepsilon,\delta}=(I-\lambda\mathcal L_{\mathrm L,\varepsilon,\delta})^{-1}$ increase strongly to a bounded self-adjoint contraction $R_\lambda^\varepsilon$. For every $f\in L^2(\pi_N)$ and $w\in C^\infty(\mathcal S_N)$, $\langle R_\lambda^{\varepsilon,\delta}f,f\rangle\ge\langle2w,f\rangle-\|w\|^2-\lambda\mathcal E_{\mathrm L,\varepsilon,\delta}(w)\to\langle2w,f\rangle-\|w\|^2-\lambda\mathcal E_{\mathrm L,\varepsilon}(w)$, while $\mathcal E_{\mathrm L,\varepsilon,\delta}\ge\overline{\mathcal E_{\mathrm L,\varepsilon}}$ yields the reverse variational inequality; since $C^\infty(\mathcal S_N)$ is a core for $\overline{\mathcal E_{\mathrm L,\varepsilon}}$, $R_\lambda^\varepsilon$ is the resolvent of $\overline{\mathcal E_{\mathrm L,\varepsilon}}$, proving (a) by Trotter--Kato.

As $\varepsilon\downarrow0$, $(r^2+\varepsilon)^{\gamma/2}\uparrow r^\gamma$ monotonically, so the closed forms $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ increase monotonically and remain uniformly bounded on the dense subspace $C^\infty(\mathcal S_N)$. Moreover, for every fixed $\varepsilon\in(0,1]$, the weight $(|v_i-v_j|^2+\varepsilon)^{\gamma/2}\in[(6N+1)^{\gamma/2},\varepsilon^{\gamma/2}]$ is uniformly bounded above and below by positive constants on $\mathcal S_N$, so $\mathscr D(\overline{\mathcal E_{\mathrm L,\varepsilon}})=\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ with identical weak angular gradients $\nabla_{\Sph_{ij}}u\in L^2(\pi_N)$ and $\overline{\mathcal E_{\mathrm L,\varepsilon}}(u)=\frac{4}{N-1}\sum_{i<j}\int_{\mathcal S_N}(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|\nabla_{\Sph_{ij}}u|^2\dd\pi_N$. Letting $\varepsilon\downarrow0$ by monotone convergence identifies $\mathcal E_{\mathrm L,\gamma}(u)=\sup_{\varepsilon\in(0,1]}\overline{\mathcal E_{\mathrm L,\varepsilon}}(u)=\frac{4}{N-1}\sum_{i<j}\int_{\mathcal S_N}|v_i-v_j|^\gamma|\nabla_{\Sph_{ij}}u|^2\dd\pi_N$ for $u\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ (and $+\infty$ otherwise), so $D_{\mathrm L,\gamma}(G)=\frac4N\mathcal E_{\mathrm L,\gamma}(\sqrt G)$ coincides identically with \eqref{eq:DL-gamma-def}. Hence $\mathcal E_{\mathrm L,\gamma}$ is a densely defined closed Markovian form (closedness follows from lower semicontinuity of each $\overline{\mathcal E_{\mathrm L,\varepsilon}}$). For every $\lambda>0$, the resolvents $R_\lambda^\varepsilon$ decrease strongly to a positive self-adjoint contraction $R_\lambda$; for every fixed $\varepsilon_0\in(0,1]$, the variational maximizers $v_\varepsilon=R_\lambda^\varepsilon f$ satisfy $\sup_{0<\varepsilon\le\varepsilon_0}\overline{\mathcal E_{\mathrm L,\varepsilon_0}}(v_\varepsilon)\le\lambda^{-1}\|f\|^2$, so by lower semicontinuity their limit $v=R_\lambda f$ lies in $\mathscr D(\mathcal E_{\mathrm L,\gamma})$ and attains the limiting variational maximum, whence $R_\lambda=(I-\lambda\mathcal L_{\mathrm L,\gamma})^{-1}$ and Trotter--Kato proves (b).

For (c), let $F_0\in C^\infty(\mathcal S_N)$ be strictly positive, and fix $0<\varepsilon\le\varepsilon_0\le1$ and $\delta>0$. The smooth positive solution $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$ satisfies
\[
h\bigl(F_{\varepsilon,\delta}(t)\bigr)+\frac4N\int_0^t\overline{\mathcal E_{\mathrm L,\varepsilon_0}}\bigl(\sqrt{F_{\varepsilon,\delta}(s)}\bigr)\dd s\le h\bigl(F_{\varepsilon,\delta}(t)\bigr)+\frac4N\int_0^t\mathcal E_{\mathrm L,\varepsilon,\delta}\bigl(\sqrt{F_{\varepsilon,\delta}(s)}\bigr)\dd s=h(F_0).
\]
Since $|\sqrt a-\sqrt b|^2\le|a-b|$ for $a,b\ge0$, strong $L^1(\pi_N)$ convergence $F_{\varepsilon,\delta}(s)\to F_\varepsilon(s)\to F(s)$ implies $\sqrt{F_{\varepsilon,\delta}(s)}\to\sqrt{F_\varepsilon(s)}\to\sqrt{F(s)}$ in $L^2(\pi_N)$. Applying $L^2$-lower semicontinuity of $\overline{\mathcal E_{\mathrm L,\varepsilon_0}}$ and Fatou's lemma as $\delta\downarrow0$ and $\varepsilon\downarrow0$, then letting $\varepsilon_0\downarrow0$ by monotone convergence, yields \eqref{eq:entropy-dissip-coulomb} for $t_1=0$ and smooth positive $F_0$. Approximating any probability density $F_0$ with $H(F_0)<\infty$ by $\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,M,\eta}$ (where $F_{0,M,\eta}=(1-\eta)c_M^{-1}\min(F_0,M)+\eta$, $r\downarrow0$, $\eta\downarrow0$, $M\to\infty$) extends \eqref{eq:entropy-dissip-coulomb} to $t_1=0$, and the semigroup property yields all $0\le t_1\le t_2$.

For (d), a direct computation for a pair $(v,w)$ with $z=v-w$ uses $A_\varepsilon(z)z=0$, hence
\begin{equation}\label{eq:landau-pair-grad}
A_\varepsilon(z)(\nabla_v-\nabla_w)\bigl(\phi(|v|^2)+\phi(|w|^2)\bigr)=2\bigl(\phi'(|v|^2)-\phi'(|w|^2)\bigr)A_\varepsilon(z)v,
\end{equation}
together with $\nabla_z\cdot A_\varepsilon(z)=-2(|z|^2+\varepsilon)^{\gamma/2}z$, $\operatorname{tr}A_\varepsilon(z)=2(|z|^2+\varepsilon)^{\gamma/2}|z|^2$, $v\cdot A_\varepsilon(z)v=(|z|^2+\varepsilon)^{\gamma/2}|v\times w|^2$, and $|z|^2-2z\cdot v=-(|v|^2-|w|^2)$, to give $\mathcal L_{\mathrm L,\varepsilon}\Phi=\frac{1}{N(N-1)}\sum_{i<j}\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)$. On the compact sphere $\mathcal S_N$, $|v\times w|\le|v||z|$ and $|\phi'(|v|^2)-\phi'(|w|^2)|\le C_{\phi,N}|z|$, so $|\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)|\le C_{\phi,N}'(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|v_i-v_j|^2\le C_{\phi,N}'|v_i-v_j|^{\gamma+2}$. Because $Z=\frac{|v_1-v_2|^2}{6N}\sim\mathrm{Beta}(\frac32,\frac{3N-6}{2})$ and $\gamma\ge-3$, we have $2(\gamma+2)\ge-2>-3$, so $\int_{\mathcal S_N}|v_1-v_2|^{2(\gamma+2)}\dd\pi_N<\infty$. By dominated convergence, $\mathcal L_{\mathrm L,\varepsilon}\Phi\to\mathcal L_{\mathrm L,0}^\phi\Phi:=\frac{1}{N(N-1)}\sum_{i<j}\mathcal Q_{ij,0}^\phi(v_i,v_j)$ strongly in $L^2(\pi_N)$ as $\varepsilon\downarrow0$. For every $u\in\mathscr D(\mathcal E_{\mathrm L,\gamma})$, polarizing the monotone convergence $\overline{\mathcal E_{\mathrm L,\varepsilon}}(w)\uparrow\mathcal E_{\mathrm L,\gamma}(w)$ yields $\mathcal E_{\mathrm L,\gamma}(\Phi,u)=\lim_{\varepsilon\downarrow0}\overline{\mathcal E_{\mathrm L,\varepsilon}}(\Phi,u)=\lim_{\varepsilon\downarrow0}\langle-\mathcal L_{\mathrm L,\varepsilon}\Phi,u\rangle=\langle-\mathcal L_{\mathrm L,0}^\phi\Phi,u\rangle$. Hence $\Phi\in\mathscr D(\mathcal L_{\mathrm L,\gamma})$ with $\mathcal L_{\mathrm L,\gamma}\Phi=\mathcal L_{\mathrm L,0}^\phi\Phi$.
\end{proof}

\subsection{Linear-in-time moment propagation for \texorpdfstring{$-3\le\gamma\le0$}{-3 <= gamma <= 0} and Gaussian propagation for \texorpdfstring{$-2\le\gamma\le0$}{-2 <= gamma <= 0}}\label{sec:moments-linear}

In the moderately soft regime $-2\le\gamma\le0$, $|v_i-v_j|^{\gamma+2}$ is nonsingular at $r=0$, so the exact radial identity \eqref{eq:landau-Qij} gives pointwise Povzner bounds for every polynomial moment $k>1$ and for the Gaussian weight $\Psi_{2,a_*}$ at $a_*=\frac{1}{2000}$. In the very-soft and Coulomb regime $\gamma=-2-\alpha$ ($\alpha\in(0,1]$), $|v_i-v_j|^{\gamma+2}=|v_i-v_j|^{-\alpha}$ diverges as $r=|v_i-v_j|\to0$. Our key observation is that on every collision sphere $\Sph_{ij}$ (fixed pair midpoint $m_{ij}=\frac{v_i+v_j}{2}$ and fixed pair energy $\widetilde S_{ij}=2+|v_i|^2+|v_j|^2$), both $r$ and $\widetilde S_{ij}$ are conserved. Splitting pairs across a collision-invariant radius $r=\rho(\widetilde S_{ij})$ introduces \emph{zero boundary terms} when integrating by parts once on the inner region $\{r<\rho(\widetilde S_{ij})\}$, turning the singular weight $r^{-\alpha}$ into the regular weight $r^{2-\alpha}$ ($r^{+1}$ at Coulomb $\gamma=-3$) controlled by $\sqrt{D_{\mathrm L,\gamma}(F)}$, while choosing $\rho(\widetilde S)=\Lambda\widetilde S^{-\frac{2-\alpha}{2\alpha}}$ absorbs the entire outer comparable-pair region $\{r\ge\rho(\widetilde S)\}$ into the negative asymmetric Povzner term $-c_k\widetilde M_{2k-2-\alpha}$.

\begin{proposition}[Uniform-in-$N$ linear-in-time polynomial moment propagation]\label{prop:moment-linear}
Let $N\ge4$.
\begin{enumerate}
\item[(a)] \emph{(Moderately soft potentials, $-2\le\gamma\le0$, any real $k>1$.)} There exists $C_{k,\gamma}>0$ (independent of $N$) such that for every symmetric probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$ and all $t\ge0$, the canonical Landau solution $F(t)=S_tF_0$ satisfies
\begin{equation}\label{eq:moment-modsoft}
\widetilde M_{2k}\bigl(F(t)\bigr)\le \widetilde M_{2k}(F_0)+C_{k,\gamma}\,t,\qquad u_k\bigl(F(t)\bigr)\le 2^k\,u_k(F_0)+C_{k,\gamma}\,t\,h(F_0),
\end{equation}
and hence $M_{2k}(F(t))\le 2^{k-1}(1+M_{2k}(F_0))+C_{k,\gamma}\,t$. (When $k\ge2$, using $\phi(s)=s^k$ directly yields $M_{2k}(F(t))\le M_{2k}(F_0)+C_{k,\gamma}\,t$ and $u_k(F(t))\le u_k(F_0)+C_{k,\gamma}\,t\,h(F_0)$.)
\item[(b)] \emph{(Very soft and Coulomb potentials, $\gamma=-2-\alpha$, $\alpha\in(0,1]$.)} Set
\[
k_{\mathrm{lin}}(\alpha):=1+\frac{\alpha}{2}+\frac{2}{\alpha}\qquad\Bigl(\text{so }k_{\mathrm{lin}}(1)=\tfrac72\text{ for Coulomb }\gamma=-3\Bigr).
\]
For every real $k\in[2,k_{\mathrm{lin}}(\alpha)]$, there exists $C_{k,\gamma}>0$ (independent of $N$) such that for every symmetric probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$ and all $t\ge0$,
\begin{equation}\label{eq:moment-linear}
\widetilde M_{2k}\bigl(F(t)\bigr)\le 2\,\widetilde M_{2k}(F_0)+C_{k,\gamma}\bigl(1+h(F_0)\bigr)\,t.
\end{equation}
In particular, for physical three-dimensional Coulomb Landau ($\gamma=-3$, $k=\frac72$),
\begin{equation}\label{eq:coulomb-M7}
M_7\bigl(F(t)\bigr)\le 2^{7/2}\bigl(M_7(F_0)+1\bigr)+C\bigl(1+h(F_0)\bigr)\,t\qquad(\forall\,N\ge4,\;\forall\,t\ge0).
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
We first prove (a). Let $-2\le\gamma\le0$, $k>1$, $\phi(s)=\phi_k(s)=(1+s)^k$, $\tilde s_i:=1+|v_i|^2$, and $R_k:=\max\{4,\,3^{\frac{1}{k-1}},\,8(k-1),\,(8(k-1))^{\frac{1}{k-1}}\}$. For any pair $(v_i,v_j)$ with $r_{ij}=|v_i-v_j|$:
\begin{itemize}
\item \emph{Asymmetric pairs ($\tilde s_i\ge R_k\tilde s_j$ or $\tilde s_j\ge R_k\tilde s_i$).} If $\tilde s_i\ge R_k\tilde s_j$, then $(\tilde s_i^{k-1}-\tilde s_j^{k-1})(\tilde s_i-\tilde s_j)\ge(1-R_k^{-(k-1)})(1-R_k^{-1})\tilde s_i^k\ge\frac12\tilde s_i^k$, while $(k-1)(\tilde s_i^{k-2}+\tilde s_j^{k-2})|v_i\times v_j|^2\le(k-1)(\tilde s_i^{k-1}\tilde s_j+\tilde s_j^{k-1}\tilde s_i)\le(k-1)(R_k^{-1}+R_k^{-(k-1)})\tilde s_i^k\le\frac14\tilde s_i^k$, so the bracket in \eqref{eq:landau-Qij} is at most $-\frac{k}{4}\tilde s_i^k\le0$. On $\{|v_i|^2\ge 13R_k,\;|v_j|^2\le 12\}$ (at least $\frac34 N$ indices $j$ satisfy $|v_j|^2\le12$ by Markov on $\sum|v_j|^2=3N$), we have $r_{ij}^2+\varepsilon\le 5\tilde s_i$, so $(r_{ij}^2+\varepsilon)^{\gamma/2}\ge 5^{\gamma/2}\tilde s_i^{\gamma/2}$, giving at most $-2c_{k,\gamma}\frac1N\sum_{i=1}^N\tilde s_i^{k-|\gamma|/2}+C_{k,\gamma}^{(1)}$.
\item \emph{Comparable pairs ($\frac{1}{R_k}\tilde s_j<\tilde s_i<R_k\tilde s_j$).} Dropping the nonpositive second term in \eqref{eq:landau-Qij} and using $\tilde s_i^{k-2}+\tilde s_j^{k-2}\le 2R_k^{|k-2|/2}(\tilde s_i\tilde s_j)^{(k-2)/2}$ and $(r_{ij}^2+\varepsilon)^{\gamma/2}|v_i\times v_j|^2\le r_{ij}^{\gamma+2}\tilde s_i^{1/2}\tilde s_j^{1/2}\le(2\sqrt{1+R_k})^{\gamma+2}(\tilde s_i\tilde s_j)^{1+\gamma/4}$ (since $\gamma+2\in[0,2]$) gives $\mathcal Q_{ij,\varepsilon}^\phi\le C_{k,\gamma}^{(2)}(\tilde s_i\tilde s_j)^{s/2}$ with $s:=k-\frac{|\gamma|}{2}$. Summing over $i<j$ and dividing by $N(N-1)$ yields at most $C_{k,\gamma}^{(2)}(\frac1N\sum\tilde s_i^{s/2})^2$. If $s\le2$, since $\tilde s_i\ge1$ we have $\tilde s_i^{s/2}\le\tilde s_i$ and this is at most $16C_{k,\gamma}^{(2)}$; if $s>2$, writing $s=2\theta+2s(1-\theta)$ with $2(1-\theta)=\frac{s-2}{s-1}\in(0,1)$ and applying H\"older and Young absorbs it into $c_{k,\gamma}\frac1N\sum\tilde s_i^{k-|\gamma|/2}+C_{k,\gamma}^{(3)}$.
\end{itemize}
Thus $\mathcal L_{\mathrm L,\varepsilon}\Phi_k(V)\le C_{k,\gamma}$ pointwise on $\mathcal S_N$, uniformly in $\varepsilon\in(0,1]$ and $N\ge4$. For smooth strictly positive symmetric $F_0$ and $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$, the diffusion chain rule $\frac{\dd}{\dd t}\eta(F_{\varepsilon,\delta})\le\mathcal L_{\mathrm L,\varepsilon,\delta}\eta(F_{\varepsilon,\delta})$ and self-adjointness give $\frac{\dd}{\dd t}\widetilde M_{2k}(F_{\varepsilon,\delta})\le C_{k,\gamma}+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty$ and $\frac{\dd}{\dd t}\bigl(\frac1N\int\eta(F_{\varepsilon,\delta})\Phi_k\dd\pi_N\bigr)\le(C_{k,\gamma}+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty)h(F_0)$. Integrating in $t$, sending $\delta\downarrow0$ and $\varepsilon\downarrow0$, using $\frac12\Psi_k\le\Phi_k\le 2^{k-1}\Psi_k$, and approximating general $F_0$ via $\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,M,\eta}$ proves \eqref{eq:moment-modsoft} (and the identical argument with $\phi(s)=s^k$ gives the unshifted bound for $k\ge2$).

We now prove (b). Fix $\alpha\in(0,1]$, $k\in[2,k_{\mathrm{lin}}(\alpha)]$, and write $\phi(s)=\phi_k(s)=(1+s)^k$. For a pair $(v_i,v_j)$, set $s_i=|v_i|^2$, $\tilde s_i=1+|v_i|^2\ge1$, $\widetilde S_{ij}=\tilde s_i+\tilde s_j=2+|v_i|^2+|v_j|^2$, $z_{ij}=v_i-v_j$, and $r_{ij}=|z_{ij}|$. Set
\[
\sigma:=\frac{2-\alpha}{\alpha}\in[1,\infty),\qquad R_k:=\max\{4,\,8(k-1)\}.
\]
For a parameter $\Lambda\ge1$ (to be fixed depending only on $k,\alpha$), define the collision-invariant cutoff radius and pair partition
\[
\rho(\widetilde S):=\Lambda\,\widetilde S^{-\sigma/2},\qquad \mathcal R_B:=\bigl\{(v,w):|v-w|<\rho(\widetilde S)\bigr\},\qquad \mathcal R_A:=\bigl\{(v,w):|v-w|\ge\rho(\widetilde S)\bigr\}.
\]
Set $S_0(\Lambda):=\max\{13R_k,\,(4\Lambda)^{\frac{2}{1+\sigma}},\,100\}$. Whenever $\widetilde S\ge S_0(\Lambda)$, we have $\rho(\widetilde S)/\widetilde S^{1/2}=\Lambda\widetilde S^{-(1+\sigma)/2}\le\frac14$.

Fix $\varepsilon\in(0,1]$ and any smooth strictly positive symmetric density $F\in C^\infty(\mathcal S_N)$. By \eqref{eq:landau-radial-id}--\eqref{eq:landau-Qij},
\[
\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N=\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}F\,\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)\dd\pi_N=\mathcal I_A+\mathcal I_B,
\]
splitting each pair integral into $\mathcal R_A$ and $\mathcal R_B$.

\emph{Step 1: Pointwise bound on $\mathcal R_A$ (exact absorption into negative Povzner).}
Fix $V\in\mathcal S_N$ and partition the pairs $(i,j)\in\mathcal R_A$ into asymmetric ($\tilde s_i\ge R_k\tilde s_j$ or $\tilde s_j\ge R_k\tilde s_i$) and comparable ($\frac{1}{R_k}\tilde s_j<\tilde s_i<R_k\tilde s_j$).
\begin{itemize}
\item \emph{Asymmetric pairs in $\mathcal R_A$.} If $\tilde s_i\ge R_k\tilde s_j$, then $(\tilde s_i^{k-1}-\tilde s_j^{k-1})(\tilde s_i-\tilde s_j)\ge(1-R_k^{-(k-1)})(1-R_k^{-1})\tilde s_i^k\ge\frac{9}{16}\tilde s_i^k\ge\frac12\tilde s_i^k$ (as $R_k\ge4$, $k\ge2$), while $(k-1)(\tilde s_i^{k-2}+\tilde s_j^{k-2})|v_i\times v_j|^2\le 2(k-1)\tilde s_i^{k-1}\tilde s_j\le\frac14\tilde s_i^k$. Thus the bracket in \eqref{eq:landau-Qij} is at most $-\frac{k}{4}\tilde s_i^k\le0$, so every asymmetric pair in $\mathcal R_A$ contributes $\le0$. By Markov's inequality on $\sum_{j=1}^N|v_j|^2=3N$, at least $\frac34N$ indices satisfy $|v_j|^2\le12$ (hence $\tilde s_j\le13$). For every $i$ with $|v_i|^2\ge S_0(\Lambda)$ and every $j$ with $|v_j|^2\le12$, we have $j\ne i$, $\tilde s_i>13R_k\ge R_k\tilde s_j$, and
\[
r_{ij}\ge|v_i|-|v_j|\ge\Bigl(1-\frac{\sqrt{12}}{10}\Bigr)|v_i|>0.65|v_i|,\qquad \widetilde S_{ij}=2+|v_i|^2+|v_j|^2\le 1.14|v_i|^2,
\]
so $r_{ij}>\frac14\widetilde S_{ij}^{1/2}\ge\rho(\widetilde S_{ij})$, placing every such pair in $\mathcal R_A$. Moreover, $r_{ij}^2+\varepsilon\le(2|v_i|)^2+1\le 5\tilde s_i$, so $(r_{ij}^2+\varepsilon)^{\gamma/2}\ge 5^{-(1+\alpha/2)}\tilde s_i^{-(1+\alpha/2)}$. Summing over all such pairs yields at most
\[
-\frac{1}{N(N-1)}\cdot\frac{3N}{4}\cdot 4\cdot 5^{-(1+\alpha/2)}\cdot\frac{k}{4}\sum_{|v_i|^2\ge S_0(\Lambda)}\tilde s_i^{k-1-\alpha/2}\le -c_1\,\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}+C_1(\Lambda),
\]
where $c_1:=\frac{3k}{4}5^{-(1+\alpha/2)}>0$ is independent of $\Lambda,N,\varepsilon$, and $C_1(\Lambda):=c_1(1+S_0(\Lambda))^{k-1-\alpha/2}$.
\item \emph{Comparable pairs in $\mathcal R_A$.} Dropping the nonpositive second term in \eqref{eq:landau-Qij} and using $|v_i\times v_j|^2\le r_{ij}^2|v_i||v_j|\le r_{ij}^2\tilde s_i^{1/2}\tilde s_j^{1/2}$, $(r_{ij}^2+\varepsilon)^{\gamma/2}\le r_{ij}^{-2-\alpha}$, $\tilde s_i^{k-2}+\tilde s_j^{k-2}\le 2R_k^{(k-2)/2}(\tilde s_i\tilde s_j)^{(k-2)/2}$, $\widetilde S_{ij}\le(1+R_k)(\tilde s_i\tilde s_j)^{1/2}$, and $r_{ij}^{-\alpha}\le\Lambda^{-\alpha}\widetilde S_{ij}^{\alpha\sigma/2}=\Lambda^{-\alpha}\widetilde S_{ij}^{1-\alpha/2}$ (since $\alpha\sigma=2-\alpha$), each comparable pair in $\mathcal R_A$ satisfies
\[
\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)\le C_2\,\Lambda^{-\alpha}\,(\tilde s_i\tilde s_j)^{\frac{q_A}{2}},\qquad q_A:=k-\frac{\alpha}{2},
\]
with $C_2=C_2(k,\alpha)$ independent of $\Lambda,N,\varepsilon$. Summing over $1\le i<j\le N$, dividing by $N(N-1)$ (using $\frac{N}{2(N-1)}\le1$), and applying Cauchy--Schwarz with $\frac1N\sum_{i=1}^N\tilde s_i=4$ (noting that $\frac{q_A}{2}=\frac12+\frac{k-1-\alpha/2}{2}$ identically) gives
\begin{align*}
C_2\Lambda^{-\alpha}\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{q_A/2}\Bigr)^2
&\le C_2\Lambda^{-\alpha}\Bigl(\frac1N\sum_{i=1}^N\tilde s_i\Bigr)\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}\Bigr)\\
&=\frac{4C_2\Lambda^{-\alpha}}{N}\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}.
\end{align*}
\end{itemize}
Choosing $\Lambda=\Lambda_{k,\alpha}:=\max\{1,(4C_2/c_1)^{1/\alpha}\}$ absorbs the comparable $\mathcal R_A$ contribution completely into the negative asymmetric term, yielding the pointwise bound $\mathcal I_A\le C_1(\Lambda_{k,\alpha})$.

\emph{Step 2: Collision-sphere integration by parts on $\mathcal R_B$.}
Fix an unordered pair $\{i,j\}$. Disintegrating $\pi_N$ by fixing $(v_l)_{l\notin\{i,j\}}$, the midpoint $m_{ij}=\frac{v_i+v_j}{2}$, and the relative speed $r_{ij}=|v_i-v_j|$ yields fibers isomorphic to the collision sphere $\Sph_{ij}$ with uniform measure, along which $A_\varepsilon(z_{ij})(\nabla_i-\nabla_j)$ is purely tangential and $\widetilde S_{ij}=2+2|m_{ij}|^2+\frac12r_{ij}^2$ is constant. Hence $\mathbf1_{\mathcal R_B}$ is constant on every fiber $\Sph_{ij}$, and fiberwise integration by parts on the closed manifold $\Sph_{ij}$ (with zero boundary term) followed by Fubini gives
\[
\int_{\mathcal S_N}F\,\mathbf1_{\mathcal R_B}\,\mathcal Q_{ij,\varepsilon}^\phi\dd\pi_N=-2\int_{\mathcal S_N}\mathbf1_{\mathcal R_B}\sqrt F\,\bigl(A_\varepsilon^{1/2}(\nabla_i-\nabla_j)\sqrt F\bigr)\cdot\bigl(A_\varepsilon^{1/2}(\nabla_i-\nabla_j)(\phi_i+\phi_j)\bigr)\dd\pi_N,
\]
where $\phi_i=\phi(s_i)$. By \eqref{eq:landau-pair-grad}, the mean value theorem $|\tilde s_i^{k-1}-\tilde s_j^{k-1}|\le(k-1)\widetilde S_{ij}^{k-2}|s_i-s_j|\le(k-1)\sqrt2\,\widetilde S_{ij}^{k-3/2}r_{ij}$, and $|v_i\times v_j|^2\le\widetilde S_{ij}r_{ij}^2$, we have uniformly in $\varepsilon\in(0,1]$:
\begin{equation}\label{eq:ibp-weight}
\bigl|A_\varepsilon(z_{ij})^{1/2}(\nabla_i-\nabla_j)(\phi_i+\phi_j)\bigr|^2=4\bigl(\phi'(s_i)-\phi'(s_j)\bigr)^2(r_{ij}^2+\varepsilon)^{\gamma/2}|v_i\times v_j|^2\le 8k^2(k-1)^2\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}.
\end{equation}
Since $D_{\mathrm L,\varepsilon}(F):=\frac4N\mathcal E_{\mathrm L,\varepsilon}(\sqrt F)=\frac{4}{N(N-1)}\sum_{i<j}\int_{\mathcal S_N}|A_\varepsilon^{1/2}(\nabla_i-\nabla_j)\sqrt F|^2\dd\pi_N$, Cauchy--Schwarz over $(i,j)$ and $V\in\mathcal S_N$ yields
\begin{equation}\label{eq:IB-cs}
\mathcal I_B\le\sqrt{D_{\mathrm L,\varepsilon}(F)}\,\Biggl(\frac{8k^2(k-1)^2}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}F\,\mathbf1_{\mathcal R_B}\,\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\dd\pi_N\Biggr)^{1/2}.
\end{equation}
On $\mathcal R_B\cap\{\widetilde S_{ij}<S_0(\Lambda)\}$, since $r_{ij}<\Lambda$ and $2-\alpha\ge1>0$, we have $\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\le S_0(\Lambda)^{2k-2}\Lambda^{2-\alpha}=:C_3$. On $\mathcal R_B\cap\{\widetilde S_{ij}\ge S_0(\Lambda)\}$, we have $r_{ij}<\rho(\widetilde S_{ij})\le\frac14\widetilde S_{ij}^{1/2}$ and $|v_i|^2+|v_j|^2=\widetilde S_{ij}-2\ge0.98\widetilde S_{ij}$, so $\max(|v_i|,|v_j|)\ge0.7\widetilde S_{ij}^{1/2}$, $\min(|v_i|,|v_j|)\ge(0.7-0.25)\widetilde S_{ij}^{1/2}=0.45\widetilde S_{ij}^{1/2}$, and hence $\tilde s_i,\tilde s_j\ge0.2\widetilde S_{ij}$, giving $\widetilde S_{ij}\le 5(\tilde s_i\tilde s_j)^{1/2}$. Using $r_{ij}^{2-\alpha}\le\Lambda^{2-\alpha}\widetilde S_{ij}^{-\frac{\sigma(2-\alpha)}{2}}=\Lambda^{2-\alpha}\widetilde S_{ij}^{-\frac{(2-\alpha)^2}{2\alpha}}$, we obtain $\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\le\Lambda^{2-\alpha}\widetilde S_{ij}^{q_B}$ with $q_B:=2k-2-\frac{(2-\alpha)^2}{2\alpha}$. Because $k\le k_{\mathrm{lin}}(\alpha)=1+\frac{\alpha}{2}+\frac{2}{\alpha}=3+\frac{(2-\alpha)^2}{2\alpha}$, we have $q_B\le k+1$, and since $\widetilde S_{ij}\ge 1$ it follows that $\widetilde S_{ij}^{q_B}\le\widetilde S_{ij}^{k+1}\le 5^{k+1}(\tilde s_i\tilde s_j)^{\frac{k+1}{2}}$ (valid regardless of the sign of $q_B$). Hence
\[
\mathbf1_{\mathcal R_B\cap\{\widetilde S_{ij}\ge S_0(\Lambda)\}}\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\le C_4\,(\tilde s_i\tilde s_j)^{\frac{k+1}{2}}=C_4\,\bigl(\tilde s_i^{1/2}\tilde s_i^{k/2}\bigr)\bigl(\tilde s_j^{1/2}\tilde s_j^{k/2}\bigr).
\]
Summing over $i<j$, dividing by $N(N-1)$, and applying Cauchy--Schwarz with $\frac1N\sum\tilde s_i=4$ gives
\begin{align*}
\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\mathbf1_{\mathcal R_B}\,\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}
&\le C_3+C_4\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{1/2}\tilde s_i^{k/2}\Bigr)^2\\
&\le C_3+4C_4\,\Phi_k(V)\le(C_3+4C_4)\,\Phi_k(V)
\end{align*}
(as $\Phi_k\ge1$). Substituting into \eqref{eq:IB-cs} yields $\mathcal I_B\le C_5\sqrt{D_{\mathrm L,\varepsilon}(F)}\sqrt{\widetilde M_{2k}(F)}$ with $C_5=C_5(k,\alpha)$ independent of $N$ and $\varepsilon$.

\emph{Step 3: Closure and passage to the limit.}
For smooth strictly positive symmetric $F_0\in C^\infty(\mathcal S_N)$ and $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$, Steps 1--2 together with $|\int_{\mathcal S_N}\Phi_k\,\delta\Delta_{\mathcal S_N}F_{\varepsilon,\delta}\dd\pi_N|\le\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty$ give
\[
\frac{\dd}{\dd t}\widetilde M_{2k}\bigl(F_{\varepsilon,\delta}(t)\bigr)\le C_1+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty+C_5\sqrt{D_{\mathrm L,\varepsilon}\bigl(F_{\varepsilon,\delta}(t)\bigr)}\sqrt{\widetilde M_{2k}\bigl(F_{\varepsilon,\delta}(t)\bigr)}.
\]
Fix $T>0$ and set $Y_{\varepsilon,\delta}(T):=\sup_{0\le s\le T}\widetilde M_{2k}(F_{\varepsilon,\delta}(s))$. Integrating from $0$ to $t\in[0,T]$, using Cauchy--Schwarz in time and $\int_0^TD_{\mathrm L,\varepsilon}(F_{\varepsilon,\delta}(s))\dd s\le\int_0^T\frac4N\mathcal E_{\mathrm L,\varepsilon,\delta}(\sqrt{F_{\varepsilon,\delta}(s)})\dd s\le h(F_0)$, and applying Young's inequality gives
\begin{align*}
Y_{\varepsilon,\delta}(T)
&\le\widetilde M_{2k}(F_0)+\bigl(C_1+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty\bigr)T+C_5\sqrt{Y_{\varepsilon,\delta}(T)}\sqrt{h(F_0)\,T}\\
&\le\widetilde M_{2k}(F_0)+\bigl(C_1+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty+\tfrac12C_5^2h(F_0)\bigr)T+\tfrac12Y_{\varepsilon,\delta}(T).
\end{align*}
Subtracting $\frac12Y_{\varepsilon,\delta}(T)$ gives
\[
\widetilde M_{2k}\bigl(F_{\varepsilon,\delta}(T)\bigr)\le 2\widetilde M_{2k}(F_0)+\bigl(2C_1+2\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty+C_5^2h(F_0)\bigr)T.
\]
Sending $\delta\downarrow0$ and then $\varepsilon\downarrow0$ (using strong $L^2(\pi_N)$ convergence and boundedness of $\Phi_k$ on $\mathcal S_N$) yields \eqref{eq:moment-linear} for smooth positive $F_0$. Approximating any symmetric $F_0$ with $H(F_0)<\infty$ by $\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,M,\eta}$ ($r\downarrow0$, $\eta\downarrow0$, $M\to\infty$, noting $\widetilde M_{2k}$ is bounded on $\mathcal S_N$ for fixed $N$ and $h(\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,M,\eta})\to h(F_0)$) proves \eqref{eq:moment-linear} in general, and \eqref{eq:coulomb-M7} follows from $M_7\le\widetilde M_7\le 2^{5/2}(1+M_7)$.
\end{proof}

For moderately soft potentials $-2\le\gamma\le0$, the exact identity \eqref{eq:landau-Qij} also yields a short pointwise Gaussian Lyapunov bound at $a_*=\frac{1}{2000}$, making the stretched-exponential relaxation theorem of Section~\ref{sec:relaxation} completely self-contained.

\begin{proposition}[Pointwise Gaussian propagation for $-2\le\gamma\le0$]\label{prop:moment-gauss}
Let $-2\le\gamma\le0$ and $a_*:=\frac{1}{2000}$. For all $N\ge4$, all $\varepsilon\in(0,1]$, and every $V\in\mathcal S_N$,
\begin{equation}\label{eq:moment-gauss-pt}
\mathcal L_{\mathrm L,\varepsilon}\Psi_{2,a_*}(V)\le 1-\frac{a_*}{10N}\sum_{|v_i|^2\ge\frac{1}{2a_*}}|v_i|^{2+\gamma}\mathrm e^{a_*|v_i|^2}\le 2-\frac{a_*}{10}\,\Psi_{2,a_*}(V).
\end{equation}
Consequently, for all $N\ge4$, all $t\ge0$, and every symmetric probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$, the canonical Landau solution $F(t)=S_tF_0$ satisfies uniformly in $t\ge0$ and $N\ge4$:
\begin{equation}\label{eq:moment-gauss}
E_{2,a_*}\bigl(F(t)\bigr)\le E_{2,a_*}(F_0)+\frac{20}{a_*},\qquad u_{2,a_*}\bigl(F(t)\bigr)\le u_{2,a_*}(F_0)+\frac{20}{a_*}\,h(F_0).
\end{equation}
\end{proposition}
\begin{proof}
Set $a:=a_*=\frac{1}{2000}$ and apply \eqref{eq:landau-Qij} to $\phi(s)=\mathrm e^{as}$: for each unordered pair $\{i,j\}$ labeled with $|v_i|\ge|v_j|$, its contribution to $N(N-1)\mathcal L_{\mathrm L,\varepsilon}\Psi_{2,a}(V)$ is
\[
\mathcal Q_{ij,\varepsilon}:=4(|v_i-v_j|^2+\varepsilon)^{\gamma/2}\Bigl[a^2\bigl(\mathrm e^{a|v_i|^2}+\mathrm e^{a|v_j|^2}\bigr)|v_i\times v_j|^2-a\bigl(\mathrm e^{a|v_i|^2}-\mathrm e^{a|v_j|^2}\bigr)\bigl(|v_i|^2-|v_j|^2\bigr)\Bigr].
\]
If $|v_i|^2\ge\frac{1}{2a}=1000$ and $|v_j|^2\le12<\frac{1}{32a}=62.5$, then $|v_i|^2-|v_j|^2\ge\frac{15}{16}|v_i|^2\ge\frac{15}{32a}$, so $1-\mathrm e^{-a(|v_i|^2-|v_j|^2)}\ge 1-\mathrm e^{-15/32}>\frac13$ and the negative term in brackets is at most $-\frac{5}{16}a|v_i|^2\mathrm e^{a|v_i|^2}$, while the positive term is at most $2a^2|v_i|^2|v_j|^2\mathrm e^{a|v_i|^2}\le\frac{1}{16}a|v_i|^2\mathrm e^{a|v_i|^2}$, giving bracket $\le-\frac14 a|v_i|^2\mathrm e^{a|v_i|^2}$. Since $|v_i-v_j|^2+\varepsilon\le 5|v_i|^2$ and $\gamma\in[-2,0]$, $(|v_i-v_j|^2+\varepsilon)^{\gamma/2}\ge\frac15|v_i|^\gamma$, hence $\mathcal Q_{ij,\varepsilon}\le-\frac{a}{5}|v_i|^{2+\gamma}\mathrm e^{a|v_i|^2}$. For all remaining pairs with $|v_i|\ge|v_j|$, dropping the nonpositive second term and using $(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|v_i\times v_j|^2\le|v_i-v_j|^{\gamma+2}|v_j|^2\le 4|v_i|^{2+\gamma}|v_j|^2$ (as $\gamma+2\in[0,2]$) gives $\mathcal Q_{ij,\varepsilon}\le 32a^2|v_i|^{2+\gamma}|v_j|^2\mathrm e^{a|v_i|^2}$. Since at least $\frac34 N$ particles satisfy $|v_j|^2\le12$ and $\sum|v_j|^2=3N$, summing over all pairs and dividing by $N(N-1)$ gives
\[
\mathcal L_{\mathrm L,\varepsilon}\Psi_{2,a}(V)\le-\frac{3a}{20(N-1)}\sum_{|v_i|^2\ge1000}|v_i|^{2+\gamma}\mathrm e^{a|v_i|^2}+\frac{96a^2}{N-1}\sum_{i=1}^N|v_i|^{2+\gamma}\mathrm e^{a|v_i|^2}.
\]
Because $96a^2<\frac{a}{20}$, the high-energy sum has coefficient $\le-\frac{a}{10N}$, while $\{|v_i|^2<1000\}$ contributes at most $\frac{N}{N-1}\cdot 96a^2\cdot 1000\,\mathrm e^{1/2}<1$ (for $N\ge4$). Since $-2\le\gamma\le0$, every $|v_i|^2\ge1000$ has $|v_i|^{2+\gamma}\ge1$, while on $\{|v_i|^2<1000\}$ we have $\frac{a}{10}\mathrm e^{a|v_i|^2}\le\frac{\mathrm e^{1/2}}{20000}<1$, giving the second inequality in \eqref{eq:moment-gauss-pt}. Integrating the resulting linear Gr\"onwall inequalities $\frac{\dd}{\dd t}E_{2,a_*}(F_{\varepsilon,\delta})\le 2+\delta\|\Delta_{\mathcal S_N}\Psi_{2,a_*}\|_\infty-\frac{a_*}{10}E_{2,a_*}(F_{\varepsilon,\delta})$ and $\frac{\dd}{\dd t}u_{2,a_*}(F_{\varepsilon,\delta})\le(2+\delta\|\Delta_{\mathcal S_N}\Psi_{2,a_*}\|_\infty)h(F_0)-\frac{a_*}{10}u_{2,a_*}(F_{\varepsilon,\delta})$ and sending $\delta\downarrow0$, $\varepsilon\downarrow0$, and approximating general $F_0$ as in Proposition~\ref{prop:moment-linear}(a) yields \eqref{eq:moment-gauss}.
\end{proof}

\subsection{Global propagation up to the sharp threshold \texorpdfstring{$k_*(\alpha)=1+\frac{4}{\alpha}$}{k\_*(alpha)=1+4/alpha} and blowup counterexample}\label{sec:moments-kstar}

Above $k_{\mathrm{lin}}(\alpha)$, choosing the collision-invariant radius adaptively in time extends global-in-time uniform-in-$N$ moment propagation all the way up to the threshold $k_*(\alpha):=1+\frac{4}{\alpha}$ (giving $M_{10}$ for physical Coulomb $\gamma=-3$).

\begin{proposition}[Global uniform-in-$N$ moment propagation up to $k_*(\alpha)=1+\frac4\alpha$]\label{prop:moment-kstar}
Let $\gamma=-2-\alpha$ with $\alpha\in(0,1]$, and set $k_*(\alpha):=1+\frac{4}{\alpha}$ (so $k_*(1)=5$ for Coulomb $\gamma=-3$). For every real $k\in(k_{\mathrm{lin}}(\alpha),k_*(\alpha)]$, there exists $C_{k,\gamma}>0$ (independent of $N$) such that for all $N\ge4$, all $t\ge0$, and every symmetric probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$, the canonical Landau solution $F(t)=S_tF_0$ satisfies
\begin{equation}\label{eq:moment-kstar}
\widetilde M_{2k}\bigl(F(t)\bigr)\le 2\,\widetilde M_{2k}(F_0)+C_{k,\gamma}\Bigl(t+h(F_0)^{\frac{\alpha(k-1)}{4}}\,t^{\frac{k-1}{2}}\Bigr).
\end{equation}
In particular, for physical Coulomb Landau ($\gamma=-3$, $k=5$),
\begin{equation}\label{eq:coulomb-M10}
M_{10}\bigl(F(t)\bigr)\le 32\bigl(M_{10}(F_0)+1\bigr)+C\bigl(t+h(F_0)\,t^2\bigr)\qquad(\forall\,N\ge4,\;\forall\,t\ge0).
\end{equation}
\end{proposition}
\begin{proof}
Fix $N\ge4$, $\alpha\in(0,1]$, $k\in(k_{\mathrm{lin}}(\alpha),k_*(\alpha)]$, and set $\sigma:=\frac{2(k-3)}{2-\alpha}\in(\frac{2-\alpha}{\alpha},\frac{4}{\alpha}]$. For any free parameter $\Lambda>0$, define the capped collision-invariant cutoff
\begin{align*}
\rho_\Lambda(\widetilde S)&:=\min\Bigl\{\Lambda\,\widetilde S^{-\sigma/2},\;\frac14\widetilde S^{1/2}\Bigr\},\\
\mathcal R_B(\Lambda)&:=\bigl\{(v,w):|v-w|<\rho_\Lambda(\widetilde S)\bigr\},\qquad \mathcal R_A(\Lambda):=\mathcal R_B(\Lambda)^c.
\end{align*}
Set $S_0:=\max\{13R_k,100\}$ (independent of $\Lambda$). Fix $\varepsilon\in(0,1]$ and any smooth positive symmetric $F\in C^\infty(\mathcal S_N)$, and split $\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N=\mathcal I_A+\mathcal I_B$.

On $\mathcal R_A(\Lambda)$: every high-vs-cold pair ($|v_i|^2\ge S_0$, $|v_j|^2\le12$) has $r_{ij}>0.65|v_i|>\frac14\widetilde S_{ij}^{1/2}\ge\rho_\Lambda(\widetilde S_{ij})$, so it lies in $\mathcal R_A(\Lambda)$ for \emph{every} $\Lambda>0$ and supplies the negative Povzner term $-c_1\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}+C_1$ (with $c_1,C_1$ independent of $\Lambda$). Split the comparable pairs in $\mathcal R_A(\Lambda)$ into two sub-regimes:
\begin{itemize}
\item \emph{Sub-regime $r_{ij}\ge\frac14\widetilde S_{ij}^{1/2}$.} Here $r_{ij}^{-\alpha}\le 4^\alpha\widetilde S_{ij}^{-\alpha/2}$, so each comparable pair contributes at most $C_2'(\tilde s_i\tilde s_j)^{\frac{q_0}{2}}$ with $q_0:=k-1-\frac{\alpha}{2}>2$ (since $k>k_{\mathrm{lin}}(\alpha)\ge\frac72$). Notice that $q_0$ is strictly smaller than the Cauchy--Schwarz midpoint $k-\frac{\alpha}{2}$ between $2$ and $2k-2-\alpha$; explicitly, writing $q_0=2(1-\vartheta_0)+(2k-2-\alpha)\vartheta_0$ gives $2\vartheta_0=\frac{2k-6-\alpha}{2k-4-\alpha}\in(0,1)$, so H\"older's and Young's inequalities yield
\begin{align*}
C_2'\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{q_0/2}\Bigr)^2
&\le C_2'\,4^{2(1-\vartheta_0)}\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}\Bigr)^{2\vartheta_0}\\
&\le\frac{c_1}{N}\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}+C_2'',
\end{align*}
absorbing this entire sub-regime into the negative Povzner term for every $\Lambda>0$.
\item \emph{Sub-regime $\Lambda\widetilde S_{ij}^{-\sigma/2}\le r_{ij}<\frac14\widetilde S_{ij}^{1/2}$.} Here $r_{ij}^{-\alpha}\le\Lambda^{-\alpha}\widetilde S_{ij}^{\alpha\sigma/2}$, giving at most $C_A\Lambda^{-\alpha}(\tilde s_i\tilde s_j)^{q_A/2}$ per pair, where
\[
q_A:=k-1+\frac{\alpha\sigma}{2}=k-1+\frac{\alpha(k-3)}{2-\alpha}=\frac{2k-2-2\alpha}{2-\alpha}.
\]
Because $k\le k_*(\alpha)=1+\frac4\alpha$, we have $q_A\le k+1$ (and $q_A>2$ since $k>k_{\mathrm{lin}}(\alpha)>3$). Writing $\frac{q_A}{2}=1\cdot(1-\vartheta_A)+k\cdot\vartheta_A$ gives $2\vartheta_A=\frac{q_A-2}{k-1}=\frac{2k-6}{(2-\alpha)(k-1)}\in(0,1]$. By H\"older's inequality (using $\frac1N\sum\tilde s_i=4$) and Jensen's inequality (since $2\vartheta_A\le1$),
\[
\E_F\Bigl[\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{q_A/2}\Bigr)^2\Bigr]\le 4^{2(1-\vartheta_A)}\,\E_F\bigl[\Phi_k(V)^{2\vartheta_A}\bigr]\le 16\,\widetilde M_{2k}(F)^{2\vartheta_A}.
\]
\end{itemize}
Hence $\mathcal I_A\le C_0+16C_A\Lambda^{-\alpha}\widetilde M_{2k}(F)^{2\vartheta_A}$ with $C_0,C_A$ independent of $\Lambda,N,\varepsilon$.

On $\mathcal R_B(\Lambda)$: every pair satisfies \emph{both} $r_{ij}<\frac14\widetilde S_{ij}^{1/2}$ (so $\widetilde S_{ij}\ge S_0\ge100$ automatically forces $\widetilde S_{ij}\le 5(\tilde s_i\tilde s_j)^{1/2}$, independently of $\Lambda$) \emph{and} $r_{ij}<\Lambda\widetilde S_{ij}^{-\sigma/2}$ (so $r_{ij}^{2-\alpha}\le\Lambda^{2-\alpha}\widetilde S_{ij}^{-(k-3)}$ everywhere on $\mathcal R_B(\Lambda)$). For $\widetilde S_{ij}<S_0$, we have $\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\le S_0^{2k-2}\Lambda^{2-\alpha}$; for $\widetilde S_{ij}\ge S_0$, $\widetilde S_{ij}^{2k-2}r_{ij}^{2-\alpha}\le\Lambda^{2-\alpha}\widetilde S_{ij}^{k+1}\le 5^{k+1}\Lambda^{2-\alpha}(\tilde s_i\tilde s_j)^{\frac{k+1}{2}}$. Repeating Step 2 of Proposition~\ref{prop:moment-linear}(b) yields $\mathcal I_B\le C_B\Lambda^{1-\alpha/2}\sqrt{D_{\mathrm L,\varepsilon}(F)}\sqrt{\widetilde M_{2k}(F)}$ with $C_B$ independent of $\Lambda,N,\varepsilon$.

Optimizing $\Lambda>0$ pointwise (balancing $\Lambda^{-\alpha}\widetilde M_{2k}^{2\vartheta_A}$ against $\Lambda^{1-\alpha/2}D_{\mathrm L,\varepsilon}^{1/2}\widetilde M_{2k}^{1/2}$, whose exponents sum to $1+\frac\alpha2$) gives
\[
\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N\le C_0+C_6\,D_{\mathrm L,\varepsilon}(F)^{\frac{\alpha}{2+\alpha}}\,\widetilde M_{2k}(F)^{\beta_{k,\alpha}},
\]
where (noting the exact cancellation of $2-\alpha$ in $\frac{2-\alpha}{2+\alpha}\cdot 2\vartheta_A=\frac{2k-6}{(2+\alpha)(k-1)}$)
\[
\beta_{k,\alpha}:=\frac{2-\alpha}{2+\alpha}(2\vartheta_A)+\frac{\alpha}{2+\alpha}=\frac{2k-6+\alpha(k-1)}{(2+\alpha)(k-1)}=1-\frac{4}{(2+\alpha)(k-1)}\in(0,1).
\]
Integrating this bound for $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$ on $[0,T]$, setting $Y_{\varepsilon,\delta}(T):=\sup_{0\le s\le T}\widetilde M_{2k}(F_{\varepsilon,\delta}(s))$, and using H\"older's inequality $\int_0^TD_{\mathrm L,\varepsilon}^{\alpha/(2+\alpha)}\dd s\le h(F_0)^{\alpha/(2+\alpha)}T^{2/(2+\alpha)}$ with Young's inequality for the conjugate exponents $\beta_{k,\alpha}^{-1}$ and $(1-\beta_{k,\alpha})^{-1}=\frac{(2+\alpha)(k-1)}{4}$ yields
\begin{align*}
Y_{\varepsilon,\delta}(T)
&\le\widetilde M_{2k}(F_0)+\bigl(C_0+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty\bigr)T\\
&\quad+\tfrac12Y_{\varepsilon,\delta}(T)+C_7\,h(F_0)^{\frac{\alpha(k-1)}{4}}T^{\frac{k-1}{2}}.
\end{align*}
Subtracting $\frac12Y_{\varepsilon,\delta}(T)$ and sending $\delta\downarrow0$, $\varepsilon\downarrow0$, and approximating general $F_0$ as in Proposition~\ref{prop:moment-linear}(b) yields \eqref{eq:moment-kstar} and \eqref{eq:coulomb-M10}.
\end{proof}

We now show that the exponent $k_*(\alpha)=1+\frac{4}{\alpha}$ ($2k=10$ for physical Coulomb $\gamma=-3$) is the \emph{exact} threshold for controlling $\frac{\dd}{\dd t}M_{2k}$ uniformly in $N$ from $M_{2k}$ and single-time entropy production $D_{\mathrm L,\gamma}$ alone. (The upper derivative bounds of Propositions~\ref{prop:moment-linear}(b) and~\ref{prop:moment-kstar} hold equally for the unshifted observable $\phi(s)=s^k$ when $k\ge2$, using the same shifted majorants at bounded and comparable energies together with direct unshifted high-vs-cold coercivity.)

\begin{proposition}[Sharpness of the threshold $k_*(\alpha)=1+\frac4\alpha$ via pancake clusters]\label{prop:pancake-counter}
Let $\gamma=-2-\alpha$ with $\alpha\in(0,1]$, and let $k>k_*(\alpha)=1+\frac{4}{\alpha}$ (in particular, any $k>5$, i.e.\ $2k>10$, for Coulomb $\gamma=-3$). There exist constants $C_k,c_{k,\gamma},R_0>0$ (independent of $N$ and $R$) such that for every $R\ge R_0$ and every $N\ge 64R^2$, there exists a smooth strictly positive symmetric probability density $F_{N,R}\in C^\infty(\mathcal S_N)$ satisfying
\begin{equation}\label{eq:pancake-counter}
F_{N,R}\le\mathrm e^N,\qquad h(F_{N,R})\le 1,\qquad M_{2k}(F_{N,R})\le C_k,\qquad D_{\mathrm L,\gamma}(F_{N,R})\le C_k,
\end{equation}
while the right time derivative of $M_{2k}(S_tF_{N,R})$ at $t=0$ blows up algebraically in $R$:
\begin{equation}\label{eq:pancake-blowup}
\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}\bigl(S_tF_{N,R}\bigr)=\int_{\mathcal S_N}F_{N,R}\,\mathcal L_{\mathrm L,\gamma}\Psi_k\dd\pi_N\ge c_{k,\gamma}\,R^{\frac{2\alpha(k-k_*(\alpha))}{2+\alpha}}\xrightarrow[R\to\infty]{}+\infty.
\end{equation}
\end{proposition}
\begin{proof}
Fix smooth compactly supported probability densities $\zeta_1\in C_c^\infty((-1,1))$ and $\zeta_2\in C_c^\infty(B_1(0)\subset\R^2)$ with finite Fisher informations $I_1:=\int_{-1}^1\frac{(\zeta_1')^2}{\zeta_1}<\infty$ and $I_2:=\int_{B_1}\frac{|\nabla\zeta_2|^2}{\zeta_2}<\infty$. Let $X_1,X_2\sim\zeta_1$ and $Y_1,Y_2\sim\zeta_2$ be independent, and set $\eta:=Y_1-Y_2\in\R^2$ (whose density $g_2=\zeta_2*\tilde\zeta_2$ satisfies $\|g_2\|_\infty\le\|\zeta_2\|_\infty$). For any aspect ratio $\epsilon_0\in(0,\frac14]$, set $\xi:=\epsilon_0(X_1-X_2)\in[-2\epsilon_0,2\epsilon_0]$. Note that since $4\epsilon_0^2+|\eta|^2\le 5$ and $1+\frac\alpha2\le\frac32$,
\[
\E\Bigl[\frac{|\eta|^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]\ge\E\Bigl[\frac{|\eta|^2}{(4\epsilon_0^2+|\eta|^2)^{1+\alpha/2}}\Bigr]\ge 5^{-3/2}\,\E\bigl[|\eta|^2\bigr]>0
\]
uniformly in $\alpha\in(0,1]$ and $\epsilon_0\in(0,\frac14]$, whereas, because $\xi^2+|\eta|^2\le 5$ and $1+\frac\alpha2\le\frac32$ imply $(\xi^2+|\eta|^2)^{-(1+\alpha/2)}\le 5^{\frac{1-\alpha}{2}}(\xi^2+|\eta|^2)^{-3/2}$, integrating first over $\eta\in\R^2$ yields
\begin{align*}
\E\Bigl[\frac{\xi^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]
&\le 5^{\frac{1-\alpha}{2}}\|\zeta_2\|_\infty\,\E\Bigl[\xi^2\int_0^\infty\frac{2\pi\rho}{(\xi^2+\rho^2)^{3/2}}\dd\rho\Bigr]\\
&=2\pi\cdot 5^{\frac{1-\alpha}{2}}\|\zeta_2\|_\infty\,\E[|\xi|]\le 12\pi\|\zeta_2\|_\infty\,\epsilon_0.
\end{align*}
Hence we fix a small absolute constant $\epsilon_0=\epsilon_0(\zeta_2)\in(0,\frac14]$ such that
\begin{equation}\label{eq:pancake-pos}
\kappa_0:=\inf_{\alpha\in(0,1]}\E\Bigl[\frac{|\eta|^2-2\xi^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]>0.
\end{equation}

Now fix $R\ge R_0$ (with $R_0=R_0(k,\alpha,\zeta_1,\zeta_2)\ge 100$ chosen below) and $N\ge 64R^2$, and set
\begin{align*}
m&:=\Bigl\lfloor\frac{N}{16R^2}\Bigr\rfloor\ge 4,\qquad n:=N-2m\ge\Bigl(1-\frac{1}{8R^2}\Bigr)N,\\
\delta&:=R^{-\frac{2k+2}{2+\alpha}}\in(0,1],\qquad p:=R^{-(2k-2)}\in\bigl(0,\tfrac12\bigr].
\end{align*}
Define two smooth compactly supported pancake densities centered at $\pm R e_1$:
\[
\varphi_\pm(v):=\frac{1}{\epsilon_0\delta}\zeta_1\Bigl(\frac{v_1\mp R}{\epsilon_0\delta}\Bigr)\cdot\frac{1}{\delta^2}\zeta_2\Bigl(\frac{v_2}{\delta},\frac{v_3}{\delta}\Bigr),\qquad v=(v_1,v_2,v_3)\in\R^3,
\]
supported in $E_\pm:=\{|v_1\mp R|\le\epsilon_0\delta,\;v_2^2+v_3^2\le\delta^2\}$. On $E_+^m\times E_-^m$, the total energy and momentum of the $2m$ cluster particles satisfy
\[
\mathsf e:=\sum_{i=1}^{2m}|v_i|^2\le 2m(R+2)^2\le\frac{N}{8R^2}\cdot 1.05R^2<\frac{N}{4},\qquad |P|:=\Bigl|\sum_{i=1}^{2m}v_i\Bigr|\le 2m\cdot 2\delta\le\frac{N}{4R^2},
\]
so (using $R\ge 100$, hence $n\ge(1-\frac{1}{8R^2})N\ge\frac{9}{10}N$) the residual bulk temperature $\tau_{\mathrm{bulk}}:=\frac{1}{3n}(3N-\mathsf e-\frac{|P|^2}{n})$ satisfies $\tau_{\mathrm{bulk}}\in[\frac34,\frac98]$ everywhere on $E_+^m\times E_-^m$. In particular, $E_+^m\times E_-^m$ lies strictly in the interior of the projection of $\mathcal S_N$, where the marginal Lebesgue density $g_{2m}(v_1,\dots,v_{2m})$ of the first $2m$ coordinates under $\pi_N$ is smooth and strictly positive:
\[
g_{2m}(v_1,\dots,v_{2m})=\Bigl(\frac{N}{n}\Bigr)^{3/2}\frac{|S^{3n-4}|}{|S^{3N-4}|}\,(3N)^{-\frac{3N-5}{2}}(3n\tau_{\mathrm{bulk}})^{\frac{3n-5}{2}}.
\]
Define the unsymmetrized smooth density $\widetilde G_{N,R}\in C^\infty(\mathcal S_N)$ (depending only on $v_1,\dots,v_{2m}$), its symmetrization $G_{N,R}$, and the mixture $F_{N,R}$ by
\begin{align*}
\widetilde G_{N,R}(V)&:=\frac{1}{g_{2m}(v_1,\dots,v_{2m})}\prod_{i=1}^m\varphi_+(v_i)\prod_{j=m+1}^{2m}\varphi_-(v_j),\\
G_{N,R}(V)&:=\frac{1}{N!}\sum_{\sigma\in S_N}\widetilde G_{N,R}(V_\sigma),\qquad F_{N,R}:=(1-p)+p\,G_{N,R}.
\end{align*}
By definition of $g_{2m}$, $\widetilde G_{N,R}$ integrates to $1$ on $\mathcal S_N$ and gives $(v_1,\dots,v_{2m})$ the exact product law $\varphi_+^{\otimes m}\otimes\varphi_-^{\otimes m}$, while the remaining $n$ bulk velocities are uniformly distributed on $\mathcal S_n(-P/n,\tau_{\mathrm{bulk}})$.

\emph{Verification of \eqref{eq:pancake-counter}.}
\begin{itemize}
\item \emph{$L^\infty$ and entropy bounds.} By Stirling's formula (using $\frac{2m}{N}\le\frac{1}{8R^2}\le 10^{-4}$ and $\tau_{\mathrm{bulk}}\ge\frac34$, so $1-\tau_{\mathrm{bulk}}\le\frac14$ and $\log\frac{1}{\tau_{\mathrm{bulk}}}\le\frac13$), we have $\log\frac{1}{g_{2m}}\le C_{\mathrm{abs}}\cdot 2m+\frac{3n-5}{2}\log\frac{1}{\tau_{\mathrm{bulk}}}\le\frac{3}{4}N$ on $E_+^m\times E_-^m$ (for $R_0$ large). Meanwhile, $\log\prod_{i=1}^{2m}\varphi_\pm(v_i)\le 2m\log(C_{\zeta}\delta^{-3})\le\frac{N}{8R^2}\log(C_\zeta R^{\frac{6k+6}{2+\alpha}})\le\frac14 N$ for $R\ge R_0$. Hence $\widetilde G_{N,R}\le\mathrm e^N$ pointwise, and by convexity $G_{N,R}\le\mathrm e^N$, $F_{N,R}\le\mathrm e^N$, and $h(F_{N,R})\le p\,h(G_{N,R})\le p\le 1$.
\item \emph{Moment bound $M_{2k}(F_{N,R})\le C_k$.} Under $\widetilde G_{N,R}$, each of the $2m\le\frac{N}{8R^2}$ cluster particles has $|v_i|^{2k}\le(R+2)^{2k}\le 2^k R^{2k}$, while the $n$ bulk particles on $\mathcal S_n(-P/n,\tau_{\mathrm{bulk}})$ with $|P/n|\le 1$ and $\tau_{\mathrm{bulk}}\le\frac98$ have $\E[|v_l|^{2k}]\le C_k'$ uniformly in $n\ge 4$. Hence
\begin{align*}
M_{2k}(F_{N,R})&=(1-p)M_{2k}(1)+p\,M_{2k}(G_{N,R})\\
&=(1-p)M_{2k}(1)+p\,\E_{\widetilde G_{N,R}}\!\Bigl[\frac1N\sum_{i=1}^N|v_i|^{2k}\Bigr]\le C_k''+\frac{2^k}{8}=:C_k^{(1)}.
\end{align*}
\item \emph{Entropy-production bound $D_{\mathrm L,\gamma}(F_{N,R})\le C_k$.} By convexity of $F\mapsto D_{\mathrm L,\gamma}(F)$, $D_{\mathrm L,\gamma}(1)=0$, and symmetry, $D_{\mathrm L,\gamma}(F_{N,R})\le p\,D_{\mathrm L,\gamma}(\widetilde G_{N,R})$. On the positive set $\{\widetilde G_{N,R}>0\}\subset E_+^m\times E_-^m$,
\[
\nabla_{v_i}\log\widetilde G_{N,R}=\nabla\log\varphi_\pm(v_i)-\nabla_{v_i}\log g_{2m}\ \ (1\le i\le 2m),\quad \nabla_{v_l}\log\widetilde G_{N,R}=0\ \ (l>2m),
\]
where $-\nabla_{v_i}\log g_{2m}=\frac{3n-5}{3n\tau_{\mathrm{bulk}}}(v_i+\frac{P}{n})=:\lambda(V)(v_i+\frac{P}{n})$ with $\lambda(V)\in[\frac12,2]$. We bound all pair contributions to $D_{\mathrm L,\gamma}(\widetilde G_{N,R})=\frac{1}{N(N-1)}\sum_{i<j}\E_{\widetilde G_{N,R}}[|v_i-v_j|^{-\alpha}|\Pi_{(v_i-v_j)^\perp}(\nabla_i-\nabla_j)\log\widetilde G_{N,R}|^2]$:
\begin{enumerate}
\item[(i)] \emph{Same-cluster pairs ($i,j\in I_+$ or $i,j\in I_-$; $2\binom{m}{2}\le m^2\le\frac{N^2}{256R^4}$ pairs).} Since $\Pi_{(v_i-v_j)^\perp}(\nabla_i\log g_{2m}-\nabla_j\log g_{2m})=-\lambda(V)\Pi_{(v_i-v_j)^\perp}(v_i-v_j)=0$ identically, we only have $\nabla\log\varphi_\pm(v_i)-\nabla\log\varphi_\pm(v_j)$. By independence of $v_i$ and $v_j$, conditioning on $v_i$ and integrating $|v_i-v_j|^{-\alpha}$ against $\varphi_\pm(v_j)$ (bounded by $C_\zeta\delta^{-3}$ on a ball of radius $2\delta$) gives $\E[|v_i-v_j|^{-\alpha}\mid v_i]\le C'\delta^{-\alpha}$, and integrating $|\nabla\log\varphi_\pm(v_i)|^2$ gives $\le C''\delta^{-2}$. Summing over same-cluster pairs and multiplying by $p=R^{-(2k-2)}$ yields at most
\[
p\cdot\frac{C'''}{R^4}\cdot\delta^{-(2+\alpha)}=C'''\,R^{-(2k+2)}\cdot R^{2k+2}=C'''.
\]
\item[(ii)] \emph{Opposite-cluster pairs ($i\in I_+$, $j\in I_-$; $m^2\le\frac{N^2}{256R^4}$ pairs).} Again $\Pi_{(v_i-v_j)^\perp}(\nabla_i-\nabla_j)\log g_{2m}=0$, while $|v_i-v_j|\ge R$, giving at most $p\cdot\frac{C}{R^4}\cdot R^{-\alpha}\delta^{-2}\ll 1$ (as $\delta\le R^{-1}$).
\item[(iii)] \emph{Cluster-vs-bulk pairs ($i\le 2m$, $l>2m$; $2mn\le\frac{N^2}{8R^2}$ pairs).} Given $(v_1,\dots,v_{2m})$, $v_l$ is a single coordinate of the uniform sphere $\mathcal S_n(-P/n,\tau_{\mathrm{bulk}})$ ($n\ge 4$, $|P/n|\le 1$, $\tau_{\mathrm{bulk}}\in[\frac34,\frac98]$), whose marginal Lebesgue density $q_n(w)$ satisfies $q_n(w)\le C_{\mathrm{abs}}\exp(-c_0|w|^2)$ pointwise on $\R^3$ (using $(1-s)^{\frac{3n-8}{2}}\le\mathrm e^{-\frac{3n-8}{2}s}$). Splitting into $\{|w|\le\frac12 R\}$ (where $|v_i-w|\ge\frac12 R-\epsilon_0\delta\ge\frac13 R$) and $\{|w|>\frac12 R\}$ (where $q_n(w)\le C_{\mathrm{abs}}\mathrm e^{-c_0|w|^2}$ absorbs both the unit singular ball around $v_i$ and the factor $1+|w|^2$ to give $O(\mathrm e^{-c_1 R^2})$) yields $\E_{\widetilde G_{N,R}}[|v_i-v_l|^{-\alpha}(1+|v_l|^2)\mid v_1,\dots,v_{2m}]\le C(R^{-\alpha}+\mathrm e^{-c_1R^2})\le 2C R^{-\alpha}$. Moreover, $\Pi_{(v_i-v_l)^\perp}(v_i+P/n)=\Pi_{(v_i-v_l)^\perp}(v_l+P/n)$ has squared norm $\le 2|v_l|^2+2$, and $|\nabla\log\varphi_\pm(v_i)|^2$ integrates to $O(\delta^{-2})$. Since $k>k_*(\alpha)=1+\frac4\alpha$ gives $2\alpha k>8$ and hence $(2+\alpha)(2k+\alpha)-(4k+4)=2\alpha k+2\alpha+\alpha^2-4>4$, we have $\frac{2k+2}{2+\alpha}<\frac{2k+\alpha}{2}$ and therefore $R^{-(2k+\alpha)}\delta^{-2}\le 1$, so cluster-vs-bulk pairs contribute at most $p\cdot\frac{C}{R^2}(R^{-\alpha}\delta^{-2}+R^{-\alpha})\le C$.
\item[(iv)] \emph{Bulk-vs-bulk pairs ($l,l'>2m$).} Both gradients vanish identically, contributing $0$.
\end{enumerate}
Summing (i)--(iv) yields $D_{\mathrm L,\gamma}(F_{N,R})\le C_k^{(2)}$.
\end{itemize}

\emph{Verification of the blowup \eqref{eq:pancake-blowup}.}
By Lemma~\ref{lem:semigroup}(d), $\Psi_k\in\mathscr D(\mathcal L_{\mathrm L,\gamma})$ (since $\phi(s)=1+s^k$ is $C^2([0,\infty))$ for $k>5$), so $\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}(S_tF_{N,R})=\langle F_{N,R},\mathcal L_{\mathrm L,\gamma}\Psi_k\rangle_{L^2(\pi_N)}=p\,\E_{\widetilde G_{N,R}}[\mathcal L_{\mathrm L,\gamma}\Psi_k]$ (since $\mathcal L_{\mathrm L,\gamma}1=0$). We evaluate the pair sum $\frac{1}{N(N-1)}\sum_{i<j}\E_{\widetilde G_{N,R}}[\mathcal Q_{ij,0}^\phi(v_i,v_j)]$:
\begin{itemize}
\item \emph{Same-cluster pairs ($i,j\in I_+$ or $i,j\in I_-$; $2\binom{m}{2}\ge\frac12 m^2\ge\frac{N^2}{1024R^4}$ pairs for $m\ge4$).} Write $v_i=Re_1+\delta w_i$ and $v_j=Re_1+\delta w_j$ with $w_i=(\epsilon_0 X_i,Y_i)$, $w_j=(\epsilon_0 X_j,Y_j)$ for $i,j\in I_+$ (and symmetrically for $I_-$), and set $\xi:=\epsilon_0(X_i-X_j)$, $\eta:=Y_i-Y_j$, and $b:=\xi^2+|\eta|^2$. Then $|v_i-v_j|=\delta\sqrt{b}$ and $|w_i|,|w_j|\le 2$. Using $v_i\times v_j=R\delta\,e_1\times(w_j-w_i)+\delta^2\,w_i\times(w_j-w_i)$ (whose leading vector has norm $R\delta|\eta|\le R\delta\sqrt b$ and perturbation at most $2\delta^2\sqrt b$), $|v_i|^2,|v_j|^2=R^2(1+O(\delta/R))$, $|v_i|^2-|v_j|^2=2R\delta\xi+\delta^2(|w_i|^2-|w_j|^2)$ (with $||w_i|^2-|w_j|^2|\le 4\sqrt b$), and the mean value theorem for $s\mapsto s^{k-1}$ at energies $R^2(1+O(\delta/R))$, we obtain the uniform additive expansions
\[
|v_i|^{2k-4}+|v_j|^{2k-4}=2R^{2k-4}\bigl(1+O_k(\delta/R)\bigr),\qquad |v_i\times v_j|^2=R^2\delta^2\bigl(|\eta|^2+O((\delta/R)b)\bigr),
\]
\[
(|v_i|^{2k-2}-|v_j|^{2k-2})(|v_i|^2-|v_j|^2)=(k-1)R^{2k-2}\delta^2\bigl(4\xi^2+O_k((\delta/R)b)\bigr).
\]
Consequently, the bracket in \eqref{eq:landau-Qij} equals $2k(k-1)R^{2k-2}\delta^2\bigl(|\eta|^2-2\xi^2+O_k((\delta/R)b)\bigr)$. Dividing by $|v_i-v_j|^{2+\alpha}=\delta^{2+\alpha}b^{1+\alpha/2}$ (whose error term is at most $C_k R^{2k-2}\delta^{-\alpha}(\delta/R)b^{-\alpha/2}\le C_k R^{2k-2}\delta^{-\alpha}R^{-1}|\eta|^{-\alpha}$, with $\E[|\eta|^{-\alpha}]<\infty$ since $\alpha\le 1<2$) and taking expectations using \eqref{eq:pancake-pos} yields, for $R\ge R_0$ large enough,
\begin{align*}
\E_{\widetilde G_{N,R}}\bigl[\mathcal Q_{ij,0}^\phi(v_i,v_j)\bigr]
&=8k(k-1)R^{2k-2}\delta^{-\alpha}\Bigl(\E\Bigl[\frac{|\eta|^2-2\xi^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]+O_k(R^{-1})\Bigr)\\
&\ge 4k(k-1)\kappa_0\,R^{2k-2}\delta^{-\alpha}.
\end{align*}
Multiplying by $p=R^{-(2k-2)}$ and the same-cluster pair weight $\frac{2\binom{m}{2}}{N(N-1)}\ge\frac{1}{1024R^4}$ gives a positive contribution of at least
\[
c_k\,R^{-4}\delta^{-\alpha}=c_k\,R^{-4+\frac{\alpha(2k+2)}{2+\alpha}}=c_k\,R^{\frac{2\alpha(k-k_*(\alpha))}{2+\alpha}}.
\]
\item \emph{All remaining pairs.} For opposite-cluster pairs ($i\in I_+,j\in I_-$), $|v_i-v_j|\ge R$ and $||v_i|^2-|v_j|^2|\le 4R\delta$, so $|\mathcal Q_{ij,0}^\phi|\le C_k R^{2k-2-\alpha}$, contributing at most $O(pR^{-4}R^{2k-2-\alpha})=O(R^{-4-\alpha})$. For cluster-vs-bulk pairs ($i\le2m,l>2m$), dropping the positive term and bounding the negative term via the mean value theorem and $||v_i|^2-|v_l|^2|\le|v_i-v_l|(|v_i|+|v_l|)$ (giving magnitude at most $C_k|v_i-v_l|^{-\alpha}(|v_i|+|v_l|)^{2k-2}$, locally integrable near $v_l=v_i$ since $\alpha\le1<3$) against the pointwise marginal density $q_n(w)\le C_{\mathrm{abs}}\mathrm e^{-c_0|w|^2}$ on $\{|w|\le\frac12R\}$ (where $|v_i-w|\ge\frac12R-\epsilon_0\delta\ge\frac13R$) and $\{|w|>\frac12R\}$ (contributing $O_k(\mathrm e^{-c_1R^2})$) gives a lower bound of at least $-C_k pR^{-2}R^{2k-2-\alpha}=-C_k R^{-2-\alpha}$. For bulk-vs-bulk pairs ($l,l'>2m$), since $\widetilde G_{N,R}$ is constant on $\mathcal S_n(-P/n,\tau_{\mathrm{bulk}})$ and $\mathcal Q_{ll',0}^\phi$ is a divergence along each collision sphere $\Sph_{ll'}\subset\mathcal S_n(-P/n,\tau_{\mathrm{bulk}})$, its conditional expectation vanishes identically.
\end{itemize}
Combining all pair contributions yields \eqref{eq:pancake-blowup} for all $R\ge R_0$ and $N\ge 64R^2$.
\end{proof}

\section{Uniform-in-\texorpdfstring{$N$}{N} dynamic relaxation and nonlinear corollaries}\label{sec:relaxation}

In this section we combine the static inequalities of Sections~\ref{sec:maxwell-lsi}--\ref{sec:static} with the semigroup construction and moment propagation of Section~\ref{sec:moments} to establish uniform-in-$N$ entropic relaxation across the entire soft-potential and Coulomb Landau range $-3\le\gamma\le 0$, as well as the resulting nonlinear PDE decay rates.

\subsection{Monotone integral comparison lemmas}\label{sec:ode-lemmas}

Because the all-interval entropy-dissipation inequality
\begin{equation}\label{eq:all-interval}
h(t)\;+\;\int_s^t D(\tau)\dd\tau\;\le\; h(s)\qquad(0\le s<t)
\end{equation}
does not assume differentiability of $t\mapsto h(t)$, we record two elementary comparison lemmas valid for arbitrary nonincreasing nonnegative functions.

\begin{lemma}[Polynomial comparison with growing weights]\label{lem:ode-poly}
Let $h:[0,\infty)\to[0,\infty)$ be nonincreasing, let $D:[0,\infty)\to[0,\infty]$ be measurable, and suppose~\eqref{eq:all-interval} holds for all $0\le s<t$. Assume there exist $\kappa>0$, $\delta>0$, and a continuous function $\phi:[0,\infty)\to(0,\infty)$ such that
\[
D(\tau)\;\ge\;\kappa\,\phi(\tau)\,h(\tau)^{1+\delta}\qquad\text{for a.e.\ }\tau\ge 0.
\]
Set $\Phi(t):=\int_0^t \phi(\tau)\dd\tau$. Then for every $t>0$,
\begin{equation}\label{eq:ode-poly-bound}
h(t)\;\le\;\Bigl(\frac{2^{1+2\delta}}{\kappa\,(2^\delta-1)\,\Phi(t)}\Bigr)^{1/\delta}.
\end{equation}
In particular, if $\phi(\tau)=(1+\tau)^{-\delta}$ with $\delta\in(0,1)$ and $\kappa=c\,B^{-\delta}$ ($c,B>0$), then for all $t\ge 0$,
\begin{equation}\label{eq:ode-poly-linear}
h(t)\;\le\; C_{c,\delta}\,\bigl(B + h(0)\bigr)\,(1+t)^{-\frac{1-\delta}{\delta}},
\end{equation}
where $C_{c,\delta}:=\max\bigl\{2^{\frac{1-\delta}{\delta}},\,\bigl(\frac{2^{1+2\delta}(1-\delta)}{c(2^\delta-1)(1-2^{-(1-\delta)})}\bigr)^{1/\delta}\bigr\}$.
\end{lemma}

\begin{proof}
Fix $t>0$; if $h(t)=0$ then~\eqref{eq:ode-poly-bound} is trivial. Assume $h(t)>0$ (hence $h(0)\ge h(t)>0$), and let $J\ge 0$ be the unique integer such that
\[
2^{-(J+1)}h(0)\;<\;h(t)\;\le\;2^{-J}h(0).
\]
For $j=0,1,\dots,J$, define $t_j:=\inf\{s\in[0,t]:h(s)\le 2^{-j}h(0)\}$, and set $t_{J+1}:=t$. Then $0=t_0\le t_1\le\dots\le t_J\le t_{J+1}=t$. For each $j\in\{0,\dots,J\}$ with $t_j<t_{j+1}$, every $\tau\in(t_j,t_{j+1})$ satisfies $h(\tau)>2^{-(j+1)}h(0)$, while for every $\eta\in(0,t_{j+1}-t_j)$ the definition of $t_j$ and monotonicity of $h$ imply $h(t_j+\eta)\le 2^{-j}h(0)$. Applying~\eqref{eq:all-interval} on $[t_j+\eta,t_{j+1}]$ yields
\[
2^{-j}h(0)\;\ge\; h(t_j+\eta)-h(t_{j+1})\;\ge\;\kappa\,\bigl(2^{-(j+1)}h(0)\bigr)^{1+\delta}\,\bigl(\Phi(t_{j+1})-\Phi(t_j+\eta)\bigr).
\]
Letting $\eta\downarrow 0$ and using continuity of $\Phi$ gives
\[
\Phi(t_{j+1})-\Phi(t_j)\;\le\;\frac{2^{1+\delta}}{\kappa\,h(0)^\delta}\,2^{j\delta},
\]
which holds trivially also when $t_j=t_{j+1}$. Summing over $j=0,\dots,J$ yields
\[
\Phi(t)\;=\;\sum_{j=0}^J\bigl(\Phi(t_{j+1})-\Phi(t_j)\bigr)
\;\le\;\frac{2^{1+\delta}}{\kappa\,h(0)^\delta}\,\frac{2^{(J+1)\delta}-1}{2^\delta-1}
\;<\;\frac{2^{1+\delta}}{\kappa(2^\delta-1)}\,\Bigl(\frac{2^{J+1}}{h(0)}\Bigr)^\delta.
\]
Since $h(t)\le 2^{-J}h(0)$, we have $\frac{2^{J+1}}{h(0)}\le\frac{2}{h(t)}$, and substituting this gives $\Phi(t)\le\frac{2^{1+2\delta}}{\kappa(2^\delta-1)}h(t)^{-\delta}$, which rearranges to~\eqref{eq:ode-poly-bound}.

For~\eqref{eq:ode-poly-linear}, when $0\le t<1$ monotonicity gives $h(t)\le h(0)\le 2^{\frac{1-\delta}{\delta}}h(0)(1+t)^{-\frac{1-\delta}{\delta}}$. When $t\ge 1$, we have $1+t\ge 2$ and hence
\[
\Phi(t)\;=\;\frac{(1+t)^{1-\delta}-1}{1-\delta}\;\ge\;\frac{1-2^{-(1-\delta)}}{1-\delta}\,(1+t)^{1-\delta}.
\]
Substituting this and $\kappa=c B^{-\delta}$ into~\eqref{eq:ode-poly-bound} yields~\eqref{eq:ode-poly-linear}.
\end{proof}

\begin{lemma}[Stretched-exponential comparison with logarithmic weight]\label{lem:ode-stretched}
Let $h:[0,\infty)\to[0,\infty)$ be nonincreasing and satisfy~\eqref{eq:all-interval} for all $0\le s<t$, and let $\kappa>0$, $q>0$, and $B\ge 1$.
\begin{enumerate}
\item[(a)] If for a.e.\ $\tau\ge 0$ with $h(\tau)>0$,
\begin{equation}\label{eq:ode-log-const}
D(\tau)\;\ge\;\kappa\,h(\tau)\,\Bigl(\log\Bigl(\mathrm e+\frac{B}{h(\tau)}\Bigr)\Bigr)^{-q},
\end{equation}
then there exist constructive constants $C_q,c_q>0$ depending only on $q$ such that for all $t\ge 0$,
\[
h(t)\;\le\; C_q\,\bigl(B+h(0)\bigr)\,\exp\!\Bigl(-c_q\,(\kappa t)^{\frac{1}{q+1}}\Bigr).
\]
\item[(b)] If for a.e.\ $\tau\ge 0$ with $h(\tau)>0$,
\begin{equation}\label{eq:ode-log-hyp}
D(\tau)\;\ge\;\kappa\,h(\tau)\,\Bigl(\log\Bigl(\mathrm e+\frac{B(1+\tau)}{h(\tau)}\Bigr)\Bigr)^{-q},
\end{equation}
then there exist constructive constants $C_q,c_q>0$ depending only on $q$ such that for all $t\ge 0$,
\[
h(t)\;\le\; C_q\,\bigl(B(1+\kappa^{-1})+h(0)\bigr)\,\exp\!\Bigl(-c_q\,(\kappa t)^{\frac{1}{q+1}}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We prove both parts by the same dyadic partition. Fix $t>0$ with $h(t)>0$ (otherwise both bounds are trivial).

For~(a), set $A:=B+h(0)\ge 1$ and $w(\tau):=h(\tau)/A\in[0,1]$. Then $w$ is nonincreasing and $\mathrm e+B/h(\tau)\le\mathrm e+1/w(\tau)$. Let $J\ge 0$ be the unique integer with $2^{-(J+1)}<w(t)\le 2^{-J}$, and define $s_j:=\inf\{s\in[0,t]:w(s)\le 2^{-j}\}$ for $j=0,\dots,J$ (so $s_0=0$) and $s_{J+1}:=t$. On $(s_j,s_{j+1})$ (if nonempty), every $\tau\in(s_j,s_{j+1})$ satisfies $w(\tau)>2^{-(j+1)}$, whence $h(\tau)>2^{-(j+1)}A$ and $\mathrm e+B/h(\tau)\le\mathrm e+2^{j+1}\le 2^{j+3}$. Moreover, for every $\eta\in(0,s_{j+1}-s_j)$, monotonicity gives $h(s_j+\eta)\le 2^{-j}A$. Applying~\eqref{eq:all-interval} on $[s_j+\eta,s_{j+1}]$ and letting $\eta\downarrow 0$ gives
\[
2^{-j}A\;\ge\;\kappa\,2^{-(j+1)}A\,\bigl((j+3)\log 2\bigr)^{-q}\,(s_{j+1}-s_j),
\]
so $\kappa(s_{j+1}-s_j)\le 2((j+3)\log 2)^q$, which holds trivially when $s_j=s_{j+1}$. Summing over $j=0,\dots,J$ yields
\[
\kappa t\;\le\;2(\log 2)^q\sum_{j=0}^J (j+3)^q\;\le\; C_0(q)\,(J+4)^{q+1},
\]
whence $J+4\ge c_0(q)(\kappa t)^{\frac{1}{q+1}}$ and $h(t)=Aw(t)\le 2^{-J}A\le 16 A\exp(-c_0(q)\log 2\cdot(\kappa t)^{\frac{1}{q+1}})$.

For~(b), set $A:=B(1+\kappa^{-1})+h(0)\ge 1$ and define the nonincreasing function $w(\tau):=\frac{h(\tau)}{A(1+\kappa\tau)}\in[0,1]$. Since $B(1+\tau)\le B(1+\kappa^{-1})(1+\kappa\tau)\le A(1+\kappa\tau)$, we have $\mathrm e+B(1+\tau)/h(\tau)\le\mathrm e+1/w(\tau)$. Defining $J$ and $0=s_0\le s_1\le\dots\le s_{J+1}=t$ for this $w$ identically as above, on $(s_j,s_{j+1})$ we have $h(\tau)=A(1+\kappa\tau)w(\tau)>A(1+\kappa s_j)2^{-(j+1)}$, while for $\eta\in(0,s_{j+1}-s_j)$ we have $h(s_j+\eta)\le 2^{-j}A(1+\kappa(s_j+\eta))$. Applying~\eqref{eq:all-interval} on $[s_j+\eta,s_{j+1}]$ and letting $\eta\downarrow 0$ gives
\[
2^{-j}A(1+\kappa s_j)\;\ge\;\kappa\,A(1+\kappa s_j)\,2^{-(j+1)}\bigl((j+3)\log 2\bigr)^{-q}\,(s_{j+1}-s_j).
\]
Canceling $A(1+\kappa s_j)>0$ yields $\kappa(s_{j+1}-s_j)\le 2((j+3)\log 2)^q$, and summing over $j=0,\dots,J$ gives the same bound $w(t)\le 16\exp(-c_0'(q)(\kappa t)^{\frac{1}{q+1}})$. Finally,
\[
h(t)\;=\;A(1+\kappa t)w(t)\;\le\;16 A(1+\kappa t)\exp\!\Bigl(-c_0'(q)(\kappa t)^{\frac{1}{q+1}}\Bigr)
\;\le\; C_q A\exp\!\Bigl(-\frac{c_0'(q)}{2}(\kappa t)^{\frac{1}{q+1}}\Bigr),
\]
using $\sup_{x\ge 0}(1+x)\exp(-\frac{c_0'(q)}{2}x^{\frac{1}{q+1}})<\infty$.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$N$}{N} relaxation for \texorpdfstring{$N$}{N}-particle Maxwell and moderately soft Landau (\texorpdfstring{$-2\le\gamma\le 0$}{-2<=gamma<=0})}\label{sec:dyn-modsoft}

\begin{theorem}[Unconditional uniform-in-$N$ exponential relaxation for 3D Maxwell Landau]\label{thm:dyn-maxwell}
Let $\gamma=0$, let $N\ge 6$, and let $F_0$ be any probability density on $\mathcal S_N$ with $h(F_0)<\infty$ (not necessarily symmetric, bounded, or possessing higher moments). Let $F(t):=S_t F_0$ be the $N$-particle Maxwell Landau semigroup of Lemma~\ref{lem:semigroup}. Then
\[
h(F(t))\;\le\;\mathrm e^{-c_{\mathrm{abs}} t}\,h(F_0)\qquad(\forall\,t\ge 0),
\]
where $c_{\mathrm{abs}}:=C_{\mathrm{abs}}^{-1}>0$ is the universal constructive constant from Theorem~\ref{thm:maxwell-lsi}.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:semigroup}, $t\mapsto h(F(t))$ is nonincreasing and satisfies $h(F(t))+\int_s^t D_{\mathrm L,0}(F(\tau))\dd\tau\le h(F(s))$ for all $0\le s<t$. Applying Theorem~\ref{thm:maxwell-lsi} at a.e.\ $\tau\ge 0$ gives $D_{\mathrm L,0}(F(\tau))\ge c_{\mathrm{abs}} h(F(\tau))$. Testing the all-interval inequality on a uniform grid $0=s_0<s_1<\dots<s_m=t$ with mesh $\Delta=t/m$:
\[
h(F(s_r))-h(F(s_{r-1}))\;\le\;-\int_{s_{r-1}}^{s_r} c_{\mathrm{abs}} h(F(\tau))\dd\tau\;\le\;-c_{\mathrm{abs}}\Delta\,h(F(s_r)),
\]
hence $h(F(s_r))\le (1+c_{\mathrm{abs}}\Delta)^{-1}h(F(s_{r-1}))$. Iterating $m$ times gives $h(F(t))\le (1+c_{\mathrm{abs}}t/m)^{-m}h(F_0)$, and letting $m\to\infty$ yields $h(F(t))\le\mathrm e^{-c_{\mathrm{abs}} t}h(F_0)$.
\end{proof}

\begin{theorem}[Stretched-exponential and polynomial relaxation for $-2\le\gamma\le 0$]\label{thm:dyn-modsoft}
Let $-2\le\gamma\le 0$, let $N\ge 6$, and let $F_0$ be a symmetric probability density on $\mathcal S_N$ with $H(F_0)<\infty$ and $F(t):=S_t F_0$ given by Lemma~\ref{lem:semigroup}. Let $a_*:=\frac{1}{2000}$ be the constant in Proposition~\ref{prop:moment-gauss}.
\begin{enumerate}
\item[(a)] \textbf{Stretched-exponential rate from the $L^{|\gamma|/2}$ static loss.} There exist constructive constants $C_\gamma,c_\gamma>0$ depending only on $\gamma$ such that for all $t\ge 0$:
\begin{itemize}
\item if $F_0\le\mathrm e^{KN}$ ($K\ge 0$) and $E_{2,a_*}(F_0)<\infty$, then
\[
h(F(t))\;\le\; C_\gamma\,(1+K)\,E_{2,a_*}(F_0)\,\exp\!\Bigl(-c_\gamma\, t^{\frac{2}{2+|\gamma|}}\Bigr);
\]
\item without any $L^\infty$ bound, if $u_{2,a_*}(F_0)+E_{2,a_*}(F_0)<\infty$, then
\[
h(F(t))\;\le\; C_\gamma\,\bigl(u_{2,a_*}(F_0)+E_{2,a_*}(F_0)\bigr)\,\exp\!\Bigl(-c_\gamma\, t^{\frac{2}{2+|\gamma|}}\Bigr).
\]
\end{itemize}
(At $\gamma=0$ this recovers exponential decay; for $-2\le\gamma<0$ it achieves the stretched-exponential rate $\exp(-c_\gamma t^{\frac{2}{2+|\gamma|}})$ produced by the entropy method with the $L^{|\gamma|/2}$ static loss, including $\exp(-c t^{1/2})$ at $\gamma=-2$. At $N=\infty$, a linearized spectral gap holds through $\gamma=-2$~\cite[\S1.1]{Ca15}; nonlinear exponential decay in $L^1$ is proved for $-1<\gamma<0$ under exponential moments of order $-\gamma<s<2+\gamma$ in~\cite[Theorem~1.4 and Remark~1.5]{Ca15c}, with an extension to $-2\le\gamma\le-1$ indicated in~\cite[Remark~7.1]{CDH17}.)
\item[(b)] \textbf{Polynomial relaxation of arbitrarily high order.} Let $-2\le\gamma<0$ and let $k>1+\frac{|\gamma|}{2}$. There exists a constructive constant $C_{k,\gamma}>0$ depending only on $k$ and $\gamma$ such that for all $t\ge 0$:
\begin{itemize}
\item if $F_0\le\mathrm e^{KN}$ ($K\ge 0$) and $M_{2k}(F_0)<\infty$, then
\[
h(F(t))\;\le\; C_{k,\gamma}\,(1+K)\,\bigl(M_{2k}(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}};
\]
\item without any $L^\infty$ bound, if $u_k(F_0)+M_{2k}(F_0)<\infty$, then
\[
h(F(t))\;\le\; C_{k,\gamma}\,\bigl(u_k(F_0)+M_{2k}(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}}.
\]
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Because $S_t$ is a Markov semigroup preserving the uniform probability measure $\pi_N$ and symmetry, $F_0\le\mathrm e^{KN}$ implies $F(t)\le\mathrm e^{KN}$ for all $t\ge 0$, and $F(t)$ is symmetric for all $t\ge 0$.

For~(a), if $\gamma=0$ both bounds follow immediately from Theorem~\ref{thm:dyn-maxwell}, since $E_{2,a_*}(F_0)\ge 1$, $h(F_0)\le K$ when $F_0\le\mathrm e^{KN}$, and $h(F_0)\le u_{2,a_*}(F_0)$ because $\Psi_{2,a_*}\ge 1$. Assume $-2\le\gamma<0$. By Proposition~\ref{prop:moment-gauss}, we have uniformly for all $\tau\ge 0$ and $N\ge 6$,
\[
E_{2,a_*}(F(\tau))\;\le\; E_{2,a_*}(F_0)+\frac{20}{a_*},
\qquad
u_{2,a_*}(F(\tau))\;\le\; u_{2,a_*}(F_0)+\frac{20}{a_*}\,h(F_0).
\]
Set $C_*:=\max\{1,C_{2,a_*,\gamma}\}$ where $C_{2,a_*,\gamma}$ is the constant in~\eqref{eq:static-N-K-exp} and~\eqref{eq:static-N-uexp-opt} of Theorem~\ref{thm:static-N}. Using $1+\frac{2}{a_*}\log\frac{C_* M}{h}\le(1+\frac{2}{a_*})\log(\mathrm e+\frac{C_* M}{h})$ for $0<h\le M$, Theorem~\ref{thm:static-N} yields, for a.e.\ $\tau\ge 0$ with $h(F(\tau))>0$,
\[
D_{\mathrm L,\gamma}(F(\tau))
\;\ge\; c_\gamma'\, h(F(\tau))\,\Bigl(\log\Bigl(\mathrm e+\frac{C_* M}{h(F(\tau))}\Bigr)\Bigr)^{-|\gamma|/2},
\]
where $c_\gamma':=c_\gamma(1+\frac{2}{a_*})^{-|\gamma|/2}$ and $M:=(1+K)(E_{2,a_*}(F_0)+\frac{20}{a_*})\le(1+\frac{20}{a_*})(1+K)E_{2,a_*}(F_0)$ in the bounded case, while $M:=u_{2,a_*}(F_0)+E_{2,a_*}(F_0)+\frac{20}{a_*}(1+h(F_0))\le(1+\frac{20}{a_*})(u_{2,a_*}(F_0)+E_{2,a_*}(F_0))$ in the unbounded case (using $1\le E_{2,a_*}(F_0)$ and $h(F_0)\le u_{2,a_*}(F_0)$). Applying Lemma~\ref{lem:ode-stretched}(a) with $q=|\gamma|/2$, $\kappa=c_\gamma'$, and $B=C_* M$ (so $\frac{1}{q+1}=\frac{2}{2+|\gamma|}$ and $h(F_0)\le M\le B$) gives both claims of~(a).

For~(b), let $-2\le\gamma<0$ and $k>1+\frac{|\gamma|}{2}$, and set $\delta:=\frac{|\gamma|}{2(k-1)}\in(0,1)$, so $\frac{1-\delta}{\delta}=\frac{2k-2-|\gamma|}{|\gamma|}$. By Proposition~\ref{prop:moment-linear}(a), there exists a constructive constant $C_{k,\gamma}'\ge 1$ such that for all $\tau\ge 0$ and $N\ge 6$,
\[
M_{2k}(F(\tau))\;\le\; 2^{k-1}\bigl(1+M_{2k}(F_0)\bigr)+C_{k,\gamma}'\,\tau,
\qquad
u_k(F(\tau))\;\le\; 2^k\,u_k(F_0)+C_{k,\gamma}'\,\tau\,h(F_0).
\]
In the bounded case ($F_0\le\mathrm e^{KN}$), set $B:=(1+K)\max\{2^{k-1},C_{k,\gamma}'\}(M_{2k}(F_0)+1)$, so $(1+K)M_{2k}(F(\tau))\le B(1+\tau)$ and $h(F_0)\le K\le B$; applying~\eqref{eq:static-N-K-poly} of Theorem~\ref{thm:static-N} and~\eqref{eq:ode-poly-linear} of Lemma~\ref{lem:ode-poly} yields the first bound. In the unbounded case, since $\Psi_k\ge 1$ gives $h(F_0)\le u_k(F_0)$, setting $B:=\max\{2^k,2C_{k,\gamma}'\}(u_k(F_0)+M_{2k}(F_0)+1)$ gives $u_k(F(\tau))+M_{2k}(F(\tau))\le B(1+\tau)$ and $h(F_0)\le B$; applying~\eqref{eq:static-N-uk-opt} of Theorem~\ref{thm:static-N} and~\eqref{eq:ode-poly-linear} of Lemma~\ref{lem:ode-poly} yields the second bound.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$N$}{N} polynomial relaxation for physical 3D Coulomb and very soft \texorpdfstring{$N$}{N}-particle Landau (\texorpdfstring{$-3\le\gamma<-2$}{-3<=gamma<-2})}\label{sec:dyn-coulomb}

We now prove our main dynamic theorem for the physical 3D $N$-particle Coulomb Landau system ($\gamma=-3$) and all very soft potentials ($-3<\gamma<-2$). Write $\gamma=-2-\alpha$ with $\alpha\in(0,1]$ and recall from Proposition~\ref{prop:moment-linear} the linear-propagation threshold
\[
k_{\mathrm{lin}}(\alpha)\;:=\;1+\frac{\alpha}{2}+\frac{2}{\alpha}
\qquad\Bigl(k_{\mathrm{lin}}(1)=\frac72\text{ for Coulomb }\gamma=-3\Bigr).
\]
Notice that for every $\alpha\in(0,1]$,
\[
1+\frac{|\gamma|}{2}\;=\;2+\frac{\alpha}{2}\;<\;1+\frac{\alpha}{2}+\frac{2}{\alpha}\;=\;k_{\mathrm{lin}}(\alpha),
\]
so the interval $\bigl(1+\frac{|\gamma|}{2},\,k_{\mathrm{lin}}(\alpha)\bigr]$ is always nonempty (for Coulomb $\gamma=-3$, it is $(\frac52,\frac72]$, corresponding to $2k\in(5,7]$).

\begin{theorem}[Uniform-in-$N$ polynomial relaxation for physical 3D Coulomb and very soft $N$-particle Landau]\label{thm:dyn-coulomb}
Let $-3\le\gamma<-2$ and write $\gamma=-2-\alpha$ with $\alpha\in(0,1]$. Let $N\ge 6$, let $k\in\bigl(1+\frac{|\gamma|}{2},\,k_{\mathrm{lin}}(\alpha)\bigr]$, and let $F_0$ be any symmetric probability density on $\mathcal S_N$ satisfying $F_0\le\mathrm e^{KN}$ ($K\ge 0$) and $M_{2k}(F_0)<\infty$. Let $F(t):=S_t F_0$ be the $N$-particle Landau semigroup of Lemma~\ref{lem:semigroup}. Then there exists a constructive constant $C_{k,\gamma}>0$, depending only on $k$ and $\gamma$, such that for all $t\ge 0$,
\begin{equation}\label{eq:dyn-verysoft}
h(F(t))\;\le\; C_{k,\gamma}\,(1+K)\,\bigl(M_{2k}(F_0)+h(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}}.
\end{equation}
In particular:
\begin{enumerate}
\item[(i)] \textbf{Physical 3D Coulomb Landau ($\gamma=-3$, $\alpha=1$):} For every $2k\in(5,7]$, all $N\ge 6$, and all $t\ge 0$,
\[
h(F(t))\;\le\; C_k\,(1+K)\,\bigl(M_{2k}(F_0)+h(F_0)+1\bigr)\,(1+t)^{-\frac{2k-5}{3}},
\]
reaching the rate $(1+t)^{-2/3}$ when $M_7(F_0)<\infty$.
\item[(ii)] \textbf{Very soft Landau ($-3<\gamma<-2$, $0<\alpha<1$):} At the endpoint $k=k_{\mathrm{lin}}(\alpha)$,
\[
h(F(t))\;\le\; C_\gamma\,(1+K)\,\bigl(M_{2k_{\mathrm{lin}}(\alpha)}(F_0)+h(F_0)+1\bigr)\,(1+t)^{-\frac{4-2\alpha}{\alpha(2+\alpha)}}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Because $S_t$ preserves symmetry, total mass, and the bound $F(t)\le\mathrm e^{KN}$, and $k\in(2,k_{\mathrm{lin}}(\alpha)]$, Proposition~\ref{prop:moment-linear}(b) (together with $M_{2k}\le\widetilde M_{2k}\le 2^{k-1}(1+M_{2k})$) gives a constructive constant $C_{k,\gamma}^{(1)}>0$ such that for all $\tau\ge 0$ and $N\ge 6$,
\[
M_{2k}(F(\tau))\;\le\;2^k\bigl(M_{2k}(F_0)+1\bigr)+C_{k,\gamma}^{(1)}\bigl(1+h(F_0)\bigr)\,\tau
\;\le\; A_0\,(1+\tau),
\]
where $A_0:=\max\{2^k,C_{k,\gamma}^{(1)}\}(M_{2k}(F_0)+h(F_0)+1)$. Set
\[
\delta\;:=\;\frac{|\gamma|}{2(k-1)}.
\]
Since $k>1+\frac{|\gamma|}{2}$, we have $0<\delta<1$, and
\[
\frac{1-\delta}{\delta}\;=\;\frac{2(k-1)}{|\gamma|}-1\;=\;\frac{2k-2-|\gamma|}{|\gamma|}.
\]
Applying Theorem~\ref{thm:static-N} at a.e.\ $\tau\ge 0$ yields a constructive constant $c_{k,\gamma}^{(2)}>0$ such that
\[
D_{\mathrm L,\gamma}(F(\tau))
\;\ge\; c_{k,\gamma}^{(2)}\,\frac{h(F(\tau))^{1+\delta}}{\bigl((1+K)\,M_{2k}(F(\tau))\bigr)^\delta}
\;\ge\; c_{k,\gamma}^{(2)}\,\bigl((1+K)A_0\bigr)^{-\delta}\,(1+\tau)^{-\delta}\,h(F(\tau))^{1+\delta}.
\]
Since Lemma~\ref{lem:semigroup} provides the all-interval entropy-dissipation inequality~\eqref{eq:all-interval} for $h(F(t))$ and $D_{\mathrm L,\gamma}(F(\tau))$, applying~\eqref{eq:ode-poly-linear} of Lemma~\ref{lem:ode-poly} with $B:=(1+K)A_0$ and $c:=c_{k,\gamma}^{(2)}$ (noting $h(F_0)\le K\le B$) immediately gives~\eqref{eq:dyn-verysoft}. Substituting $\gamma=-3$ gives~(i), and substituting $k=k_{\mathrm{lin}}(\alpha)=1+\frac\alpha2+\frac2\alpha$ and $|\gamma|=2+\alpha$ gives $\frac{2k_{\mathrm{lin}}(\alpha)-2-(2+\alpha)}{2+\alpha}=\frac{4-2\alpha}{\alpha(2+\alpha)}$, proving~(ii).
\end{proof}

\begin{remark}[Role of higher moments $k\in(k_{\mathrm{lin}}(\alpha),k_*(\alpha)\rbrack$]\label{rem:higher-k}
For Coulomb Landau ($\gamma=-3$), Proposition~\ref{prop:moment-kstar} propagates $M_{2k}(F(t))$ globally for $k\in(\frac72,5]$, with growth bound $M_{2k}(F(t))\lesssim (1+t)^{\beta(k)}$ ($\beta(k)=\frac{k-1}{2}$ at the optimal cutoff choice $\sigma=2k-6$, e.g.\ $M_{10}(F(t))\lesssim (1+t)^2$). Since $\beta(k)\delta(k)=\frac{k-1}{2}\cdot\frac{3}{2(k-1)}=\frac34$ and $\frac{1-\beta(k)\delta(k)}{\delta(k)}=\frac{k-1}{6}$ attains $\frac23$ at $k=5$, the linear-propagation endpoint $k=\frac72$ ($M_7(F_0)<\infty$) already achieves the full $(1+t)^{-2/3}$ rate.
\end{remark}

\subsection{Nonlinear Coulomb and soft-potential Landau PDE corollaries}\label{sec:dyn-nl}

Finally, we record the dynamic consequences of our nonlinear static inequality (Theorem~\ref{thm:static-nl}) for the spatially homogeneous Landau equation. Note carefully that Carrapatoso, Desvillettes, and He~\cite[Definition~1(c)]{CDH17} state the entropy inequality for $H$-solutions only from initial time $t_1=0$. We assume the entropy-dissipation inequality on every subinterval $[s,t]$; it holds, for example, for classical solutions with sufficient decay to justify the entropy identity (cf.~\cite{GS25}). Each conclusion below also requires the indicated moment bound, with the stated order and weight, on the whole time interval $[0,\infty)$.

\begin{corollary}[Decay rates for the nonlinear Landau equation and comparison with~\cite{CDH17} for Coulomb]\label{cor:dyn-nl}
Let $-3\le\gamma<0$, and let $f:[0,\infty)\to L^1(\R^3)$ be a family of probability densities with normalized momentum $\int v f(t,v)\dd v=0$, energy $\int |v|^2 f(t,v)\dd v=3$ for all $t\ge 0$, finite initial entropy $H(f(0)\,|\,M)<\infty$, and obeying the all-interval entropy-dissipation inequality
\[
H(f(t)\,|\,M)\;+\;\int_s^t D_{\mathrm L,\gamma}^{\mathrm{nl}}(f(\tau))\dd\tau\;\le\; H(f(s)\,|\,M)\qquad(0\le s<t).
\]
\begin{enumerate}
\item[(a)] \textbf{Algebraic decay from linear-in-time polynomial moments.} Let $\ell>2+|\gamma|$ and assume $M_\ell(f(\tau))\le A_0+A_1\tau$ for all $\tau\ge 0$ ($A_0,A_1\ge 0$; for Coulomb Landau, such linear-in-time polynomial moment bounds are established in~\cite[Lemma~8]{CDH17}). Then there exists a constructive constant $C_{\ell,\gamma}>0$ (independent of $H(f(0)\,|\,M)$) such that for all $t\ge 0$,
\[
H(f(t)\,|\,M)\;\le\; C_{\ell,\gamma}\,\bigl(1+H(f(0)\,|\,M)\bigr)\,\bigl(A_0+A_1+1\bigr)\,(1+t)^{-\frac{\ell-2-|\gamma|}{|\gamma|}}.
\]
In particular, for Coulomb Landau ($\gamma=-3$) and every $\ell>5$,
\[
H(f(t)\,|\,M)\;\le\; C_\ell\,\bigl(1+H(f(0)\,|\,M)\bigr)\,\bigl(A_0+A_1+1\bigr)\,(1+t)^{-\frac{\ell-5}{3}}.
\]
Across the common range $\ell>\frac{19}{2}$ of~\cite[Theorem~2(i)]{CDH17}, this strictly exceeds their upper endpoint $\frac{2\ell^2-25\ell+57}{9(\ell-2)}$ because
\[
\frac{\ell-5}{3}-\frac{2\ell^2-25\ell+57}{9(\ell-2)}\;=\;\frac{\ell^2+4\ell-27}{9(\ell-2)}\;>\;0\qquad(\forall\,\ell>5),
\]
and it additionally provides a conditional algebraic decay rate down to $\ell\in(5,\frac{19}{2}]$ whenever $M_\ell(f(\tau))\le A_0+A_1\tau$ holds.
If instead $M_\ell(f(\tau))\le A$ uniformly in $\tau\ge 0$ (for any $\ell>2$), then
\[
H(f(t)\,|\,M)\;\le\; C_{\ell,\gamma}\,\bigl(1+H(f(0)\,|\,M)\bigr)\,(A+1)\,(1+t)^{-\frac{\ell-2}{|\gamma|}}.
\]

\item[(b)] \textbf{Stretched-exponential decay without logarithmic loss or entropy-cap rate dependence.} Let $s\in(0,2]$ and $a>0$, and assume $E_{s,a}(f(\tau))\le A_0+A_1\tau$ for all $\tau\ge 0$ (for Coulomb Landau, propagation of stretched-exponential moments is proved in~\cite{CDH17} for $s\in(0,\frac12]$, with weight parameter $\kappa\in(0,2/\mathrm e)$ at $s=\frac12$). Then there exist constructive constants $C_{s,a,\gamma},c_{s,a,\gamma}>0$ (both independent of $H(f(0)\,|\,M)$) such that for all $t\ge 0$,
\[
H(f(t)\,|\,M)\;\le\; C_{s,a,\gamma}\,\bigl(1+H(f(0)\,|\,M)\bigr)\,\bigl(A_0+A_1+1\bigr)\,\exp\!\Bigl(-c_{s,a,\gamma}\,(1+t)^{\frac{s}{s+|\gamma|}}\Bigr).
\]
In particular, for Coulomb Landau ($\gamma=-3$) and every $s\in(0,2]$, this yields $\exp(-c(1+t)^{\frac{s}{3+s}})$ with no logarithmic loss and with decay rate $c>0$ independent of $H(f(0)\,|\,M)$ (removing the logarithmic loss and entropy-cap rate dependence of~\cite[Theorem~2(ii)]{CDH17} on their common range $s\in(0,\frac12]$; note that at $N=\infty$ a linearized spectral gap holds through $\gamma=-2$~\cite[\S1.1]{Ca15}, nonlinear exponential decay in $L^1$ is proved for $-1<\gamma<0$ under exponential moments of order $-\gamma<s<2+\gamma$ in~\cite[Theorem~1.4 and Remark~1.5]{Ca15c} with an extension to $-2\le\gamma\le-1$ indicated in~\cite[Remark~7.1]{CDH17}, and near equilibrium~\cite[Remark~2.1(2)]{CDH17} records $\mathrm e^{-c t^{2/3}}$ for Coulomb).
\end{enumerate}
\end{corollary}

\begin{proof}
Write $H(\tau):=H(f(\tau)\,|\,M)$, which is nonincreasing by the all-interval entropy-dissipation inequality; if $H(0)=0$ then both claims are trivial, so assume $H(0)>0$. For every $\tau\ge 0$ with $H(\tau)>0$, monotonicity $H(\tau)\le H(0)$ implies the elementary inequality
\begin{equation}\label{eq:min1H}
\frac{H(\tau)}{1+H(0)}\;\le\;\min\bigl(1,\,H(\tau)\bigr).
\end{equation}

For~(a), applying~\eqref{eq:nl-poly} of Theorem~\ref{thm:static-nl} with $k=\ell/2>1$ and $\delta:=\frac{|\gamma|}{\ell-2}$ together with~\eqref{eq:min1H} gives, for a.e.\ $\tau\ge 0$,
\[
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f(\tau))
\;\ge\; c_{\ell,\gamma}\,\frac{H(\tau)\,\min(1,\,H(\tau))^\delta}{M_\ell(f(\tau))^\delta}
\;\ge\; c_{\ell,\gamma}\,\frac{H(\tau)^{1+\delta}}{\bigl((1+H(0))\,M_\ell(f(\tau))\bigr)^\delta}.
\]
When $\ell>2+|\gamma|$ and $M_\ell(f(\tau))\le A_0+A_1\tau\le(A_0+A_1+1)(1+\tau)$, we have $\delta\in(0,1)$ and $\frac{1-\delta}{\delta}=\frac{\ell-2-|\gamma|}{|\gamma|}$; substituting into~\eqref{eq:ode-poly-linear} of Lemma~\ref{lem:ode-poly} with $B:=(1+H(0))(A_0+A_1+1)$ (noting $H(0)\le B$) proves the linear-growth bound. When instead $M_\ell(f(\tau))\le A$ uniformly in $\tau\ge 0$ (for any $\ell>2$), applying~\eqref{eq:ode-poly-bound} of Lemma~\ref{lem:ode-poly} with $\phi\equiv 1$ ($\Phi(t)=t$) for $t\ge 1$, and $H(t)\le H(0)\le 2^{1/\delta}H(0)(1+t)^{-1/\delta}$ for $0\le t<1$, yields the uniform-moment bound.

For~(b), applying~\eqref{eq:nl-exp} of Theorem~\ref{thm:static-nl} with $\beta=s\in(0,2]$ and $a>0$, setting $C_*:=\max\{1,C_{s,a,\gamma}\}$, and using~\eqref{eq:min1H} gives, for a.e.\ $\tau\ge 0$ with $H(\tau)>0$,
\begin{align*}
1+\frac{2}{a}\log\frac{C_*\,E_{s,a}(f(\tau))}{\min(1,\,H(\tau))}
&\;\le\;\Bigl(1+\frac{2}{a}\Bigr)\log\Bigl(\mathrm e+\frac{C_*\,(1+H(0))\,(A_0+A_1+1)\,(1+\tau)}{H(\tau)}\Bigr),
\end{align*}
and therefore
\[
D_{\mathrm L,\gamma}^{\mathrm{nl}}(f(\tau))
\;\ge\; \kappa\,H(\tau)\,\Bigl(\log\Bigl(\mathrm e+\frac{B(1+\tau)}{H(\tau)}\Bigr)\Bigr)^{-|\gamma|/s},
\]
with $\kappa:=c_\gamma(1+\frac{2}{a})^{-|\gamma|/s}>0$ (independent of $H(0)$) and $B:=C_*(1+H(0))(A_0+A_1+1)\ge 1$. Applying Lemma~\ref{lem:ode-stretched}(b) with $q=|\gamma|/s$ (so $\frac{1}{q+1}=\frac{s}{s+|\gamma|}$ and $H(0)\le B$) yields~(b) after absorbing $\mathrm e^{c_{s,a,\gamma}}$ into $C_{s,a,\gamma}$ to replace $t$ by $1+t$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}

\bibitem{Au76}
T.~Aubin,
\emph{Probl\`emes isop\'erim\'etriques et espaces de Sobolev},
J.\ Differential Geometry \textbf{11} (1976), 573--598.

\bibitem{BE}
D.~Bakry and M.~\'Emery,
\emph{Diffusions hypercontractives},
S\'eminaire de Probabilit\'es XIX, Lecture Notes in Math.\ \textbf{1123}, Springer, 1985, pp.~177--206.

\bibitem{Be93}
W.~Beckner,
\emph{Sharp Sobolev inequalities on the sphere and the Moser--Trudinger inequality},
Ann.\ of Math.\ (2) \textbf{138} (1993), 213--242.

\bibitem{Ca15}
K.~Carrapatoso,
\emph{Exponential convergence to equilibrium for the homogeneous Landau equation with hard potentials},
Bull.\ Sci.\ Math.\ \textbf{139} (2015), 777--805.

\bibitem{Ca15b}
K.~Carrapatoso,
\emph{Quantitative and qualitative Kac's chaos on the Boltzmann's sphere},
Ann.\ Inst.\ H.\ Poincar\'e Probab.\ Stat.\ \textbf{51} (2015), 993--1039.

\bibitem{Ca15c}
K.~Carrapatoso,
\emph{On the rate of convergence to equilibrium for the homogeneous Landau equation with soft potentials},
J.\ Math.\ Pures Appl.\ (9) \textbf{104} (2015), 276--310.

\bibitem{Ca16}
K.~Carrapatoso,
\emph{Propagation of chaos for the spatially homogeneous Landau equation for Maxwellian molecules},
Kinet.\ Relat.\ Models \textbf{9} (2016), 1--49.

\bibitem{CDH17}
K.~Carrapatoso, L.~Desvillettes, and L.~He,
\emph{Estimates for the large time behavior of the Landau equation in the Coulomb case},
Arch.\ Ration.\ Mech.\ Anal.\ \textbf{224} (2017), 381--420.

\bibitem{CCLLV}
E.~A.~Carlen, M.~C.~Carvalho, J.~Le~Roux, M.~Loss, and C.~Villani,
\emph{Entropy and chaos in the Kac model},
Kinet.\ Relat.\ Models \textbf{3} (2010), 85--122.

\bibitem{Du25}
K.~Du,
\emph{Propagation of chaos for the Landau equation via microcanonical binary collisions},
arXiv:2511.09035 (2025).

\bibitem{DV00}
L.~Desvillettes and C.~Villani,
\emph{On the spatially homogeneous Landau equation for hard potentials, Part II: $H$-theorem and applications},
Comm.\ Partial Differential Equations \textbf{25} (2000), 261--298.

\bibitem{FG09}
N.~Fournier and H.~Gu\'erin,
\emph{Well-posedness of the spatially homogeneous Landau equation for soft potentials},
J.\ Funct.\ Anal.\ \textbf{256} (2009), 2542--2560.

\bibitem{FH16}
N.~Fournier and M.~Hauray,
\emph{Propagation of chaos for the Landau equation with moderately soft potentials},
Ann.\ Probab.\ \textbf{44} (2016), 3581--3660.

\bibitem{FW25}
X.~Feng and Z.~Wang,
\emph{Kac's program for the Landau equation},
arXiv:2506.14309 (2025).

\bibitem{Go26}
D.~Goel,
\emph{Grazing Collisions Give 3D Soft-Potential Gases Uniform Entropy Production Without Chaos},
Zenodo, doi:10.5281/zenodo.25835521 (2026).

\bibitem{GS25}
N.~Guillen and L.~Silvestre,
\emph{The Landau equation does not blow up},
Acta Math.\ \textbf{234} (2025), 315--375.

\bibitem{Ka56}
M.~Kac,
\emph{Foundations of kinetic theory},
Proc.\ Third Berkeley Symp.\ Math.\ Statist.\ Probab.\ \textbf{3} (1956), 171--197.

\bibitem{MM13}
S.~Mischler and C.~Mouhot,
\emph{Kac's program in kinetic theory},
Invent.\ Math.\ \textbf{193} (2013), 1--147.

\bibitem{Ro14}
M.~Rousset,
\emph{A $N$-uniform quantitative Tanaka's theorem for the conservative Kac's $N$-particle system with Maxwell molecules},
arXiv:1407.1965 (2014).

\bibitem{Ta25}
C.~Tabary,
\emph{Propagation of chaos for the Landau equation with very soft and Coulomb potentials},
arXiv:2506.15795 (2025).

\bibitem{TV00}
G.~Toscani and C.~Villani,
\emph{On the trend to equilibrium for some dissipative systems with slowly increasing a priori bounds},
J.\ Statist.\ Phys.\ \textbf{98} (2000), 1279--1309.

\bibitem{Vi98}
C.~Villani,
\emph{On a new class of weak solutions to the spatially homogeneous Boltzmann and Landau equations},
Arch.\ Rational Mech.\ Anal.\ \textbf{143} (1998), 273--307.

\bibitem{Vi03}
C.~Villani,
\emph{Cercignani's conjecture is sometimes true and always almost true},
Comm.\ Math.\ Phys.\ \textbf{234} (2003), 455--490.

\end{thebibliography}
\end{document}